\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,width=160mm,height=238mm,headheight=14pt,headsep=14pt,footskip=24pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,array,longtable,tabularx}
\usepackage{enumitem}
\usepackage{iftex}
\ifPDFTeX\usepackage{microtype}\fi
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{fancyhdr}
\usepackage{titlesec}
\definecolor{ink}{RGB}{28,52,82}
\definecolor{sea}{RGB}{0,118,122}
\definecolor{paper}{RGB}{244,241,234}
\usepackage[font=small,labelfont={bf,color=sea}]{caption}
\usepackage[hyperfootnotes=false,colorlinks=true,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={Logical recovery before physical identification: Exact finite thresholds and bounded work on PSL2(F17)},pdfauthor={Michael Gofman}]{hyperref}

\titleformat{\section}{\sffamily\bfseries\Large\color{ink}}{\thesection}{0.6em}{}
\titleformat{\subsection}{\sffamily\bfseries\large\color{sea}}{\thesubsection}{0.6em}{}
\titleformat{\subsubsection}{\sffamily\bfseries\normalsize\color{ink}}{\thesubsubsection}{0.6em}{}
\titleformat{\paragraph}[runin]{\bfseries\color{ink}}{}{0pt}{}[.]
\titlespacing*{\section}{0pt}{14pt}{7pt}
\titlespacing*{\subsection}{0pt}{11pt}{5pt}
\titlespacing*{\subsubsection}{0pt}{9pt}{4pt}
\titlespacing*{\paragraph}{0pt}{6pt}{0.7em}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}_2}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\rowsp}{\operatorname{row}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\SSF}{\mathrm{SSF}}

\newcommand{\usesd}{\textup{\textcolor{sea}{[uses $d=48$]}}}
\newcommand{\usesdge}[1]{\textup{\textcolor{sea}{[uses $d\ge #1$]}}}
\newcommand{\fn}[1]{\texttt{\detokenize{#1}}}

\newcommand{\mtag}{\textsuperscript{\textsf{\tiny M}}}

\setlist{itemsep=2pt,topsep=4pt}
\begin{document}
\thispagestyle{plain}
\noindent{\small\sffamily\bfseries\color{sea}QUANTUM TANNER CODES\hfill 4 JANUARY 2027}\par\vspace{14pt}
\noindent{\sffamily\bfseries\fontsize{24}{28}\selectfont\color{ink}Logical recovery before\\[2pt] physical identification}\par\vspace{6pt}
\noindent{\sffamily\large\color{sea}Exact finite thresholds and bounded work on $\PSL_2(\mathbb F_{17})$}\par\vspace{10pt}
\noindent{\large Michael Gofman}\par
\noindent{\small The Hebrew University of Jerusalem}\par\vspace{10pt}
\begingroup
\renewcommand\thefootnote{}
\footnotetext{\textit{Email.} \href{mailto:gofman@mail.huji.ac.il}{\texttt{gofman@mail.huji.ac.il}}.\enspace
\textit{Acknowledgment.} Michael Gofman orchestrated the research. ChatGPT Astra 6.3 Pro produced the proofs, code and writing with help from Gemini Carbon and Gemini Neon. Claude contributed to local decoding, the independent finite audit, and earlier text and figures.}
\endgroup

\noindent\begin{minipage}{\linewidth}
\small\noindent\textbf{Abstract.}
On the $[[479808,58838,48]]$ quantum Tanner code over $\PSL_2(\mathbb F_{17})$, how soon can local
processors agree on a correction when the entire syndrome fails to identify the error?
With perfect readout, one processor per check grid and fixed ownership of each Pauli frame bit,
the exact worst-case joint radii after zero, one, two and three exchanges are $1,4,10,23$, and the
separate pure-channel logical radii through two exchanges are also $1,4,10$ in each channel and orientation.
The physical $Z$ and $X$ radii stop at eight and ten, so at two exchanges logical recovery strictly precedes
physical identification in $Z$ ($10>8$) while meeting the physical ceiling in $X$ ($10=10$). At two exchanges a difference of at most twenty sites
that is invisible to an affected owner contains a complete stabilizer rectangle. This gives a common
tie rule. We implement recovery through ten with $175$ bits per port, at most $60{,}808$ operations
and $25{,}792$ mutable bytes per grid, and $51{,}880{,}960$ shared bytes.
These are analytical reservations on a 64-bit word machine. Explicit pure-$Z$ and pure-$X$ pairs and parity probes
exclude radius eleven in each channel even with unlimited local work. Neither half of this two-exchange result
uses the distance certificate. Three exchanges suffice through weight $23$ with standard owners, $d\ge47$ and $236$-bit packets.
For fixed data and faulty readout, the minimum numbers of extra outcomes for single-flip local
restoration under a check-weight cap of $28$ are $7,8,7,7$ in tag order.
All three readout schemes studied here preserve the two-exchange work budget.
We also give finite lower bounds on circuit complexity, an erasure threshold and exact spectral diagnostics.

\end{minipage}
\vspace{6pt}

\section{Four exact thresholds}\label{sec:intro}

Split an 18-site stabilizer into two sets of nine. The halves have identical syndromes even
when all checks are known. Either half corrects both inputs up to a stabilizer. In a distributed
decoder, however, each processor sees only part of the syndrome and emits only part of the
correction. If processors choose different halves, the assembled correction can fail. How many
exchanges do they need to choose consistently on this code?

The code is the $[[479808,58838,48]]$ quantum Tanner code built on the left--right Cayley complex of
$\PSL_2(\mathbb F_{17})$ with fourteen generators \cite{LZ,LRZ}. Each of its $4\cdot 2448=9792$ check grids is a
processor. For each error type, one fixed family of grids owns the frame bits. In one exchange every processor sends one
message across each incident site to the other grids of that site. After $r$ exchanges a deterministic output therefore
depends only on the closed radius-$r$ ball around its owner, as in the LOCAL model of distributed
computing~\cite{Linial}. We count a site carrying $Y$ once. The default model assumes perfect outcomes.
Section~\ref{sec:noisy} allows independent additional measurements on fixed data.
Write $R_r$ for the joint logical radius with unrestricted local resources, $R_r(Z)$ and $R_r(X)$ for the
separate pure-channel logical radii, and $R_r^{\rm bounded}$ for the joint radius subject to the five limits below.

\clearpage
\begin{theorem}[Exact radii]\label{thm:main}
With perfect measurements and fixed whole-part ownership as in Section~\ref{sec:model},
\[
R_0=1,\qquad R_1=4,\qquad
R_2^{\rm bounded}=R_2^{\rm unrestricted}=10,\qquad R_r=23\quad(r\ge3),
\]
and the separate pure-channel logical radii satisfy
\[
R_r(Z)=R_r(X)=R_r\quad(r\in\{0,1,2\}),\qquad
R_r(Z)=23,\quad R_r(X)=\lfloor(d_X-1)/2\rfloor\ge23\quad(r\ge3)
\]
in both ownership orientations. Here $R_2^{\rm unrestricted}=R_2$. Bounded achievability uses the standard owners.
The joint physical radii are $1,4,8$ at $r=0,1,2$. From two exchanges onward the separate
physical ceilings are $8$ for $Z$ and $10$ for $X$. All assertions through two exchanges are
independent of the distance certificates. The three-exchange construction corrects errors of weight at most $23$ \usesdge{47}.
Explicit pairs prove the joint upper bounds. For pure $X$ at $r\ge3$, the upper bound follows by splitting a minimum-weight logical operator.

\end{theorem}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}cccccc@{}}
\toprule
Exchanges $r$ & Joint $R_r$ & Logical, $Z$ / $X$ & Physical, $Z$ / $X$ & Bits per port & Impossible pair\\
\midrule
0 & 1 & 1 / 1 & 1 / 1 & 0 & $1+2$\\
1 & 4 & 4 / 4 & 4 / 4 & 18 & $4+5$\\
2 & 10 & 10 / 10 & 8 / 10 & 175 & $10+11$\\
$\ge3$ & 23 & $23$ / $\lfloor(d_X-1)/2\rfloor$ & 8 / 10 & 236 & $24+24$ ($Z$)\\
\bottomrule
\end{tabular}
\caption{Exact logical and physical radii. Here $48\le d_X\le408$~\cite{ExactDistance}.
At two exchanges, $175$ bits per port meet all five limits, or $147$ suffice with unrestricted work.
At three exchanges, $236$ bits per port suffice for joint weight at most $23$ with standard owners and unrestricted work.
The pure-$X$ radius for $r\ge3$ assumes unrestricted communication.
The last column gives the weights of two inputs with identical views for owners on the support of an odd probe.}

\label{tab:main}
\end{table}

The third row gives a strict separation. No decoder can identify every weight-nine $Z$ error, because the
two halves of an 18-site stabilizer produce identical syndromes everywhere. Nevertheless every owner can emit its part of
one common correct frame through weight ten. The mechanism is a criterion for binary CSS codes
(Theorem~\ref{thm:contained}): if every small difference that an owner cannot see, and that changes that owner's bits,
contains a whole stabilizer, then owners minimizing the same global order agree without talking. For this code the
criterion reduces to a forced-rectangle lemma (Lemma~\ref{lem:rectangle}), whose finite ingredients we verify
exhaustively.

\subsection{Bounded work}

Our word machine allows three exchanges, $256$ framed bits per directed port in one exchange,
$65{,}536$ operations and $65{,}536$ mutable bytes per grid in total, and $67{,}108{,}864$ shared
read-only bytes. The schedules in Table~\ref{tab:bounded} are separate installations.
The relay determines the peak for the new decoder. Its ordinary and signalling owner paths,
including a grid solve, cost at most $58{,}354$ and $30{,}156$ operations.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lcrrrr@{}}
\toprule
Schedule & Guarantee & Bits & Ops/grid & RAM/grid (B) & ROM (B)\\
\midrule
Flags, one exchange & $4$ & 18 & 51,029 & 5,184 & 40,617,088\\
\textbf{Two exchanges} & $\mathbf{10}$ & 66/175 & \textbf{60,808} & 25,792 & 51,880,960\\
Restricted min-sum & conditional & 19/20 & 60,422 & 7,232 & 57,802,752\\
Cached, three exchanges & zero test & 16 & 96,158\mtag & 233,896 & 46,910,216\\
\bottomrule
\end{tabular}
\caption{The first three rows give uniform reservations. A slash separates successive exchanges.
The restricted class covers more than $99.95288\%$ of uniform weight-$23$ supports for every
Pauli labelling. The last row shows a measured violation of two limits on the zero input.}
\label{tab:bounded}
\end{table}

\subsection{Why the second exchange suffices}
The first difficulty is consistency. The contained-stabilizer criterion lets the owner compare
a local fit with a single globally ordered fit. At a tie, both fits must include the same first
site of any hidden rectangle. The second difficulty is finding that answer cheaply. Each relay
either supplies the required colour sums or points to a grid containing most of the errors.
Projection counts then restrict the owner to two small solves and at most one grid ambiguity.
Section~\ref{sec:ten} gives the algorithm. The two-exchange converse in Table~\ref{tab:pairs}
allows arbitrary computation and all six links at each site.

At three exchanges a different argument becomes available. We prescribe the output of the
$240$ owners that still lack information and extend those prescriptions by a stabilizer.
This proves communication sufficiency. The cost of finding a suitable fit remains a separate
question. Appendices~\ref{app:lower}--\ref{app:cached} give circuit lower bounds, exact search
costs and a measured implementation that fails the work budget.

\subsection{Relation to prior work}

Quantum Tanner codes were introduced by Leverrier and Z\'emor as asymptotically good quantum LDPC codes on left--right
Cayley complexes~\cite{LZ}, and efficient decoders for these and related families followed~\cite{LZdec,LZeff,GPT,DHLV},
building on the small-set-flip decoder for quantum expander codes~\cite{LTZ}. Those guarantees hold for large local
degree. At degree fourteen a formal substitution into the large-degree sufficient conditions gives less than one
correctable error (Appendix~\ref{app:spectral}), so every radius in this paper rests on finite combinatorics of the
instance rather than on expansion. Single-shot decoding of good codes~\cite{GuSingle}, union-find decoding for
LDPC codes~\cite{DLB}, fast erasure decoding~\cite{CLLD} and belief propagation with ordered statistics~\cite{PK,Roffe}
address running time or empirical thresholds rather than exact communication radii.

The exchange model is the LOCAL model~\cite{Linial} specialized to the incidence of one code: a round is an exchange and
an output is a function of a ball. Local recoverability and cleaning arguments~\cite{QLRC,Cleaning,BravyiTerhal} and
local correctability of classical expander codes~\cite{HOW} study what a small region determines; here the question is
the converse one of when two regions that see different parts of the syndrome are forced to agree. Modular and
parallel decoding~\cite{Modular} and strictly local decoders~\cite{LangBuchler} share the motivation of avoiding a
global processor. Our circuit bounds use the standard relation between multiplicative complexity and algebraic
degree~\cite{FindBoyar}. Explicit finite instances are also studied by Radebold, Bartlett and Doherty~\cite{RBD}.
Here the communication graph, ownership and ordered syndrome basis are fixed, so that
converses and constructive upper bounds refer to the same finite device.

\paragraph{Communication model} Each processor begins with a whole grid of outcomes.
Consequently an exchange in this model cannot be read as one hop between individual
syndrome checks and qubits in the Tanner graph. All numerical guarantees below use the
specified finite incidence structure.

\subsection{Conventions}

All indexing starts at zero. Every number is exact unless it is called a bound or marked measured\mtag. The tag
\usesd{} marks a use of the exact distance $d=48$ established in~\cite{ExactDistance}.
When a weaker lower bound suffices, we indicate the threshold by \usesdge{13},
\usesdge{15}, \usesdge{37} or \usesdge{47}. A correction of weight $w$ on an input of weight $w$ needs only $d>2w$. A correction allowed to weigh
$24$ at radius $23$ needs $d\ge48$. All dimensions and certificate tests use integer or binary arithmetic. Work numbers
are either uniform reservations or measurements on archived test inputs.

Sections~\ref{sec:model}--\ref{sec:achieve} specify the model, the agreement criterion and
the converse pairs. Sections~\ref{sec:ten}--\ref{sec:bounded} develop the bounded two-exchange
decoder, the third exchange and the shorter alternatives. Section~\ref{sec:noisy} treats readout.
Section~\ref{sec:limits} tests which conclusions persist on covers and states the open questions.
The appendices give the detailed schedules, lower bounds and finite verification procedures.

\section{One instance, two syndrome conventions, one exchange model}\label{sec:model}

\subsection{The group and its incidence}

Put $G=\PSL_2(\mathbb F_{17})$, $M=|G|=2448$, $\Delta=14$ and $n=196M=479{,}808$. Sort lexicographically the fourteen
integral solutions of $a_0^2+a_1^2+a_2^2+a_3^2=13$ with $a_0>0$ odd and $a_1,a_2,a_3$ even. Map each solution to the
lexicographically smaller of the two signs of
\[
8^{-1}\begin{pmatrix}a_0+4a_1 & a_2+4a_3\\ -a_2+4a_3 & a_0-4a_1\end{pmatrix}\pmod{17},
\]
with entries read in row order as residues $0,\dots,16$. Here $4^2=-1$ and $8^2=13$ in $\mathbb F_{17}$, so the
determinant is $1$. This gives the generators $s_0,\dots,s_{13}$. Breadth-first right multiplication from the identity,
trying generators in the order $s_0,\dots,s_{13}$, assigns each group element its index $\mathrm{ind}(g)$. The
enumeration gives $2448$ elements and fourteen distinct non-identity generators, and the generator set $S$ is closed under
inversion.

The site (qubit) $q=(g,a,b)$ has identifier $196\,\mathrm{ind}(g)+14a+b$ and label $14a+b$ at each of its four grids
\[
00{:}\ g,\qquad 10{:}\ s_a g,\qquad 01{:}\ g s_b,\qquad 11{:}\ s_a g s_b .
\]
Each tag partitions the $n$ sites into $M$ grids of $196$ sites. Two grids of opposite tags in the same channel may share
several sites; every shared site keeps its own labelled port. Exactly $24$ elements $g$ satisfy $Sg=gS$.

\subsection{Local codes, colours and the two syndrome conventions}

In low-bit-first notation the generator columns of the local codes $U$ and $W$ are
\begin{align*}
u&=(1,2,4,7,8,11,14,13,6,10,3,12,9,5),\\
w&=(1,18,17,2,25,21,22,23,19,26,27,28,29,30),
\end{align*}
so $U$ is spanned by the four bit rows of the $u_a$ and $W$ by the five bit rows of the $w_b$. Enumeration gives the
parameters $[14,4,7]$ and $[14,5,6]$, and duals $[14,10,3]$ and $[14,9,3]$. Write $h_{U,a}$ and $h_{W,b}$ for the columns
of the reduced row-echelon bases of $U^\perp$ and $W^\perp$ with increasing pivot index. The check spaces are
$U\otimes W^\perp$ at the grids $00,11$ and $U^\perp\otimes W$ at $01,10$. A grid of one family meets a grid of the other
on a full line or not at all, and the orthogonal factors on that line give CSS commutation.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lllllll@{}}
\toprule
Error & Checks & Grids & Raw order & Tensor order & Column of $(a,b)$ & Primary code\\
\midrule
$Z$ & $H_X$ & $00,11$ & $00,11$ & $00,11$ & $u_a\otimes h_{W,b}$ & $W$, coordinate $b$\\
$X$ & $H_Z$ & $01,10$ & $01,10$ & $10,01$ & $w_b\otimes h_{U,a}$ & $U$, coordinate $a$\\
\bottomrule
\end{tabular}
\caption{The two syndrome conventions. The second tensor index varies fastest. The canonical $X$ syndrome also interchanges
the two blocks of $2448$ grid identifiers; physical sites never move.}
\label{tab:conventions}
\end{table}

\paragraph{Exact split rows} The raw measurement basis is fixed as follows. Read each group of
hexadecimal labels as one binary indicator row and each bracketed decimal list as functionals applied in that order by
binary dot product. Put
\begin{align*}
E&=357\ 238\ 018\ 0bc\ 09a\ 3bd\ 4569\ 245c\ 17ad,\\
D_0&=9ac\ 15c\ 13d\ 24b\ 149\ 02d\ 67a\ 038\ 578\ 36c,\\
D_1&=02d\ 16b\ 9ac\ 56d\ 45a\ 128\ 67a\ 04c\ 038\ 379.
\end{align*}
The two $H_X$ bases are $U[1,2,4,8]\otimes E$ at $00$ and $U[14,13,11,7]\otimes E$ at $11$; the $H_Z$ bases are
$D_0\otimes W[8,12,13,22,28]$ at $01$ and $D_1\otimes W[12,17,19,24,28]$ at $10$. The verifier reconstructs the ordered incidences and reduces the paired column lists. The
resulting invertible maps $P_i$ from raw blocks $M_i$ satisfy $P_0M_0=P_1M_1=T$, the common tensor basis. Of the $196$ raw
column pairs, $112$ differ for $H_X$ and all $196$ differ for $H_Z$, which is why parity sums must be formed in the common
basis (Section~\ref{sec:three}). 

\subsection{Ranks and logical witnesses}

Consider the words generated on both tags of $H_X$. Fix $b$ and let the four coefficients at every grid of each tag vary.
After the second tag is permuted by $s_b$, the equations that match their values read $u_a^{\top}(\alpha_g+\beta_{s_ag})=0$.
Highest-bit binary elimination gives rank $19{,}580=8M-4$, so only common constants survive, and across $b$ each of the four
constants must form a word of $W^\perp$. The two tags therefore intersect in a $36$-dimensional space. For $H_Z$ fix $a$,
use $w_b$ and right multiplication; the rank $24{,}475=10M-5$ leaves five constants, constrained across $a$ by $U^\perp$,
and the intersection has dimension $50$. Each single tag consists of disjoint grids of full local rank. Hence
\[
(\operatorname{rank}H_X,\operatorname{rank}H_Z)=(4895\cdot36,\;4895\cdot50)=(176{,}220,\;244{,}750),
\]
so that $k=n-176{,}220-244{,}750=58{,}838$.

Let $H=\langle h\rangle$ be the subgroup whose successive powers have indices $0,18,1854,73$. Define $r_a$ on twelve
labels by the groups $(9\mid1,4,9)$, $(220\mid2,7,12)$, $(1047\mid8,0,3)$ and $(51\mid13,5,6)$, meaning $r_a$ is the element
of index $9$ for $a\in\{1,4,9\}$, and so on. Put $\tau_a=(r_as_a)^{-1}$ and
\[
L_Z=\{(\tau_a h^j,\,a,\,0):0\le j<4,\ a\ne10,11\}.
\]
For $L_X$, close the element of index $183$ under right multiplication by $s_0s_b^{-1}$ for $b=1,8$; on the resulting
$136$ sources use $a=0$ and $b\in\{0,1,8\}$. Direct evaluation gives zero syndrome for both words, $|L_Z|=48$,
$|L_X|=408$, and $L_Z\cap L_X=\{35{,}868\}$, which proves that both are nontrivial logical operators. In particular no
deterministic decoder can always succeed at weight $24$: the two halves of $L_Z$ give identical observations.

\subsection{The exchange model}\label{sec:model-exchange}

A Pauli input is a pair $(e_X,e_Z)$ of binary supports whose union has size at most $t$; a $Y$ occupies one site. The
$Z$ channel carries $e_Z$ and is measured by $H_X$ on the $00$ and $11$ grids; the $X$ channel carries $e_X$ and is
measured by $H_Z$ on the $01$ and $10$ grids. A frame $f=(f_X,f_Z)$ \emph{succeeds} if $e_X+f_X\in\rowsp H_X$ and
$e_Z+f_Z\in\rowsp H_Z$, and it achieves \emph{physical recovery} if $f=e$.

\begin{definition}[Owners and exchanges]\label{def:model}
For each channel, one entire measured tag is fixed as owner: normally $00$ for $Z$ and $01$ for $X$ (the ``standard''
orientation), with $11$ and $10$ as the alternatives. The bit of a site is emitted by its unique owner grid, and no
sitewise reassignment is permitted. Each grid starts with its own perfect syndrome block, public incidence data and
input-independent advice. In one exchange every grid sends, along each labelled port, a message computed from its
state at the start of the exchange; messages cross one edge. There is no global signal, no external failure or commit
flag, and a grid may return any fixed local answer on a view that no promised input produces. For a radius $t$ and a
number of exchanges $r$, a decoder is \emph{$t$-correct} if its frame succeeds on every Pauli input of union weight at
most $t$. The joint radius $R_r$ is the largest such $t$; the physical radius is defined in the same way with physical
recovery.
\end{definition}

By induction on exchanges, the output of a grid after $r$ exchanges is a function of the blocks in its closed radius-$r$
ball; conversely, with unrestricted messages a grid can collect exactly those blocks by forwarding tagged records. The
\emph{view} of an owner after $r$ exchanges is therefore the list of blocks in that ball. Achievability statements use
the separate bipartite graph of each channel ($00$--$11$ for $Z$, $01$--$10$ for $X$); converse statements allow all six
pairwise links among the four corners of a site and joint processing of both channels, which only enlarges the views. A
grid keeps a distinct tag even when two group indices agree. We count the classical frame computation only.

Throughout, a difference $D$ between two candidate supports is \emph{invisible} at an owner $x$ if every block in the
view of $x$ vanishes on $D$, and $D$ \emph{touches} $x$ if it contains a site owned by $x$.

\section{Why local choices agree}\label{sec:agree}

\subsection{A contained-stabilizer criterion}

Fix one binary CSS component. Write $H$ for its measured check matrix, $S\subseteq\ker H$ for the stabilizers of the
error type, and $T_x$ for the sites owned by processor $x$; the sets $T_x$ partition the sites. A view of $x$ is a
specified set of syndrome blocks that includes the block of $x$ itself. Order supports first by weight and then
lexicographically by their increasing lists of site identifiers.

\begin{theorem}[Contained stabilizers]\label{thm:contained}
Let $t\ge0$. Suppose that for every owner $x$, every difference of weight at most $2t$ that touches $T_x$ and is
invisible at $x$ contains the support of a nonzero element of $S$. Let each owner compute the first support of weight at
most $t$ consistent with its view and emit only the bits of that support on $T_x$. Then on every input of weight at most
$t$ the assembled frame equals the first support of weight at most $t$ consistent with the full syndrome, and it differs
from the input by an element of $S$.
\end{theorem}

\begin{proof}
Let $e$ be the input, $\wt(e)\le t$. It is consistent with every view and with the full syndrome, so each owner's choice
$A_x$ and the global choice $A$ exist.

\emph{Agreement.} Suppose $A_x$ and $A$ differ somewhere on $T_x$. Their sum $\Delta=A_x+A$ has weight at most $2t$,
touches $T_x$, and is invisible at $x$ because both supports fit the view of $x$. By hypothesis $\Delta$ contains the
support $F$ of some nonzero $s\in S$. Every site of $F$ lies in exactly one of $A_x$ and $A$. Adding $s$ preserves the
constraints of either problem, since $s$ has zero syndrome. If $|A_x\cap F|>|F|/2$ then $A_x+F$ is lighter than $A_x$
and still fits the view of $x$, contradicting the choice of $A_x$; the same argument applies to $A$. Hence both meet $F$
in exactly $|F|/2$ sites. Let $f_0=\min F$. Exactly one of the two supports, call it $C$, misses $f_0$. The support
$C+F$ has the same weight as $C$, agrees with $C$ on all identifiers below $f_0$ and contains $f_0$, so it precedes $C$
in the order while solving the same problem. This contradicts the choice of $C$. Therefore $A_x$ and $A$ agree on
$T_x$ for every $x$, and the assembled frame is $A$.

\emph{Logical success.} The difference $D=A+e$ has zero syndrome and weight at most $2t$. If $D\ne0$, it touches some
owner $x$, and being globally silent it is invisible at $x$. The hypothesis gives a nonzero $s_1\in S$ with support
inside $D$, and $D+s_1=D\setminus\operatorname{supp}s_1$ is again globally silent and strictly lighter. Repeating this
expresses $D$ as a sum of elements of $S$.
\end{proof}

Only containment is required: an invisible difference need not be globally silent, and it may carry sites far outside
the view of $x$. The two halves of the proof use the hypothesis on different differences, one invisible locally and one
silent globally. The criterion is sufficient but not necessary; Appendix~\ref{app:pairs} gives the exact extension
criterion for partially informed owners and an example in which every pair test passes while no local rule exists.

\subsection{Lines, colours and silent grids}\label{sec:lines}

In each channel call $P$ the \emph{primary} code and $p$ its coordinate: $P=W$ with $p=b$ for $Z$ errors, and $P=U$ with
$p=a$ for $X$ errors. The \emph{colour} of a site is $u_a$ for $Z$ and $w_b$ for $X$, and its transverse label is the
other coordinate. A \emph{line} at a grid is the set of its fourteen sites with one fixed primary label. For a selection of
sites at a grid, let $z_p$ be the sum of the colours of the selected sites on line $p$. The grid is \emph{silent} if the
selection has zero measured block; by the tensor form of the checks, this holds exactly when each binary plane of the
list $(z_p)_p$ belongs to $P$. The raw bases give the same test through invertible transforms.

A silent grid is \emph{ordinary} if all $z_p=0$; since colours are distinct and nonzero, each occupied line then carries
at least three selected sites. Otherwise the grid is \emph{exceptional}. Let $d_1$ be the minimum weight of $P$ and
$d_2$ the minimum support of a two-dimensional subcode. An exceptional grid has at least $d_1$ lines with nonzero colour
sum, and at least $d_2$ such lines if its planes span rank at least two; at rank one all nonzero $z_p$ coincide.
Enumeration gives $(d_1,d_2)=(6,9)$ for $Z$ and $(7,11)$ for $X$.

\begin{lemma}[Finite geometry]\label{lem:geometry}
In each channel, at every grid of either measured tag, group the $196$ sites by their opposite endpoint in the channel
graph.
\begin{enumerate}[label=(\alph*),leftmargin=*]
\item Each group has distinct primary labels and distinct transverse colours.
\item Either one group has $14$ sites and every other group is a single site, or the largest one, two and three groups
hold at most $3$, $5$ and $7$ sites in total. The first case occurs at exactly $24$ grids of each tag.
\item For each primary label $p$, the graph formed by the sites with primary label $p$ is simple and has no
four-cycle.
\item At each of the $48$ grids per channel with a $14$-site group, for every set $Q$ of four primary labels, the columns on
the lines in $Q$ have rank $4c$, where $c=4$ for $Z$ and $c=5$ for $X$, and the ten columns of the $14$-site group outside
$Q$ raise this rank by exactly ten.
\item Every grid has at least $171$ distinct opposite neighbours.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is group cancellation: on a line the opposite endpoints $s_ags_b$ are distinct for distinct $a$, and similarly
for the other tags. The remaining parts are finite checks over all $4\cdot2448$ grids. For (c), each of the $2448$
sources of a fixed tag and label contributes $91$ unordered pairs of neighbours, and all $91M$ pairs are distinct. For
(d), each channel passes all $48\binom{14}{4}=48{,}048$ rank tests. The finite audit in Appendix~\ref{app:audit}
repeats every count from the printed definitions.
\end{proof}

By~(d), a silent selection at a grid with a $14$-site group that uses that group outside at most four primary labels is
not exceptional: after enlarging the exceptional labels to exactly four, the ten remaining group columns are independent
modulo the four full lines, so their coefficients vanish and fewer than $d_1$ lines stay active.

\subsection{The forced rectangle}

\begin{lemma}[Forced rectangle]\label{lem:rectangle}
Let $x$ be an owner and let $D$ be a set of at most $20$ sites that touches $x$ and has zero syndrome on every grid of
the closed two-hop ball of $x$ in its channel graph. Then the channel is $Z$, and $D$ contains a $3\times6$ rectangle $F$
that is the support of a product stabilizer of $U^\perp\otimes W$ on a single $01$ or $10$ grid. No site of $D\setminus F$
lies on a grid of the ball.
\end{lemma}

\begin{figure}[htbp]
\centering
\IfFileExists{figures/rectangle.pdf}{%
\includegraphics[width=\linewidth]{figures/rectangle.pdf}%
}{%
\begingroup\setlength{\unitlength}{1pt}\footnotesize\color{ink}
\begin{picture}(446,128)
\put(110,120){\makebox(0,0){\textbf{(a) Case I. Exceptional owner $x$}}}
\put(55,32){\color{paper}\rule{134pt}{66pt}}
\color{ink}
\put(66,106){\makebox(0,0){$y_{b_1}$}}
\qbezier(66,36)(66.0,65.0)(66,94)
\put(66,43){\circle*{4.5}}
\put(66,65){\circle*{4.5}}
\put(66,87){\circle*{4.5}}
\put(88,106){\makebox(0,0){$y_{b_2}$}}
\qbezier(88,36)(88.0,65.0)(88,94)
\put(88,43){\circle*{4.5}}
\put(88,65){\circle*{4.5}}
\put(88,87){\circle*{4.5}}
\put(110,106){\makebox(0,0){$y_{b_3}$}}
\qbezier(110,36)(110.0,65.0)(110,94)
\put(110,43){\circle*{4.5}}
\put(110,65){\circle*{4.5}}
\put(110,87){\circle*{4.5}}
\put(132,106){\makebox(0,0){$y_{b_4}$}}
\qbezier(132,36)(132.0,65.0)(132,94)
\put(132,43){\circle*{4.5}}
\put(132,65){\circle*{4.5}}
\put(132,87){\circle*{4.5}}
\put(154,106){\makebox(0,0){$y_{b_5}$}}
\qbezier(154,36)(154.0,65.0)(154,94)
\put(154,43){\circle*{4.5}}
\put(154,65){\circle*{4.5}}
\put(154,87){\circle*{4.5}}
\put(176,106){\makebox(0,0){$y_{b_6}$}}
\qbezier(176,36)(176.0,65.0)(176,94)
\put(176,43){\circle*{4.5}}
\put(176,65){\circle*{4.5}}
\put(176,87){\circle*{4.5}}
\put(34,87){\makebox(0,0){$x:a$}}
\put(34,65){\makebox(0,0){$x':a'$}}
\put(34,43){\makebox(0,0){$x'':a''$}}
\color{ink}
\put(110,21){\makebox(0,0){Rows are owners, columns are neighbours}}
\put(110,6){\makebox(0,0){$\sigma_ax=\sigma_{a'}x'=\sigma_{a''}x''$}}
\put(336,120){\makebox(0,0){\textbf{(b) Case II. Exceptional neighbour of $x$}}}
\put(281,32){\color{paper}\rule{134pt}{66pt}}
\color{sea}
\put(292,106){\makebox(0,0){$x_{b_1}$}}
\qbezier(292,36)(292.0,65.0)(292,94)
\put(292,43){\circle*{4.5}}
\put(292,65){\circle*{4.5}}
\put(292,87){\circle*{4.5}}
\put(314,106){\makebox(0,0){$x_{b_2}$}}
\qbezier(314,36)(314.0,65.0)(314,94)
\put(314,43){\circle*{4.5}}
\put(314,65){\circle*{4.5}}
\put(314,87){\circle*{4.5}}
\put(336,106){\makebox(0,0){$x_{b_3}$}}
\qbezier(336,36)(336.0,65.0)(336,94)
\put(336,43){\circle*{4.5}}
\put(336,65){\circle*{4.5}}
\put(336,87){\circle*{4.5}}
\put(358,106){\makebox(0,0){$x_{b_4}$}}
\qbezier(358,36)(358.0,65.0)(358,94)
\put(358,43){\circle*{4.5}}
\put(358,65){\circle*{4.5}}
\put(358,87){\circle*{4.5}}
\put(380,106){\makebox(0,0){$x_{b_5}$}}
\qbezier(380,36)(380.0,65.0)(380,94)
\put(380,43){\circle*{4.5}}
\put(380,65){\circle*{4.5}}
\put(380,87){\circle*{4.5}}
\put(402,106){\makebox(0,0){$x_{b_6}$}}
\qbezier(402,36)(402.0,65.0)(402,94)
\put(402,43){\circle*{4.5}}
\put(402,65){\circle*{4.5}}
\put(402,87){\circle*{4.5}}
\put(260,87){\makebox(0,0){$y_1:a_1$}}
\put(260,65){\makebox(0,0){$y_2:a_2$}}
\put(260,43){\makebox(0,0){$y_3:a_3$}}
\color{ink}
\put(336,21){\makebox(0,0){Rows are neighbours, columns are owner lines}}
\put(336,6){\makebox(0,0){$x_b\sigma_b=\sigma_{a_i}^{-1}y_i$}}
\end{picture}\endgroup%
}
\caption{The two ways a forced rectangle arises. (a) The owner $x$ is exceptional: its six sites share one transverse
label $a$ and occupy the lines $B$, where $1_B$ is a weight-six word of $W$; each ordinary neighbour $y_b$ carries a
zero-sum triple on line $b$, supplied by $x$ and two further exceptional owners. (b) A neighbour of $x$ is exceptional:
three exceptional neighbours of rank one each carry six sites on the lines $B$, and each line $b\in B$ is supplied by a
single ordinary owner line $(x_b,b)$. In both cases the $18$ sites lie on one grid of the other channel and form
$\{a,a',a''\}\times B$ with a zero-sum colour triple, a word of $U^\perp\otimes W$.}
\label{fig:rectangle}
\end{figure}

\begin{proof}
Call the owner tag the owner side and the other tag of the channel the relay side; write $\sigma_i=s_i$ for $00$
ownership and $\sigma_i=s_i^{-1}$ for $11$ ownership. The ball consists of $x$, its relay neighbours, and the owners at
distance two. Among owner grids of the ball touched by $D$, let $m$ be the number of exceptional ones and $k$ the number of
occupied (grid, line) pairs at ordinary ones. Owner grids partition the sites, so
\begin{equation}\label{eq:budget}
d_1m+3k\le20,\qquad\text{hence}\qquad m\le3\quad\text{and}\quad k\le6-2m .
\end{equation}
Every site at a relay neighbour $y$ of $x$ has its owner in the ball. The sites at $y$ are therefore supplied by the $m$
exceptional owners and by the $k$ ordinary owner lines, and each ordinary owner line contributes at most one site to
$y$, on its own label, because the endpoints of a line are distinct.

\emph{Step 1: if $m\ge1$, no neighbour of $x$ is exceptional.} Suppose $y$ is an exceptional neighbour. It has at least
$d_1\ge6$ active labels, of which at most $k$ are used by ordinary owner lines, so at least $6-k\ge2m$ active labels are
supplied entirely by exceptional owners. If one of these owners meets $y$ in a $14$-site group, every other group at $y$
is a single site by Lemma~\ref{lem:geometry}(b), so at most $k+m-1\le4$ labels use anything but that group; the rank test
of Lemma~\ref{lem:geometry}(d) rules this out. Otherwise the $m$ exceptional owners supply at most $2m+1$ sites by
Lemma~\ref{lem:geometry}(b), so at most $k+2m+1\le7$ labels are active at $y$, fewer than $d_2$, and $y$ has rank one. Among the
at least $2m$ labels supplied only by exceptional owners, at least $2m-1$ carry a single site, and for $m=1$ all of them
do, because one group has distinct primary labels. In every case there are more than $m$ such single sites, so two of them
come from the same exceptional owner and are parallel. Rank one forces their colours to be equal, while
Lemma~\ref{lem:geometry}(a) forces them to differ. This contradiction proves Step 1, and leaves two cases.

\emph{Step 2 (Case I): every neighbour of $x$ is ordinary.} If $x$ were ordinary, one of its occupied lines $b$ would
reach at least three neighbours, each of which needs two further owners on line $b$. By Lemma~\ref{lem:geometry}(c) these
six owners are distinct from each other and from $x$, and seven silent occupied owners cost at least $21$ sites. Hence $x$
is exceptional. Each of its sites in $D$ uses a different (neighbour, label) pair, and each pair costs three sites on the
relay side, which also partitions the sites; so $x$ carries at most six sites of $D$. This excludes $X$, where $d_1=7$,
and in $Z$ forces exactly six active labels $B$, one site each. Six active lines are fewer than $d_2=9$, so $x$ has rank
one: its six sites share one transverse label $a$, and $1_B\in W$. Each of the six neighbours $y_b$ carries a zero-sum
triple on line $b$ and needs two owners besides $x$. If $m\le2$, every such line would need an ordinary owner, forcing
$k\ge6>6-2m$. Hence $m=3$ and $k=0$, and each line $b\in B$ at $y_b$ holds one site of each of $x,x',x''$.
Each of $x'$ and $x''$ carries at most $20-6-6=8<d_2=9$ sites, since the other two exceptional owners
each carry at least six, so both have rank one. Thus each has a constant transverse label on its singleton
lines, and this same label applies to all six indicated sites, since cancelling $\sigma_b$ at the common
neighbour gives $\sigma_ax=\sigma_{a'}x'=\sigma_{a''}x''$, determining $a'$ and $a''$ independently of $b$. The $18$
sites form the rectangle $\{a,a',a''\}\times B$ on one $10$ grid (for $00$ ownership) or $01$ grid (for $11$ ownership),
and the silence of $y_b$ gives $u_a+u_{a'}+u_{a''}=0$. Thus the rectangle is $1_{\{a,a',a''\}}\otimes1_B\in U^\perp\otimes
W$; see Figure~\ref{fig:rectangle}(a).

\emph{Step 3 (Case II): some neighbour of $x$ is exceptional.} By Step 1, $m=0$. The exceptional neighbour needs at least
$d_1$ active labels, each supplied by ordinary owner lines, so $k\ge d_1$; with $k\le6$ this forces $Z$ and $k=6$. The six
owner lines carry six distinct labels $B$, and each $b\in B$ is carried by a single owner line $(x_b,b)$. Consequently
every neighbour of $x$ has at most one site per label, so every touched neighbour is exceptional, carries exactly six
sites, and has rank one with a constant transverse label; again $1_B\in W$. Since $m=0$, the owner $x$ is ordinary, and
an occupied line of $x$ reaches at least three such neighbours; four would cost $24$ sites. Call them $y_i$ with
transverse labels $a_i$, $i=1,2,3$. At each $b\in B$ all three use the unique owner line $(x_b,b)$, so
$x_b\sigma_b=\sigma_{a_i}^{-1}y_i$ does not depend on $i$ or $b$. The three labels are distinct and their colours sum to
zero on the occupied line of $x$. This is a rectangle of the same type on one $01$ grid (for $00$ ownership) or $10$ grid
(for $11$ ownership); see Figure~\ref{fig:rectangle}(b).

\emph{Step 4: the remainder.} In both cases remove $F$. It is a stabilizer and hence globally silent. The at most two
remaining sites cannot touch a grid of the ball: such a grid is silent for $D$ and for $F$, hence for the one or two
remaining sites, whose columns are distinct and nonzero.
\end{proof}

\begin{corollary}[Two exchanges]\label{cor:two}
With two exchanges and standard or alternative ownership:
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item in the $Z$ channel, any fit of weight at most $8$ to an owner's view agrees with the input on the owner's sites,
and the rule of Theorem~\ref{thm:contained} with $t=10$ recovers every input of weight at most $10$ logically;
\item in the $X$ channel, any fit of weight at most $10$ to an owner's view agrees with the input on the owner's sites;
\item for every $r\ge2$ the physical radius is exactly $8$ for $Z$ and $10$ for $X$, even with all six links and joint
processing;
\item $R_2\ge10$, and hence $R_2(Z)\ge10$ and $R_2(X)\ge10$, with no distance bound.
\end{enumerate}
\end{corollary}

\begin{proof}
The view after two exchanges is the closed two-hop ball. Two fits of weight at most $w$ differ by at most $2w$ sites; if they
disagree at $x$ their difference touches $x$ and is invisible there. For $w=8$ in $Z$ and $w=10$ in $X$,
Lemma~\ref{lem:rectangle} rules out such a difference ($16<18$, and no $X$ difference exists through twenty), which gives
the physical statements of (i) and (ii). For $t=10$ in $Z$, the lemma supplies the contained stabilizer required by
Theorem~\ref{thm:contained}; a globally silent difference of at most $20$ sites is exactly the rectangle, because one or
two sites cannot be globally silent. This proves (i) and, together with (ii) applied to each component, (iv).

For (iii), more exchanges only enlarge views, so the two-exchange decoders keep working. Conversely the local stabilizer
products have minimum weights $3\cdot6=18$ for $Z$ and $7\cdot3=21$ for $X$. Splitting such a stabilizer into $9+9$ or
$10+11$ sites gives two inputs with identical syndromes on every grid, so no decoder, whatever it sees, identifies both.
\end{proof}

Physical identification therefore stops at two exchanges, and every further exchange buys only logical radius: in $Z$
logical recovery already separates from physical identification at two exchanges ($10>8$), whereas in $X$ the two radii
coincide through two exchanges ($1,4,10$) and separate at the third ($\ge23>10$). The argument also covers a repeated owner carrying several ordinary lines, since $k$
counts lines together with their grid.

\section{Local views and sharp converses}\label{sec:achieve}

\paragraph{Zero exchanges} With at most one error per channel, an owner either finds the column of a single site in
its own block and returns that site, or returns nothing. Columns are distinct and nonzero, so this is exact at radius
one.

\paragraph{One exchange} Let every relay send its block to its owners. No nonempty silent selection at an owner uses
only two neighbour groups: two small groups offer at most five sites by Lemma~\ref{lem:geometry}(b), too few for an
exceptional grid, and an ordinary occupied line needs three distinct groups; if one group has $14$ sites, the rank test
applies with at most one exceptional label. Hence if two fits of weight at most four differ at an owner, their silent
difference meets at least three neighbours. Each of them is silent, so each costs at least three sites, and the relay
tag partitions the sites: nine sites would be needed, but the difference has at most eight. Any fit to the one-hop view
therefore identifies the owner's bits. Sending the raw $36$- or $50$-bit block with a $16$-bit header takes at most $66$
bits; Theorem~\ref{thm:onework} gives an $18$-bit schedule that also meets the word budget.

\paragraph{Two exchanges with $147$ bits and uncapped local work} In exchange one, send the raw block along every
incident port in both directions. A relay then knows the blocks of its at most $196$ distinct adjacent owners. For each of
these blocks it takes a minimum local explanation. Because owner grids are disjoint, the explanations have total size at
most $|e|\le10$. Index local cells by sorted neighbour and slot, and pad this universe to $196^2$ cells. In exchange two the
relay sends on every port the rank of the union of the explanations, ordered first by size and then in colex order; for a
sorted zero-based subset $i_1<\dots<i_k$ the rank within its size is $\sum_{j=1}^k\binom{i_j}{j}$, by grouping subsets by
their largest element. The payload has length
\[
\Bigl\lceil\log_2\sum_{j=0}^{10}\binom{196^2}{j}\Bigr\rceil=131,
\]
and with the $16$-bit header the message has $147$ bits. Public incidence fixes the slot map, so each owner reconstructs
the two-hop blocks from the explanations and already holds the one-hop blocks: it obtains exactly the view used in
Corollary~\ref{cor:two}. Empty explanations decode to zero.

\subsection{A general parity test}\label{sec:converse}

\begin{proposition}[Pair test]\label{prop:pairtest}
Fix either pure channel: $(H_{\rm meas},H_{\rm stab})=(H_X,H_Z)$ for a pure-$Z$ difference $J$, or
$(H_Z,H_X)$ for a pure-$X$ difference $J$. Split the sorted sites of $J$ into inputs $E,F$ of sizes
$\lfloor|J|/2\rfloor$ and $\lceil|J|/2\rceil$. Start from the set of grids on which $H_{\rm meas}J$ is nonzero and
expand it synchronously $r$ times in the graph with all six links at every site. If some binary vector $P$ satisfies
\[
H_{\rm stab}P=0,\quad J^{\top}P=1,\quad\text{and every site of $P$ has its owner outside the expanded set,}
\]
then no $r$-exchange decoder, with unbounded messages and unbounded local work, succeeds on both $E$ and $F$.
\end{proposition}

\begin{proof}
Outside the expanded set the local histories under $E$ and $F$ agree, by induction on exchanges; the fresh frontier at
every step prevents a message from crossing two edges in one exchange. If both outputs succeeded, their channel frames
would sum to $J$ modulo $\rowsp H_{\rm stab}$, and $P$, which annihilates $\rowsp H_{\rm stab}$, would pair oddly with
that sum. The owners of the sites of $P$ emit the same bits on both inputs, so the sum pairs evenly with $P$. This is a
contradiction.
\end{proof}

The probe $P$ may be heavy: it tests a whole linear parity of the output and is never a decoder input.

\subsection{Pure-\texorpdfstring{$Z$}{Z} and pure-\texorpdfstring{$X$}{X} converse pairs}

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}crlrrrrrr@{}}
\toprule
Channel & $r$ & Owner & $|J|$ & Split & Changed grids & Visible owners & $|P|$ & $P\cap J$\\
\midrule
$Z$ & 0 & 00 & 3 & $1+2$ & 3 & 0 & 408 & $\{0\}$\\
$Z$ & 0 & 11 & 3 & $1+2$ & 3 & 0 & 408 & $\{21{,}562\}$\\
$Z$ & 1 & 00 & 9 & $4+5$ & 6 & 6 & 408 & $\{0\}$\\
$Z$ & 1 & 11 & 9 & $4+5$ & 6 & 6 & 408 & $\{21{,}562\}$\\
$Z$ & 2 & 00 & 21 & $10+11$ & 9 & 1,124 & 7,835 & $\{448{,}106\}$\\
$Z$ & 2 & 11 & 21 & $10+11$ & 9 & 1,124 & 7,691 & $\{168{,}752\}$\\
$Z$ & $\ge3$ & either & 48 & $24+24$ & 0 & 0 & 408 & $\{35{,}868\}$\\
\midrule
$X$ & 0 & 01 & 3 & $1+2$ & 3 & 0 & 4,110 & $\{983\}$\\
$X$ & 0 & 10 & 3 & $1+2$ & 3 & 0 & 4,216 & $\{1{,}571\}$\\
$X$ & 1 & 01 & 9 & $4+5$ & 6 & 6 & 4,110 & $\{983\}$\\
$X$ & 1 & 10 & 9 & $4+5$ & 6 & 6 & 4,216 & $\{1{,}571\}$\\
$X$ & 2 & 01 & 21 & $10+11$ & 12 & 1,462 & 4,110 & $\{983\}$\\
$X$ & 2 & 10 & 21 & $10+11$ & 12 & 1,462 & 4,216 & $\{1{,}571\}$\\
\bottomrule
\end{tabular}
\caption{Pure-$Z$ and pure-$X$ converse pairs. Visible owners are channel owners inside the expanded set; the counts are identical with the bipartite
channel graph and with all six links. At $r=2$, the homogeneous systems have
nullities $478$ and $493$ in $Z$, and $1{,}108$ in both orientations of $X$. Each displayed singleton is the intersection of the recomputed probe with its specified difference.}

\label{tab:pairs}
\end{table}

\paragraph{Pure-$Z$ constructions for $r\le1$} At the identity owner take the transverse labels $a\in\{0,1,10\}$, whose colours
$1,2,3$ sum to zero. Set $B=(0,1,8)$ for $00$ ownership and $B=(2,3,8)$ for $11$ ownership, and let $b$ be its first entry.
The three sites $(a,b)$ at the identity owner form the three-site test. For nine sites, complete the same colour triple on
line $b$ at each of the three opposite grids. For both tests the probe consists of the cells $(0,j)$, $j\in B$, at the
owners in the $136$-element subgroup generated by the elements $\sigma_j\sigma_b^{-1}$, with the orientation convention of
Lemma~\ref{lem:rectangle}.

\paragraph{Physical identification in the $X$ channel}
For an $X$ owner in either orientation, fix any primary label $a$ and take the three transverse
labels $b=0,1,8$. Their colours satisfy $1\oplus18\oplus19=0$.
Splitting this triple as $1+2$ gives the same initial block at the owner. For one exchange
complete the same transverse triple at each of its three distinct relays.
The six new sites have distinct other owners by simplicity and absence of four-cycles in the
fixed-primary graph. All adjacent relays now see zero difference. Other-channel blocks are
unchanged, even with all six links. A $4+5$ split therefore gives the owner identical views
and different physical bits, proving the physical $X$ upper bounds at $r\le1$ without a logical probe.

\paragraph{Pure-$Z$ constructions for $r=2$} Retain seven of the sixteen owner triples of a weight-$48$ support
\[
L_{Hx,b}=\{(\tau_ahx,\,a,\,b):h\in H,\ a\ne10,11\}
\]
from Appendix~\ref{app:logical}. For $00$ ownership take $x$ the identity and $b=8$, and keep the owner grids of index
$105,183,571,930,1309,1733,2286$. For $11$ ownership take $x$ of index $643$ and $b=10$, and keep the owner grids of index
$194,307,612,1371,1617,2094,2172$. The first ten of the $21$ retained sites, in increasing identifier order, form $E$ and
the other eleven form $F$. Their blocks differ at nine opposite grids; two expansions reach $1{,}124$ owners and leave
$1{,}324$ hidden. To build a probe, fix the left label $a_0$ of the smallest difference site with a hidden owner. At each
hidden owner, choose a word of $W^\perp$ on the line $a_0$; this clears the $W$ factor at the corresponding $10$ grid for
$00$ ownership, or $01$ grid for $11$ ownership. Eliminate the remaining five-bit $W$ sums at the grids of the other tag
while tracking the parity on $J$; a solution of parity one is an odd probe. The homogeneous system has nullity $478$ for
$00$ ownership and $493$ for $11$ ownership, and the parity functional is not in its row space.

\paragraph{Pure-$X$ trees and common probes for $r\le2$}
Fix the primary label $a_0=0$ and the transverse triple $B=(3,5,7)$, whose $W$ colours satisfy
$2\oplus21\oplus23=0$. In either $X$ orientation ($01$ or $10$), let $J_0$ be the three sites $(a_0,b)$, $b\in B$, at the
root owner of index $0$. Complete the same triple on line $a_0$ at each of its three opposite relays to form $J_1$ of size
$9$, and complete the same triple again on line $a_0$ at each of the six outer owners of $J_1$ to form $J_2$ of size $21$.
In both orientations $J_2$ realizes the $22$-vertex tree of Figure~\ref{fig:stops21} with no leaf collisions, giving $12$
changed degree-one relays, $1{,}462$ visible owners at $r=2$ and $986$ hidden owners (including owner $0$). Because the
visible owner sets at $r=0,1,2$ are nested ($\varnothing\subset\text{the $6$ outer owners}\subset\text{$1{,}462$ owners}$),
one probe suffices for all three rounds. Fix the transverse label $b_0=3$. At each of the $986$ owners hidden at $r=2$,
choose a word of $U^\perp$ across $a\in\{0,\dots,13\}$ on column $b_0$; this clears the $U$ factor automatically at the
shared $00$ grid for $01$ ownership, or $11$ grid for $10$ ownership. Eliminating the remaining four-bit $U$ sums at the
grids of the opposite stabilizer tag ($10\cdot986=9{,}860$ variables, homogeneous rank $8{,}752$ and nullity $1{,}108$ in
each orientation) while tracking parity on $J_2$ yields an odd probe $P$ of weight $4{,}110$ (for $01$) or $4{,}216$
(for $10$). Since $J_0\subset J_1\subset J_2$ and $P\cap J_2$ is the single root site $(a_0,b_0)$ ($983$ for $01$,
$1{,}571$ for $10$), the same probe $P$ certifies $R_0(X)\le1$, $R_1(X)\le4$ and $R_2(X)\le10$.

\paragraph{Three or more exchanges} The two halves of $L_Z$ have identical global syndromes, and $L_X$ meets $L_Z$ in the
single site $35{,}868$; no number of exchanges separates them, giving $R_r\le R_r(Z)\le23$. Likewise, splitting a
minimum-weight nontrivial $X$ logical operator of weight $d_X$ into $\lfloor d_X/2\rfloor+\lceil d_X/2\rceil$ sites and
pairing it against an anticommuting $Z$ logical operator gives $R_r(X)\le\lfloor(d_X-1)/2\rfloor$ for every $r\ge0$, while
running Construction~B in the $X$ channel alone with target $t=\lfloor(d_X-1)/2\rfloor$ (Section~\ref{sec:three})
achieves $R_r(X)\ge\lfloor(d_X-1)/2\rfloor$ for every $r\ge3$.

The differences in Table~\ref{tab:pairs} have splits $1+2$, $4+5$, $10+11$ and $24+24$. They bound logical recovery and hence physical
recovery in each channel, giving the upper bounds in Theorem~\ref{thm:main}. The constructions below complete the proof. The two orientations need separate tests.

\subsection{Why the construction stops at 21}

\begin{figure}[htbp]
\centering
\IfFileExists{figures/stops21.pdf}{%
\includegraphics[width=0.62\linewidth]{figures/stops21.pdf}%
}{%
\begingroup\setlength{\unitlength}{1pt}\footnotesize\color{ink}
\begin{picture}(292,156)
\put(31,73){\makebox(0,0){hidden owner}}
\put(125,147){\makebox(0,0){silent triples}}
\put(194,150){\makebox(0,0){six owners}}
\put(266,73){\makebox(0,0){\shortstack{12 further\\sites}}}
\put(68,73){\circle*{7}}
\qbezier(68,73)(97.5,49.0)(127,25)
\put(127,25){\color{sea}\circle*{6}}
\qbezier(127,25)(158.5,19.0)(190,13)
\put(190,13){\circle*{5}}
\qbezier(190,13)(209.0,16.0)(228,19)
\qbezier(190,13)(209.0,10.0)(228,7)
\qbezier(127,25)(158.5,31.0)(190,37)
\put(190,37){\circle*{5}}
\qbezier(190,37)(209.0,40.0)(228,43)
\qbezier(190,37)(209.0,34.0)(228,31)
\qbezier(68,73)(97.5,73.0)(127,73)
\put(127,73){\color{sea}\circle*{6}}
\qbezier(127,73)(158.5,67.0)(190,61)
\put(190,61){\circle*{5}}
\qbezier(190,61)(209.0,64.0)(228,67)
\qbezier(190,61)(209.0,58.0)(228,55)
\qbezier(127,73)(158.5,79.0)(190,85)
\put(190,85){\circle*{5}}
\qbezier(190,85)(209.0,88.0)(228,91)
\qbezier(190,85)(209.0,82.0)(228,79)
\qbezier(68,73)(97.5,97.0)(127,121)
\put(127,121){\color{sea}\circle*{6}}
\qbezier(127,121)(158.5,115.0)(190,109)
\put(190,109){\circle*{5}}
\qbezier(190,109)(209.0,112.0)(228,115)
\qbezier(190,109)(209.0,106.0)(228,103)
\qbezier(127,121)(158.5,127.0)(190,133)
\put(190,133){\circle*{5}}
\qbezier(190,133)(209.0,136.0)(228,139)
\qbezier(190,133)(209.0,130.0)(228,127)
\end{picture}\endgroup%
}
\caption{Why the triple-retention construction cannot go below 21 sites. A hidden owner holding a difference site
carries its whole owner triple. Its three opposite triples must be silent, hence full. Their six other owners are
distinct by the absence of four-cycles (Lemma~\ref{lem:geometry}(c)), and each contributes two further sites. The
$3+6+12$ edges count sites; the twelve outgoing edges may meet again off the diagram. The obstruction also needs an odd
dual probe.}
\label{fig:stops21}
\end{figure}

Within a single support with whole owner triples retained, a hidden difference site forces its entire owner triple; the
three adjacent opposite triples must be silent and therefore full, and their six other endpoints are distinct, forcing six
more owner triples (Figure~\ref{fig:stops21}). Every separating pair of this kind therefore has at least $21$ sites, so the
$10+11$ split is optimal within the family, while Lemma~\ref{lem:rectangle} excludes every smaller logical obstruction
of any kind.

\paragraph{Five deleted triples} Deleting only five triples already separates at radius $17$. Over all $8{,}568$ supports
and all $\binom{16}{5}=4{,}368$ deletion sets, the necessary condition that some retained owner sees no changed relay
holds for $7{,}638{,}240$ of the $37{,}425{,}024$ choices in each orientation. Two explicit choices pass the probe test: on
$L_{H,1}$, delete the $00$ owner triples of index $66,105,183,565,751$, or the $11$ owner triples of index
$185,410,415,1801,1835$. The first $16$ of the $33$ remaining sites form $E$. The changes reach eight opposite grids and
leave $1{,}407$ and $1{,}405$ hidden owners, and odd probes exist with single common sites $94{,}907$ and $111{,}931$.
The $21$-site pairs give a sharper obstruction at radius $11$.

\section{Ten errors in two exchanges under all five limits}\label{sec:ten}

The challenge is to replace minimisation over a two-hop view by a short computation.
A relay can reveal the relevant line sums or identify a single grid
containing at least eight errors. In the first case, each owner uses
binary projections to assign a reliability to every row. The projections count
an error outside a designated row in exactly a quarter of the samples.
This makes a distance-three correction on the fourteen row syndromes
possible with only two linear solves. The use of reliability to select
erasures goes back to Forney's generalised minimum-distance decoding~\cite{Forney}.
Here the reliabilities are certified by the measured columns themselves.
In both cases a final ambiguity involves at most one grid per owner.

\begin{theorem}[Bounded two-exchange decoding]\label{thm:ten}
With perfect measured blocks and the standard owners, the two-exchange
joint radius under the five limits equals ten. The decoder identifies the
$X$ component exactly and returns the $Z$ component modulo stabilizers.
The following reservations hold simultaneously.
\end{theorem}

\begin{center}
\begin{tabular}{@{}lrr@{}}\toprule
Quantity & Allowed & Proved upper bound\\\midrule
Synchronous exchanges & 3 & 2\\
Framed bits per directed port in an exchange & 256 & 175\\
Word operations per grid, both exchanges together & 65,536 & 60,808\\
Mutable bytes per grid & 65,536 & 25,792\\
Shared immutable bytes, both channels & 67,108,864 & 51,880,960\\\bottomrule
\end{tabular}
\end{center}

The third exchange permitted by the general budget is unused.
The $60{,}808$ operations are an \emph{analytical instruction reservation}
on an abstract 64-bit word machine with idealised shared read-only
memory. They do not represent a compiled hardware instruction trace.
The ordinary owner path including a grid solve reserves $58{,}354$
operations, and the signalling path including a grid solve reserves
$30{,}156$. Appendix~\ref{app:tenbill} gives the full accounting.
The radius is sharp. No minimality is claimed for packet width or work.
Neither direction of this result imports the minimum distance.

\subsection{Conventions and messages}
Use the primary labels and colours of Section~\ref{sec:lines}.
In the projection formulas $r$ denotes the dimension of the colour space.
\begin{center}
\begin{tabular}{@{}lccclccc@{}}\toprule
Error & Owner & Relay & $(p,t)$ & Colour $c_t$ & Primary $P$ & $r$ & $b_0$\\\midrule
$Z$&00&11&$(b,a)$&$u_t$&$W$&4&9\\
$X$&01&10&$(a,b)$&$w_t$&$U$&5&10\\\bottomrule
\end{tabular}
\end{center}
The indices $p,t$ are primary and transverse, respectively.
A line fixes $p$. A row fixes $t$. Put $r=\dim\langle c_t\rangle$,
$b_0=14-\dim P$, and let $h$ be the primary parity map at the owner.
Write $h_p=h(e_p)$. For a binary row vector $v$, define
$\delta(h(v))=\min_{w\in P}|v+w|$, where bars count ones. The two
colour sets have distinct nonzero elements. Enumeration gives
minimum weights $6,7$ for $W,U$ and least support unions of two
independent words $9,11$, respectively. The radius-two covering
property for colours persists after deleting any one colour. All these
finite checks use the two lists in Section~\ref{sec:model}.

Here $h$ uses the primary check basis of the owner, namely $E$ for $Z$
or $D_0$ for $X$ in Section~\ref{sec:model}. Express each raw block in
the common coordinates with column $c_t\otimes h_p$ at $(p,t)$.
This is a local basis change from Table~\ref{tab:conventions}.
For a list of line sums $z=(z_p)_p$ write
$H(z)=\sum_p z_p\otimes h_p$.

For this construction only, refine the weight order by the lexicographic
order on increasing lists of $(t,p,\mathrm{site})$. At equal weight the
support containing the least differing label wins. All label pairs on
one stabilizer grid are distinct. A $Y$ counts once in the input union,
so the weight-ten promise holds for each binary component separately.

\paragraph{Cost model}
We count the sum $A+R+W$ of 64-bit primitives, data-word reads
and data-word writes at each processor, including initialization,
private storage traffic and communication. The program uses fixed offsets and unrolled control, with no
interpreter. A dynamic address, shift, XOR, mask, comparison, select,
branch, bit scan or population count costs an ALU unit. ALU operands
resident in registers need no memory access. Every send adds a
primitive and reads the transmitted words. Each arrival writes
the corresponding words. Every processor pays for both barriers.
Cold storage includes registers, all buffers, the input, status and
the four frame limbs. Static advice is shared and input independent. Each grid receives exactly its own raw word, including zeros, from an owner-first array of $2M$ words per channel.
There is no shared mutable state, oracle or global commit signal.
A local failure off the promise can return zero. Finite loop guards
prevent a malformed view from launching a larger search.

\paragraph{Wire format}
Each owner first sends its measured word on every port. Use a 16-bit
header of opcode one and length 50, padding a short channel with zeros.
The relay receives words indexed by $(p,t)$ in the same labelling.
In the opposite direction the payload contains the following fields.
\begin{center}
\begin{tabular}{@{}lr@{}}\toprule
Field sent on port $(p,t)$ & Bits\\\midrule
Relay colour sum on line $p$, or zero on ambiguity & 5\\
Transverse ambiguity index $\alpha$, or 15 when unique &4\\
Raw relay syndrome &50\\
Raw owner block received on port $(p,p)$ &50\\
Raw owner block received on port $(t,t)$ &50\\\bottomrule
\end{tabular}
\end{center}
The first message has $16+50=66$ bits. Use opcode one and length 159 for the response, which takes 175 bits with its header. Pack the header, colour,
index and low 39 relay bits in word one. Put the first diagonal block
and high eleven relay bits in the low 61 bits of word two. Split the
second diagonal block between the last three bits of word two and
the first 47 bits of word three. We explain first why a relay can provide this guarantee,
then how diagonal forwarding makes a bounded owner calculation possible.

\subsection{A relay either recovers its colours or identifies a grid}
\label{sec:relay}

A relay sees the raw syndrome of each adjacent owner after the first exchange.
The challenge is to recover the relay's fourteen colour sums $z_p$. The raw
relay syndrome only specifies each binary plane of this list modulo $P$.
We give the relay a small search over its incident ports. The search may
include spurious solutions. The proof uses the structure of those solutions.

\begin{lemma}[Relay alternative]\label{lem:alt}
For every input through weight ten, a relay can return its true list, or
signal a transverse index $\alpha$. In the latter case the channel is $Z$,
and at most two actual errors lie outside the $01$ grid $K$ with index
$s_\alpha^{-1}y$, where $y$ is the $11$ relay. Among owners adjacent to
$y$, at most one error lies outside $K$. This conclusion holds
for every promised explanation of the relay's data.
\end{lemma}

\paragraph{Port groups and anchors}
Group ports by their adjacent owner. Within a group the primary indices
are distinct, as are the transverse colours. At each of the two relay
tags, the largest group has size $2,3,14$ at respectively $1848,576,24$
grids. A group of size three is unique when present, and all companions
of a group of size fourteen have size one. These are finite incidence
checks in the relay verifier.

For owner $u$ let $A$ be a deterministic minimum explanation of its
block if one exists through weight two. Write $k=|A|$, or $k=3$ on a
miss, in which case take the empty pattern as a placeholder.
Start the group proposal at the restriction of $A$ to the group, at
price $k$. Apply the following options. In each group choose at most
one nontrivial option, then allow arbitrary individual toggles
anywhere at three units apiece. The total price may not exceed ten.
Prices are search weights, distinct from machine charges.
\begin{enumerate}
\item If $k=1,2$, toggle one group bit on a primary line present
in $A$ for one extra unit. It is free if $A$ consists of a pair on
that line.
\item Alternatively, set the group arbitrarily at total price $6-k$.
For a singleton group with $k=0,1$ the individual toggle already
dominates this option. For $k=0$ and group size two the same holds
using two toggles. For $k=0$ and size three add just the option of
toggling all three at price six. At $k=3$ use the arbitrary group.
\end{enumerate}
When several options give the same group bits retain the cheapest.
Keep proposals matching the relay syndrome and consider their lists
of colour sums.

\begin{proof}[Proof of Lemma~\ref{lem:alt}]
A silent local difference of size below six is either empty or confined
to one primary line with at least three cells. Indeed all its planes
vanish by $d(P)\ge6$, and each occupied zero-colour line costs three.
Let $e$ be the actual support at an owner, $a=|e|$. If $a+k\ge6$,
the arbitrary option suffices for its true group bits. Otherwise
$e\mathbin\triangle A$ is as just described, so at most one group bit
changes. On a line disjoint from $A$ a change costs at least three
additional cells. With one anchor cell on that line it costs at least
one extra cell. With two, minimality suffices. This proves inclusion
of the true list.

Compare the actual group bits with any retained proposal, assigning
to it group price $b$ including the individual toggles there. If $l$
bits differ, then
\[
 l=1\Longrightarrow a+b\ge3,\qquad
 l\ge2\Longrightarrow a+b\ge6 .
\]
Further, when $l=1$ on line $p$ and $a+b\le5$, at most
$\lfloor(a+b-3)/2\rfloor$ actual cells at this owner lie off $p$.
Here is a direct check. Only $a+b\le5$ matters, and $a,b\ge k$.
The arbitrary option is excluded. For $k=0$ the true support,
if nonempty, costs at least three, as does any proposed change.
Only one can be nonempty. For $k=1$, a generic three-unit change
forces $a=1$ and $b=4$, leaving room for the anchor off the changed
line. Without that change the proposal can move only on the anchor
line. If the actual difference is on another line, $a\ge4$, the
proposal is the anchor, and there is just one cell off that line.
On the anchor line at least one of $a,b$ is at least two and no
actual cells are elsewhere. For $k=2$ both prices are at least two
and at most one is three. For a same-line anchor both changes are
on its line, if present. For a split anchor any change uses one
extra unit on one of its lines, leaving at most one actual cell
elsewhere. This proves the assertions even for a proposal that does
not extend to an owner explanation.

Suppose the proposed colour list differs from truth.
The list difference has a nonzero plane in $P$, so it needs at
least six active labels. If a size-fourteen group changes in two
or more places, at most four other labels can change, since the
sum of actual and proposed prices is at most twenty. This is
impossible. Indeed, modulo the span of the fourteen columns, two
off-group subsets of size at most two with equal quotient syndrome
have identical colour sums after restoring the group correction.
This also follows directly from Lemma~\ref{lem:geometry}(d) by extending the off-group labels to four. The verifier compares every such collision. Split at most four
off-group cells into two such subsets. This proves the required
exclusion because all other groups are singletons.

In the remaining cases, each change costs at least three per bit
except possibly the sole three-bit group changing in all three
positions, which costs at least six. Thus there are at most seven
changed cells. The list difference has rank one since the smallest
union of supports of independent planes has size nine in $W$ and
eleven in $U$. In the seven-cell case at least two of the three
parallel changes must be singletons on their labels, since there
are at least six active labels. They would need equal colours, an
impossibility. With six cells all are singletons with one common
transverse index $\alpha$. This forces $Z$ and six distinct owners.

For these six owners the total slack over $6\cdot3$ is at most
two. Their changed lines belong to the single $01$ grid stated
in the lemma. Our off-line bound charges two units of slack for
each actual cell outside it at these owners. At any other adjacent
owner a single cell needs a nonzero syndrome and therefore consumes
at least two units including the proposal. Two or more cells there
would cost at least three, since two cells cannot be silent. There
is consequently at most one outsider on all adjacent owners together.
Each actual cell on an unseen owner costs only one unit of slack.
This gives the two bounds stated in the lemma. In particular $K$
contains at least eight actual errors. It is unique since $01$ grids
partition the sites. If the algorithm finds two different lists,
at least one differs from the true list. All differences from truth
use the same $K$ and hence the same colour. The first nonzero entry of the XOR of any two distinct lists therefore determines $\alpha$.
\end{proof}

\subsubsection{How to run the relay search within the budget}
\label{sub:bill}
Use binary search in sorted, padded dictionaries. A mask for a cell
$(p,t)$ is its raw column at the relay, together with the packed field
$c_t$ at $p$ in the colour list. The latter takes at most two words.
XORing these masks into the relay syndrome and a running colour list
implements a choice. Use the following finite search.

\paragraph{Residual cost three per toggle}
After taking all group options except the generic individual toggles,
divide the remaining budget by three, rounding down to $r\le3$.
At $r=0$ test for zero residual. For $r=1,2$ a dictionary of all
syndromes through weight two suffices. All such matches have the
same colour list because $2r<d(P)$. For $r=3$, unpack the syndrome
by planes in its own raw colour basis. For each plane the table lists
all 14-bit preimages of weight at most three, at most four possibilities
since distinct inverses must be disjoint triples. If no plane needs
three, all are unique. Otherwise try each inverse on one forced
weight-three plane, keeping only inverses supported on those same
positions in all other planes. Each is then unique if it exists.
Undo the colour basis change. Sum zero for a zero symbol, one for
a colour and two for any other symbol. Enumeration confirms the
two-colour covering property. Keep the list only when this sum
is at most three. Every surviving list has a realization on the
relay, since individual toggles were allowed even on already
priced groups.

\paragraph{The only large group}
On the arbitrary branch for a group of size fourteen do not enumerate
its bits. Quotient the remaining syndrome by those independent columns.
At least three price units were used, so at most two generic toggles
remain. Look up the quotient for the empty set, singletons and pairs
among the other 182 sites, storing a minimum-cardinality representative.
Check its size against $r$. Subtract the representative columns and
solve on the fourteen pivots. The collision check in the proof ensures
that the resulting colour list is unique. Each quotient is implemented
by a linear map with the quotient coordinates and the fourteen pivot
coordinates concatenated, hence by seven byte lookups and XOR.
A quotient key takes at most 36 bits, its length and two cell indices
another 18. For the ordinary branch of this group try only the anchor
and the eligible single toggles at their special prices, with generic
toggles handled as above.

\paragraph{Search tree certificate}
At a group of size at most three sort the options by extra price,
coalescing duplicates. The table gives componentwise lower bounds
on those prices, padding by additional options as needed. For the upper bound deduct the tabulated baseline before traversing the tree. The implemented search deducts the actual minimum baseline $k$. Numbering in the table specifies
the traversal order, smallest type first.
\begin{center}\small
\begin{tabular}{@{}clcl@{}}\toprule
Type & Group and anchor & Lower baseline & Extra prices\\\midrule
1 & Singleton, $k=1$ &1& $0,1$\\
2 & Singleton, $k\ge2$ &2& $0,0$\\
3 & Pair, $k=1$&1& $0,1,4,4$\\
4 & Pair, same-line anchor pair&2& $0,0,2,2$\\
5 & Pair, miss&3& four zeros\\
6 & Triple, $k=1$&1& $0,1$ and six fours\\
7 & Triple, same-line anchor pair&2& $0,0$ and six twos\\
8 & Triple, miss&3& eight zeros\\
9 & Pair, split anchor pair&2& $0,1,1,2$\\
10 & Triple, split anchor pair&2& $0,1,1$ and five twos\\
11 & Triple, $k=0$&0& $0,6$\\\bottomrule
\end{tabular}
\end{center}
Omit all other zero groups. Enumerate multisets of types 1--10 with
baseline at most ten and at most one triple, appending 11 if no
triple occurs. The optional extra level merely copies the previous
leaf at zero extra price and may add another leaf. For a large group,
use only types 1 and 2 for the other groups. Sum the bills of two
searches. The ordinary one begins with the large group's options
$[0]$, $[0,1]$, $[0,0]$ or $[0,1,1]$ at baselines $0,1,2,2$,
respectively, and is omitted for $k=3$. The quotient search begins
with budget reduced by $6-k$. A negative budget skips that search.

For a starting budget $h$ initialize one count at $h$. For each
option list $D$, replace counts by $n'_{i}=\sum_{d\in D}n_{i+d}$
for $i\ge0$. Count all parent and accepted child visits, and bill
leaves by $\lfloor i/3\rfloor$. Raising the available budget cannot
lower the corresponding leaf tariff. This overestimate still permits
a direct bound on the complete traversal.

\paragraph{Exactly which profiles count}
Let $N_h$ count multisets of the non-triple types $1,2,3,4,5,9$
with baseline at most $h$. Two types have baseline one, three have
baseline two and one has baseline three. Cumulative counting gives
\[
 N_h=[z^h]\frac{1}{(1-z)^3(1-z^2)^3(1-z^3)},\qquad
 (N_{10},N_9,N_8,N_7)=(861,573,372,231).
\]
The relay verifier appends types in nondecreasing order. It rejects
a type if its baseline exceeds the remaining budget, and rejects a
second type from $\{6,7,8,10\}$. If none of these four occurs it
always appends type 11, even when the grid has no triple. This
dominates omitting that level because the zero-cost child copies
the parent. Thus the small-group count is
$N_{10}+N_9+2N_8+N_7=2{,}409$. In the large-group case the
multiplicities $a,b$ of types 1 and 2 must obey $10-a-2b\ge k$.
The five large-group choices above contribute $36+30+25+25+20=136$
profiles. In total there are $2{,}545$.

For reproducibility we specify a looser count of $2{,}887$ as well.
Leave the type-8 miss unconstrained beyond being a nonzero block
at the profile-generation stage. This admits $N_9$ in place of
$N_7$, adding $342$ profiles. The search still deducts its actual
miss price of three, so each additional profile has a negative
residual budget and opens no tree. Both counts peak at $60{,}808$.
A separate enumeration distinguishing absence of the optional type-11
level from its presence gives $2{,}545+861=3{,}406$ and the same peak.
All counts retain the one-triple incidence condition.

Appendix~\ref{app:tenbill} evaluates this recurrence, with separate
charges for both searches at the large group.

\subsection{Fourteen disjoint collections of observations}
\label{sec:bundles}
First suppose the owner $x$ receives no ambiguity index. The goal is
to identify the primary syndrome of each of its fourteen rows without
yet deciding which member of the coset to use.

\paragraph{Geometry of a row}
Write $y_{tp}$ for the relay reached from $x$ at cell $(p,t)$.
Its port $(p,i)$ leads to an owner $x_{ti}$ independent of $p$.
Indeed for $Z$ the two indices are $s_t x s_p$ and
$s_i^{-1}s_t x$. For $X$ they are $s_p x s_t^{-1}$ and
$x s_t^{-1}s_i$, with $x$ the index on tag $01$. In both cases
$x_{tt}=x$. All 182 owners with $i\ne t$ are different and distinct
from $x$. The verifier checks the permutations at every root.

For each $t$, consider the following \emph{bundle} of sites.
Take row $t$ of $x$ and all sites of the thirteen other owners
$x_{ti}$, $i\ne t$. Bundles at the same root are disjoint. If $w_t$
is the true error count in the bundle, then $\sum_t w_t\le10$.
The fourteen rows indexed by $i$, each taken from row $i$ at
$x_{ti}$, constitute a single $14\times14$ grid $G_t$. It is a
$10$ grid for $Z$ and a $00$ grid for $X$. Let $a_i$ be the error
row there. In particular $a_t$ is the row of the owner to recover.

For this bundle the received colour symbols form the column sums
$z_p=\sum_i c_i(a_i)_p$. The thirteen canonical leaf matrices
$S_i$ are also known. Indeed the response to $(p,t)$ includes
the owner block at $(p,p)$ of $y_{tp}$, hence that of $x_{tp}$.
The choice $p=t$ is redundant. We have
\[
 H(z)=\sum_i c_i\otimes h(a_i),\qquad
 S_i=c_i\otimes h(a_i)+E_i\quad (i\ne t),
\]
where $E_i$ comes from the cells outside row $i$ of that leaf.
A nonzero $z_p$ uses an actual site in $G_t$, and a nonzero leaf
uses an actual site in a distinct leaf. Across all bundles each
of these two counts separately is at most ten.

\subsubsection{A lower bound from the projections}
For a candidate row $v$ charge first
\[
 m_t(v)=\sum_p \left[v_p+
 \min\{|A|: A\subseteq\{0,\ldots,13\}\setminus\{t\},
         \ \sum_{i\in A}c_i=z_p+c_t v_p\}\right].
\]
The first term counts the root row and the minimum charges only
the other cells of the same column in $G_t$. Each summand is
between zero and three. The two choices of a bit have total price
at least three, because a representation of $c_t$ by the other
colours needs at least two terms.

Put $N=2^r$. Form $N$ samples by listing twice every functional $f$
with $f(c_t)=1$. For each $i\ne t$ exactly $N/2$ samples have
$f(c_i)=1$. At those samples use as $g_i$ the complete list of
functionals with $g_i(c_i)=1$, in increasing integer order. Set
$g_i=0$ in every other sample. The assignments may be correlated
across $i$. For sample $j$ define
\[
 D_j=f H(z)+\sum_{i\ne t}g_i S_i,
 \qquad
 L_t(v)=m_t(v)+\left\lceil \frac{4}{N}
               \sum_{j=1}^N\delta\big(D_j+h(v)\big)\right\rceil .
\]
The functional acts on the colour factor. In particular $D_j$ has
$b_0$ bits. The factor four allows lower bounds from different rows
to be added without paying for any off-row error twice.

\begin{lemma}[Reliability separation]\label{lem:price}
The actual row has $L_t(a_t)\le w_t$. For arbitrary binary rows
$v,v'$ one has
\[
 L_t(v)+L_t(v')\ \ge\
 3|v+v'|+4\delta\big(h(v+v')\big).
\]
In particular two distinct rows cost at least seven together.
\end{lemma}
\begin{proof}
On the true row $D_j+h(a_t)=\sum_{i\ne t}g_i E_i$.
An error on a different row $k$ of leaf $i$ contributes its
primary column exactly when $g_i(c_k)=1$. This happens on half
of the $N/2$ samples using a nonzero $g_i$, since $c_i,c_k$ are
independent. Thus each such error contributes exactly $N/4$ times.
The distance $\delta$ is bounded by the number of contributing
columns, including repetitions. Rounding up preserves the bound
by an integer number of errors. The term $m_t$ uses disjoint sites.
For two rows add the preceding per-column inequality and the
triangle inequality for $\delta$, which follows by adding shortest
representatives. If $h(v+v')\ne0$, the right side is at least
$3+4$. Otherwise distinct rows differ in at least six bits.
\end{proof}

\subsubsection{Only two solves at the root}
At each $t$ find a row with $L_t\le3$ if it exists. It is unique.
Record its syndrome $q_t$ and price $\ell_t=L_t$, or set
$(q_t,\ell_t)=(0,4)$ on a miss. A miss means an erasure.
If four or more symbols $z_p$ are nonzero, this is an immediate
miss. With one to three nonzero symbols a qualifying row can use
only those positions, since using a zero-symbol position costs
three by itself. Test at most eight masks, retaining only those
with $m_t\le3$. There are at most three retained masks. Indeed,
a nonzero symbol has minimum price at least one, and when one
choice costs one the other costs at least two. If all symbols
vanish the candidates are zero and singletons. A singleton at $p$
requires $D_j=h_p$ for every sample. This can be checked once,
since the primary columns are distinct.

For an assignment of actual row syndromes $q'_t$ charge
\[
 C_t(q'_t)=
 \begin{cases}
 \ell_t,&q'_t=q_t,\\
 \max(4,7-\ell_t),&q'_t\ne q_t .
 \end{cases}
\]
The true assignment has total charge at most ten by
Lemma~\ref{lem:price}. On a miss the actual price is at least four. A different lift of the predicted quotient costs at least $7-\ell_t\ge\ell_t$ when there is a prediction. Among assignments satisfying
$\sum_t c_t\otimes q'_t=S_x$ at most one costs at most ten.
Two distinct assignments must differ at three or more rows by
independence of every two colours. Each such row would cost at
least seven between them.

Compute the residual $S_x+\sum_t c_t\otimes q_t$. If it is zero
the predicted assignment is correct by uniqueness. Otherwise try a
single change using the colour of the first nonzero column and a
pair of changes on the two largest $\ell_t$, using fixed label
order for ties. Solve the one- or two-column system, check the
full residual and accept a fit within the budget. Indeed three
changes would cost twelve. With two actual changes $i,j$, any
unchanged $k$ satisfying $\ell_k\ge\ell_i$ would cost, together
with $i,j$, at least $(7-\ell_i)+4+\ell_i=11$. The two changed
positions are therefore exactly those selected. This identifies
all fourteen true primary syndromes with no guess about the
distribution of errors.

\subsection{Resolving the remaining ambiguities on one grid}
\label{sec:grid}
Only the $Z$ channel can require this step. It arises in two different
ways, which lead to exactly the same algebraic problem. On a single
stabilizer grid the owner knows the column colours $z_p$ and has
fourteen observations
\[
 T_i=c_i\otimes h(a_i)+E_i.
\]
Here each term of $E_i$ is a site of transverse index unequal to $i$,
and at most two such sites occur in total. The owner must choose one
consistent grid of least weight and break ties in the shared order.

\subsubsection{When the row has two possible lifts}
Having recovered $h(a_t)$, test $m_t(v)$ on every lift of that syndrome,
at most 32. If only one has price at most ten, use it. Otherwise two
different lifts have combined price at least $3d(P)$, so $X$ is
impossible and each feasible $Z$ lift costs at least eight. At least
eight actual errors lie in $G_t$. The other cells of the thirteen
leaves therefore contribute at most two errors. Use $T_i=S_i$ for
$i\ne t$ and $T_t=c_t\otimes h(a_t)$ from the solved quotient.
The grid problem applies on $G_t$. Only one bundle can need it.
Return row $t$ of its solution.

\subsubsection{When a relay reports ambiguity}
Now suppose $y$ signalled $\alpha$. By Lemma~\ref{lem:alt} the
concentrated grid $K$ is unique even if several such signals arrive.
The owner looks for a signal with $\alpha=t$ on a port $(p,t)$.
This happens precisely when the owner meets $K$. Indeed, the
$14$ owners of $K$ are $x_p=k s_p^{-1}$ for $k=s_\alpha^{-1}y$,
and all are joined to the signalling relay at transverse index
$\alpha$. Every signalling relay has this form. An owner receiving
a signal but missing $K$ has at most one error by the stronger
adjacent-owner conclusion. Its own block therefore supplies its
exact answer by a singleton lookup.

For an owner in $K$ the matching port identifies its column $p$.
All fourteen relays $y_i=s_i k$ are incident at $(p,i)$. They
supply their own blocks $T_i$ and the fourteen owner blocks at
$x_j$ by the diagonal transmissions $(i,i)$, one value from each
$i$. Since all these owners are adjacent to the signalling relay,
there is at most one off-grid error among them. Hence each owner
block is
\[
 z_j\otimes h_j
 \quad\text{or}\quad z_j\otimes h_j+c_\ell\otimes h_{j'}
 \qquad (j'\ne j).
\]
Both the colour and the possible extra site are determined, since
any three primary columns are independent and the transverse
colours are distinct. A table of $16(1+13\cdot14)=2928$ keys
per index implements this split. All column colours of $K$ are
now available, together with the true extra site at the root if
one exists. Across the fourteen relays, at most \emph{two} errors
are outside $K$. The stronger bound of one applied to adjacent
owners only. Thus $K$ meets the stated grid problem. Return column
$p$ of its solution together with the recovered off-grid bit.

\subsubsection{Recovering the fourteen row syndromes}
Call an observation aligned when $T_i=c_i\otimes q_i$ for some
$q_i$. Recover $q_i$ from any nonzero component of the colour and
test the whole matrix. A single off-row error cannot be aligned
because its colour is a different nonzero vector. If one or two
rows fail the test, every aligned row is clean. Solve the missing
syndromes using
\[
 \sum_i c_i\otimes h(a_i)=H(z)
\]
and independence of the one or two missing colours. If every row
is aligned, at most one aligned estimate can be false. That would
require both extra errors on this row. Locate it from any nonzero
column of the aggregate residual, or accept all the estimates if
the residual vanishes. This recovers the actual row syndromes
$Q_i=h(a_i)$ without finding the extra errors themselves.

\subsubsection{A small exact grid search}
For each $Q_i$, take the least-weight lift $b_i$, breaking ties in
the shared row order. Write $\mu_i=|b_i|$. Form the $4\times14$
matrix $D$ whose column $p$ is
$z_p+\sum_i c_i(b_i)_p$. If $D=0$ the base grid is already first:
each row is individually first. The tie order here is essential.

Any changed row in a feasible grid costs at least
$\max(\mu_i,6-\mu_i)\ge3$. Thus at most three rows change.
For a proposed set $I$ solve
\[
 \sum_{i\in I} c_i\otimes d_i=D,\qquad d_i\in W .
\]
The candidate rows are $b_i+d_i$. We need only these sets.
\begin{enumerate}
\item For one changed row, every nonzero column of $D$ must be
that colour. For two, if the only nonzero direction is $d$, try
pairs summing to $d$. A representation with one coefficient
identically zero is already a singleton. If there are two
distinct nonzero directions, try the pairs whose span contains
the first two. There are at most seven pairs in the first case,
by disjoint pairing, and at most three in the second, by the
three nonzero vectors of a plane.
\item For three changes the three largest $\mu_i$ suffice.
Indeed each changed row costs at least three. Two must cost
exactly three and the third at most four. The former have
$\mu_i\ge3$ and the latter $\mu_i\ge2$. The unchanged rows
together cost at most one. Discard this trial if
$\sum_i\mu_i+\sum_{i\in I}\max(0,6-2\mu_i)>10$.
\end{enumerate}
On an independent set solve by a precomputed left inverse and
test the full equation and the row kernels. A dependent triple
has relation $(1,1,1)$. Set the last correction to zero for a
particular solution on the other two. If a solution in $W$
exists, this particular solution already lies in $W$, by adding
the third correction to all three. Try adding each of the 32
words of $W$ to the triple. These trials exhaust the feasible
solutions. At most nine systems and forty scored grids suffice.
Select the first grid under the weight and lexicographic rule.

\subsection{Why independent frame bits agree}
\begin{proof}[Recovery part of Theorem~\ref{thm:ten}]
Fix one component. For analysis only, replace the actual support
by the first globally consistent support of weight at most ten.
This does not change any messages. Apply the preceding conclusions
with that support as truth. Every unique decision agrees with it.
When a complete grid is solved, the truth restricted to that grid
is feasible. Any two feasible grids through weight ten have
difference with all row syndromes and column colours zero. Each
occupied row costs at least six and each occupied column at least
three. A nonzero difference of weight at most twenty therefore
uses exactly three rows. Every occupied column uses the same
three colours summing to zero. The common row belongs to $W$ and
has weight six. Indeed the common weight cannot be seven, since three such rows would cost twenty-one. The difference is a rectangle in
$U^\perp\otimes W$ on the given $01$ or $10$ grid, hence a
stabilizer. Substituting an earlier feasible grid would improve
the global order while leaving all observations unchanged.
This is impossible. The output of every owner therefore agrees
with that one global representative.

To check equivalence to the physical input, apply the algorithm's
information guarantees to both supports sharing the measurements.
They agree wherever a unique decision is made. If they differ at
a site, the owner must have solved a grid containing that site.
Both supports have identical grid row syndromes and column colours
by the two-error argument, so the difference on this grid is the
18-site stabilizer just identified. Removing it leaves a globally
silent word of size at most two, which must be empty by distinct
nonzero local columns. In $X$ no grid solve can occur. This proves
logical recovery in both components without any distance import.
\end{proof}

\paragraph{Sharpness}
For the converse use the four $r=2$ rows of Table~\ref{tab:pairs}, where
$r$ again counts exchanges. The single intersections are $448{,}106$
and $168{,}752$ in $Z$ (ownership $00$ and $11$) and $983$ and $1{,}571$ in $X$ (ownership $01$ and $10$).
Each $10+11$ split defeats every two-exchange decoder in its channel by
Proposition~\ref{prop:pairtest}, whatever its work or advice.

\paragraph{A tie that matters}
In the $Z$ channel there are 40,992 distinct split-table entries
when the index is part of the key. Two off-axis errors can mimic
one aligned syndrome. The aggregate repair is therefore necessary
even when every observation appears aligned. Tests exercise both
concealed pairs and two distinct erasures. They also expose a tie
hazard. The same row syndrome can have minimum-weight masks 100
and 386. The former is numerically smaller, but the latter includes
the earlier differing bit. On three rows forming a zero-colour
triple this changes a grid tie. We sort each coset by weight and
then the stated membership order, including on the zero-residual
shortcut. The zero-residual shortcut requires the row order to agree with the restriction of the global order.

The accompanying finite check uses all 48,620 balanced splits
on the rectangle with transverse indices $0,1,10$ and primary mask
486. It checks the grid output against an independent enumeration
of all fits through weight nine. Any distinct fit differs by a
rectangle containing the nine input sites, so its three colours
must share at least two indices with the original triple and
hence all three. It suffices to try every six-site word of $W$.
Six of the splits admit more than two fits. The test also verifies
single-bit and all-ones cases at the packed word boundaries.

All finite tests supplement the argument above. The network regressions
sample inputs from the ten-error ball. The proof covers the entire ball.

\section{The third exchange}\label{sec:three}

\subsection{A stabilizer lift on 240 prescribed owners}

Fix one channel and orientation. Write $S$ for the same-type stabilizer space and $K_x=\ker M_x$ for the kernel of the
measurement matrix at owner $x$. For a set $A$ of owners with sites $T_A$ put
\[
I_A=\pi_{T_A}S\;\subseteq\;D_A=\bigoplus_{x\in A}K_x ,
\]
where the inclusion follows from commutation. Call a same-side block that an owner does not receive within two hops a
\emph{hole}. In all four orientations the union of the opposite neighbour lists through two hops leaves $2016$, $192$,
$216$ and $24$ owners missing respectively $0$, $1$, $2$ and $14$ same-side blocks. Every opposite grid has at least $171$
distinct owner neighbours, more than the at most $14$ holes of any owner, so some neighbour of each opposite grid lies
within two hops of each owner and every opposite block arrives by the third exchange. A single missing same-side block
then follows from the parity identity
\[
\sum_{x\text{ on side }0}P_0s_x=\sum_{y\text{ on side }1}P_1s_y ,
\]
because every error contributes the same canonical column on both sides; the recovered canonical value is mapped back
by the inverse of $P_i$. Direct XOR in the split raw bases fails, since the raw columns of a site differ on the two sides.

\paragraph{Construction B} Let $B$ be the $240$ owners with at least two holes and $C\subset B$ the $24$ owners with
fourteen. To isolate $x$ inside a set $A$, treat each stabilizer grid separately: eliminate its rows on
$T_{A\setminus\{x\}}$ and project the surviving combinations onto $x$, then pool these projections over stabilizer grids.
The exact ranks per owner, identical in the two orientations of each channel, are:
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
 & $\dim K_x$ & $x\in C$, isolated in $C$ & $x\in C$, isolated in $B$ & $x\in B\setminus C$, isolated in $B$\\
\midrule
$Z$ & 160 & 160 & 150 & 160\\
$X$ & 146 & 146 & 119 & 146\\
\bottomrule
\end{tabular}
\end{center}
First match the required values on $C$ by isolation inside $C$. Then update the discrepancies on the other $216$ owners,
including those that were zero before, and correct them by isolation inside $B$, which preserves $C$. This proves
$I_B=D_B$. Each retained basis column uses a single stabilizer grid, and both stages are computations inside one
informed owner.

\begin{proposition}[Sufficiency at three exchanges \usesdge{47}]\label{prop:three}
Three exchanges recover every joint input of weight at most $23$.
\end{proposition}

\begin{proof}
Prescribe the set $A_0=B$. Each prescribed owner emits a deterministic solution $u_x$ of its own block. Every other owner
is informed: it holds every block, reconstructs the prescriptions, and computes the same feasible support $f$ of weight
at most $23$ by a complete deterministic search; the promise guarantees that one exists. A fixed linear right inverse of
the surjection $S\to D_{A_0}$ lifts $u+f|_{T_{A_0}}\in D_{A_0}$ to some $s\in S$, and the informed owners emit their
portions of $f+s$, which agrees with $u$ on the prescribed sites. The sum $e+f$ has zero syndrome and weight at most
$46$, so $d\ge47$ gives $e+f\in S$. The two components are handled independently, and no fourth exchange is needed. At a
smaller target $t$ the search may stop at weight $t$, and $d>2t$ suffices.
\end{proof}

\begin{theorem}[Distributed packets \usesdge{47}]\label{thm:packets}
For standard ownership, a deterministic three-exchange protocol uses at most $236$ bits per directed labelled port per
exchange, headers included, and recovers every joint input of weight at most $23$ with unrestricted local resources. The
packet bound itself uses only the weight promise.
\end{theorem}

The schedule implements Construction B. It routes disjoint parts of the syndrome and bounds the sum of minimum local
explanation weights on one side by the input weight; the packing, routing and repair checks are in
Appendix~\ref{app:packets}. A raw diameter argument alone gives no packet bound.

\paragraph{Proof of Theorem~\ref{thm:main}} The lower bounds $R_0\ge1$ and $R_1\ge4$ (and hence $R_r(Z),R_r(X)\ge1,4$ at
$r=0,1$) are the schedules of Section~\ref{sec:achieve}, $R_2\ge10$ and the physical radii are Corollary~\ref{cor:two},
and $R_3\ge23$ together with $R_3(X)\ge\lfloor(d_X-1)/2\rfloor$ follow from Proposition~\ref{prop:three} (stopping the
$X$-channel search at $t=\lfloor(d_X-1)/2\rfloor$, where $2t<d_X$). Theorem~\ref{thm:ten} realizes the two-exchange lower
bound under the full budget. The upper bounds through two exchanges and for $Z$ at $r\ge3$ are the pairs of
Table~\ref{tab:pairs}, certified by Proposition~\ref{prop:pairtest}, and a minimum-weight nontrivial $X$ logical split
gives $R_r(X)\le\lfloor(d_X-1)/2\rfloor$. Views only grow with $r$, so each radius sequence is nondecreasing. \qed

\subsection{What must be communicated}

Two propositions in Appendix~\ref{app:pairs} bound the information that particular designs must move. In the
prescribed architecture, a released one-hole owner in the separate $X$ network must distinguish at least $512$ incoming
third-exchange transcripts at weight $12$; the underlying nine-bit observable is exhausted by radius eight through a
min-plus saturation (Proposition~\ref{prop:sensitivity}). A sender that describes its closed two-hop view with no side
information needs exactly $B_t=\lceil\log_2\sum_{i\le t}\binom ni\rceil$ bits, which is $228$, $243$, $258$ and $360$
bits at $t=14,15,16,23$ (Proposition~\ref{prop:twohop}). With a $16$-bit header such a self-contained description first
exceeds the $256$-bit port at $t=15$, whereas the $236$-bit schedule never sends it. Neither bound is a lower bound for
general protocols.

\section{Shorter packets and computational limits}\label{sec:bounded}

\subsection{Two alternatives under the same limits}
\begin{theorem}[Short packets]\label{thm:bounded}
The one-exchange radius four is achievable with $18$ bits per port.
The restricted two-exchange physical decoder below needs only $19$ and then $20$ bits.
Both meet all five limits on their stated promises, with no distance import.
\end{theorem}
See Table~\ref{tab:bounded} for the operation and storage costs.

In the first construction every relay reports whether its block is nonzero and whether it equals the column on that
port. Unless exactly two adjacent groups are active, at most one group can mislead the owner; in the exceptional branch
the owner solves on those two groups alone. In the second construction negative-price bits are re-signed and each line
is split into two seven-bit halves, which removes any table over all incoming messages. Appendix~\ref{app:word} proves
both budgets and both correctness claims.

\subsection{Two short messages on most supports}\label{sec:restricted}

A worst-case converse does not bound the fraction of supports on which physical recovery is possible. The next decoder
assumes a local occupancy condition, and it receives no flag certifying that condition.

\begin{theorem}[Restricted recovery]\label{thm:restricted}
Fix either orientation in each channel. Call a line active if its colour sum is nonzero. Assume at most two active lines
at every grid of the $Z$ channel and at most three at every grid of the $X$ channel, and, in each fixed-primary graph and
for every root owner, at most ten component errors incident on the owners at distance zero or two from the root. Then
two exchanges with three and four payload bits per port, respectively, recover every such input physically.
\end{theorem}

\begin{proof}
Invert each raw block plane by plane. Every projected plane has weight at most the active-line cap $s$, and $2s<d_1$, so
its syndrome determines it; inverting the transverse functional basis then recovers every colour sum $z_p$. The problem
now splits into independent problems on the fixed-primary graphs.

Let $A_j(t)$ be the least weight of the fourteen bits on a line at an owner, subject to its colour sum and to bit $j$ being
$t$. In the first exchange send $A_j(1)-A_j(0)$ on port $j$. After deleting any one colour, every vector is a sum of zero,
one or two remaining colours (checked for both colour lists), so $t\le A_j(t)\le t+2$ and three bits cover the range
$[-1,3]$. At an opposite grid, fix the target edge $j$ to $t$ and minimize the sum of the other thirteen incoming
conditional costs subject to its own colour equation; call this $B_j(t)$. Baseline costs cancel in $B_j(1)-B_j(0)$. Two
other colours sum to the target colour, and toggling that pair transports feasible choices in both directions with cost
change at most six, so four bits suffice. With headers the widths are $19$ and $20$ bits.

The root minimizes its own weight plus its fourteen conditional reply costs under its own equation. Each neighbour reaches
thirteen further owners, and all $182$ are distinct by Lemma~\ref{lem:geometry}(c). These minima therefore solve the exact
problem on the $183$ owner lines with checks at those lines and at the fourteen neighbours, and with no checks at other
endpoints. The true restriction costs at most ten. A disagreeing optimum would give a difference of at most twenty with zero
colour sum at every constrained line; it would force three root edges, then two more owners per neighbour, then at least
three sites on each of seven owner lines, which costs at least $21$. This is a contradiction.
\end{proof}

\paragraph{Coverage} For a uniformly random $w$-subset of the $n$ sites, forbid $j$ occupied lines in any one grid, with
$j=3$ in the $Z$ channel and $j=4$ in the $X$ channel, and forbid eleven occupied sites in any tested neighbourhood of
$183\cdot14$ sites. A union bound shows that every Pauli labelling of the support satisfies the hypotheses of
Theorem~\ref{thm:restricted} with probability at least
\[
1-2M\sum_{j=3}^{4}\binom{14}{j}14^j\frac{\binom wj}{\binom nj}-28M\binom{183\cdot14}{11}\frac{\binom w{11}}{\binom n{11}},
\]
which exceeds $0.9995288$ for every $w\le23$ by exact rational comparison. In the first term one witness site is chosen on
each of $j$ different lines; an occupied line need not be active, so the test holds for all labellings at once. In the last
term eleven of the $183\cdot14$ sites are chosen. Replacing $28M$ by $56M$ covers both root tags in both channels, and the
bound still exceeds $9{,}995{,}288/10^7$, so the same good set works for every owner choice and every Pauli labelling.
The obstructing $21$-site difference is concentrated in a single primary graph, so the bound does not claim recovery on
every support. Missing plane inverses outside the promise give a fixed local zero list. The $28$ decoding trials archived
with the implementation test the code; the bound itself follows from counting.

\subsection{Exact search at one informed grid}\label{sec:search}

Appendix~\ref{app:search} prices the exact searches that an informed owner could run. With iterative deepening and the
mixed branching rule, which uses vertex-closing search or raw-row branching at each remaining budget, whichever gives the
smaller visit recursion, a search through weight $K$ takes at most $N_K$ visits. We round the
last column up. Appendix~\ref{app:search} gives the exact integers.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Proved visit ceilings $N_K$ & $K=6$ & $K=7$ & $K=23$\\
\midrule
$Z$, smaller bound at each budget & 492,774 & 13,796,499 & $6.163\cdot10^{29}$\\
$Z$, switch to raw rows after four & 492,774 & 13,796,499 & $1.970\cdot10^{30}$\\
$X$, either rule & 87,190 & 1,568,861 & $1.906\cdot10^{26}$\\
\bottomrule
\end{tabular}
\end{center}
A cutoff of $2{,}500{,}000$ visits per channel therefore certifies joint weight six and $X$ alone through seven; passing
from a fit to logical recovery needs only \usesdge{13} at six and \usesdge{15} at seven. The same recursions with exact
per-event reservations give word-operation ceilings of $123{,}794{,}018{,}505$ ($Z$) and $32{,}100{,}200{,}361$ ($X$) for one search
through weight six, five to six orders of magnitude above the per-grid limit, before any dissemination or lift. At
weight $23$ the switch after four has the smaller $Z$ operation ceiling despite its larger visit ceiling.

\subsection{Three exchanges on the word machine}

Appendix~\ref{app:cached} charges every processor of a three-exchange implementation that combines the $236$-bit packet
schedule, the two-stage isolation tape of Construction B, a cached minimum local section, and two cheap preliminary tests
in front of the archived raw-row search. Of $480$ archived test cases, $328$ have union weight
at most $23$. On these $328$ inputs the implementation recovers every input modulo stabilizers\mtag,
uses at most $146$ bits per port\mtag{} and reduces the peak workload from $18{,}988{,}148$ to
$9{,}922{,}974$ operations\mtag. The zero input already rules out a worst-case guarantee.

\begin{proposition}[No all-limit radius for this schedule]\label{prop:nofeasible}
On the zero input ($e=0$), the busiest grid of the cached implementation uses $96{,}158$
operations and the implementation reserves $233{,}896$ mutable bytes per grid.\mtag{}
Thus even radius zero exceeds the simultaneous resource limits.
\end{proposition}

The zero support has the least possible weight and belongs to every radius, so no radius passes. The statement concerns
this schedule and storage layout only.

\section{Restoring noisy check outcomes before communication}\label{sec:noisy}

Readout faults change even the zero-versus-one decision. We keep the raw rows of Section~\ref{sec:model} and measure
additional products of rows \emph{at the same grid}. Each product supplies a separate outcome that can itself flip.
Computing these products from corrupted bits would supply no information. The data Pauli stays fixed throughout
acquisition, the classical processors and links are reliable, and repair precedes the first exchange.
Redundant stabilizer measurements and data-syndrome codes are established techniques
\cite{Fujiwara,ALB}. Our local requirement is exact restoration of each ordered word using only that grid's outcomes.
Single-shot correction allowing a residual \cite{GuSingle} and joint processing of noisy grids pose different questions.

\begin{proposition}[An obstruction at label 157]\label{pr:rawnoise}
With the raw measurements alone, one arbitrary readout flip in the entire system reduces the guaranteed joint
logical radius to zero, even with centralized processing.
\end{proposition}
\begin{proof}
For an $X$ error in cell $157=14\cdot11+3$, the columns at $01$ and $10$ are $2^{18}$ and $2^7$.
Flip the second nonzero bit on this input, or the first on the zero input. The observations agree.
A common successful frame would have to realize two different ideal syndromes. At radius zero use the zero frame.
\end{proof}

\subsection{The exact price of a check-weight cap}

\begin{theorem}[Basis-sensitive redundancy]\label{th:noisemin}
Retain every raw measurement and cap each added product at weight $28$. For at most one faulty outcome per grid,
the minimum numbers of added measurements on $00,01,10,11$ are respectively $7,8,7,7$. The lower bounds hold
even for data errors on at most six sites. One installation attains all four bounds for arbitrary data.
\end{theorem}

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrrrr@{}}
\toprule
Tag & Raw & Extra & Total & Peak added weight & Unit cost & Pair cost\\
\midrule
$00$ &36&7&43&28&4&5\\
$01$ &50&8&58&24&8&10\\
$10$ &50&7&57&24&8&12\\
$11$ &36&7&43&28&4&5\\
\bottomrule
\end{tabular*}
\end{center}
The last two columns count data sites in the constructions below. The installation raises the number of outcomes
from $421{,}056$ to $492{,}048$. The unequal costs for $01$ and $10$ depend on the ordered bases fixed here.

Let $s\in\F^m$ be the ideal word and let the rows of $P\in\F^{r\times m}$ specify the added products.
From $(a,b)=(s,Ps)+(e,f)$ the grid forms $b+Pa=f+Pe$. A flipped outcome contributes one column of $[P\ I_r]$.

\begin{lemma}[Separation]\label{lem:noisesep}
For the six-site promise it is necessary and sufficient that the $m$ columns of $P$ be distinct and each have
weight at least two.
\end{lemma}
\begin{proof}
Then all single faults have distinct nonzero discrepancies, so lookup restores $s$ on arbitrary input.
Conversely a failed condition gives augmented distance at most two for a raw difference of weight one or two.
The corresponding one-fault balls meet. All such differences occur on the promise, as follows.

Put the functional factor first, transposing if needed. There are $s_0$ planes of width $h$, with
$(s_0,h)=(4,9)$ or $(5,10)$. A unit or pair target uses at most two nonzero planes. For each nonzero plane
enumerate all $14$-bit preimages under $E$ or $D_i$, keeping the zero preimage on all other planes.
For each combination, read the plane bits at each primary position as a colour. Exhausting sums of at most two
functional-basis columns realizes every colour. Use a shortest sum at each position and minimize the total over
the combinations. Multiplying the constructed supports back by the raw matrix gives the requested
$36+\binom{36}{2}$ or $50+\binom{50}{2}$ differences per tag with the maxima shown above.
Split each support into two of size at most six. Both occur as physical inputs on this grid.
\end{proof}

Without the weight cap, $2^r-1-r\ge m$ gives $r\ge6$, and any $m$ distinct six-bit columns of weight
at least two suffice. The cap constrains their arrangement.

\begin{lemma}[Rank one]\label{lem:noiserank}
Every nonzero allowed product has a rank-one coefficient matrix in the measured tensor basis.
\end{lemma}
\begin{proof}
Write $F$ for the functional generator and $H$ for the primary parity matrix, both of full row rank.
The physical matrix $F^\top C H$ has the same rank as its coefficient matrix $C$.
For the functional code $U$ or $W$ the minimum nonzero weight and minimum union of two independent words
are $(7,11)$ or $(6,9)$ respectively. For the primary parity code the corresponding bounds are $3$ and
at least $5$, by enumeration. Two independent physical columns thus force at least $11$ or $9$ nonempty
rows of weight at least three. Two independent rows force at least five nonempty columns of weight at least
seven or six. The stronger bounds, $35$ and $30$, both exceed $28$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:noisemin}]
Drop zero products. For the $\ell$th product write $C_\ell=f_\ell h_\ell^\top$.
Put $x_i=\{\ell:f_\ell(i)=1\}$ and $y_j=\{\ell:h_\ell(j)=1\}$. The supplemental columns are the
$s_0h$ intersections $x_i\cap y_j$. They must all be distinct of size at least two.
Each $x_i$ has size at least four since a three-set has only four subsets of size at least two.
The remaining restrictions come from
$\wt(F^\top f_\ell)\wt(H^\top h_\ell)\le28$. The exhaustive exclusion is as follows.

\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Tag & $r$ & Orbits & Packings & After filter & Relabellings tested & Feasible\\
\midrule
$00,11$ &6&47&79&24&6&0\\
$01,10$ &6&116&0&0&0&0\\
$01$ &7&1,334&71,943&47,640&9,616&0\\
\bottomrule
\end{tabular}
\end{center}

\emph{Orbits and packings.}
Grow sorted multisets of nonzero $f_\ell$ one at a time, keeping the least sorted image under permutations of
the $s_0$ coordinates. Each orbit has a parent by deletion and sorting. With $a$ products still to add,
discard a state if some $|x_i|+a<4$ or if $2^a|\{x_i:0\le i<s_0\}|<s_0$. In the last row exclude the full
$f_\ell$, whose physical weight ten would force weight at least thirty. This exclusion is permutation invariant.
For each completed list take every $y\subseteq\{0,\ldots,r-1\}$ giving distinct intersections with the $x_i$, all of size
at least two. Join two $y$'s if their intersection lists are disjoint. Enumerating increasing $h$-cliques by
intersecting successive neighbour sets gives every packing up to primary relabelling.

\emph{Recovering basis restrictions.}
Transpose the chosen $y_j$ to obtain the $h_\ell$. In the first row an even $f_\ell$ has physical weight eight,
so its partner must have physical weight three. Enumeration of $E$ gives coefficient weights $1,7,8$ only
for these partners. In the last row every $D_0$ row has weight three, so an even $h_\ell$ gives even
physical weight at least four. Require a common permutation of the five functional coordinates making the
paired $f_\ell$'s have physical weight six, trying all $5!$ permutations. Finally every primary factor must
have physical weight at most four. Test each distinct sorted list of $h_\ell$ once. Try each candidate image
of the same cardinality satisfying this weight bound, preserving all pair and triple intersection sizes with
previous images. Accept a leaf only if the stacked original and image masks have identical column multisets,
which is equivalent to a common primary permutation. No leaf passes even these necessary conditions.

\emph{Attainment.}
Here are complete coefficient masks in hexadecimal, bit zero indexing the first raw row. The line breaks within
a tag only separate the products.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Tag & Masks in measurement order\\\midrule
$00,11$ & \texttt{FF7FBFC00 8BC5C0117 D68035BAD 63F1F8F}\\
&\texttt{7EBF5FA 9CCE67200 FB003EDF6}\\
$01$ &\texttt{37BDEC1B0001B 2B5AD6B5A8015 F03DEF7800 D6B5AD6B5AD}\\
&\texttt{6318C6318060 3BDEF7A0077A0 2E005EF705C17 37B0000006F60}\\
$10$ &\texttt{1EF03DE003C0F 39CE738007380 2F7B82F7BDEE0 1F003E0F83FF}\\
&\texttt{340D035AD6B5A 339CE739C8019 2F705C17B8017}\\
\bottomrule
\end{tabular}
\end{center}
Direct expansion gives the displayed peak weights, and the columns satisfy Lemma~\ref{lem:noisesep}.
\end{proof}

\subsection{Heavier products or repeated snapshots}

\begin{proposition}[Three faults in one snapshot]\label{pr:noisyBCH}
Adding $21$ BCH-type products per grid corrects three arbitrary outcome flips at each grid.
The heaviest added check has weight $106$, and the total is $626{,}688$ outcomes.
\end{proposition}
\begin{proof}
Use seven-bit binary polynomials reduced modulo $z^7+z+1$.
For $j=0,\ldots,126$ let $x$ have bit mask $1+((63j+63)\bmod127)$ and form $(x,x^3,x^5)$,
first field low. Greedily retain independent columns until the $21$-bit space is spanned.
Take the first $m$ nonbasis columns in encounter order and express them in that basis to obtain $P$.
For $m=36,50$ the XORs of all sets of at most three columns of $[P\ I_{21}]$ give
$30{,}914$ and $59{,}712$ distinct values respectively, exactly $\sum_{j=0}^3\binom{m+21}{j}$.
The discrepancy therefore identifies the fault. Expanding the masks gives peak weights
$106,106,102,106$ in tag order. The acquisition count is $2M(57+71)$.
\end{proof}

\begin{proposition}[Three sparse snapshots]\label{pr:noisyrep}
Repeat the sparse list of Theorem~\ref{th:noisemin} three times, for $1{,}476{,}144$ outcomes.
Four arbitrary flips per grid across the three snapshots can be corrected. This is sharp for local
restoration of arbitrary raw words on this repeated list.
\end{proposition}
\begin{proof}
Let $A$ be the coordinatewise majority and $J$ the nonunanimous coordinates. If $|J|=2$ and
$A+\mathbf1_J$ is a valid augmented word, take its raw part. Otherwise apply one-fault repair to $A$.
For the set $D$ of wrong majorities the flip count is
$|J|+|D\cap J|+3|D\setminus J|$. Under four flips, $|D|\le1$ except when $|J|=2$ and $D=J$.
When $|J|=2$, the true word agrees outside $J$ and is unique there by distance at least three.
In tag order, raw unit differences at indices $6,1,5,6$ have supplemental masks $80,65,12,80$
in decimal, each of weight two. Thus the sparse distance is exactly three and the repeated
distance is nine. The unit constructions of Lemma~\ref{lem:noisesep} use at most eight sites,
so each such difference splits into two physical inputs of at most four sites apiece.
Their radius-five readout balls meet at the grid.
\end{proof}

\subsection{Composition and practical scope}

\begin{theorem}[Recovery with local readout faults]\label{th:noisycompose}
Under each stated per-grid fault budget, the unrestricted joint radii remain $1,4,10,23$ at
zero, one, two and three or more exchanges, respectively (the last lower bound assumes $d\ge47$).
In all three installations the sharp radius ten is attained within the five machine limits.
\end{theorem}
\begin{proof}
Local repair restores the original ordered word, so induction on exchanges reproduces every perfect-input
transcript. Conversely, zero faults are allowed and every added noiseless outcome is computable from the
original local word. Thus all converses of Table~\ref{tab:pairs} persist.
The implementation of Section~\ref{sec:ten} still sends $66$ then $175$ bits per port.
Adding the reservations of Appendix~\ref{app:noisytariff} gives the following separate installations.
\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrrr@{}}
\toprule
Readout & Faults/grid & Operations/grid & RAM bytes/grid & Shared ROM bytes\\
\midrule
Sparse & 1 & 61,960 & 26,048 & 51,954,688\\
BCH-type & 3 & 64,660 & 26,048 & 52,995,072\\
Three sparse snapshots & 4 & 63,112 & 26,048 & 51,954,688\\
\bottomrule
\end{tabular*}
\end{center}
These are analytical reservations after acquisition. No distance premise enters these three rows.
\end{proof}

\paragraph{System-wide restoration} Suppose each outcome flips independently with probability $\eta$,
the same for all check weights. For one block of length $L$, put
$Q_b(L)=\sum_{i=0}^b\binom Li\eta^i(1-\eta)^{L-i}$. A sufficient event for the BCH-type list has probability
$Q_3(L)$ with $L=57$ or $71$. For a sparse block, count $N$ pairs of supplemental columns whose XOR
is an unused discrepancy, and $T$ unordered triples of all columns of $[P\ I_r]$ whose XOR vanishes.
In tag order the counts are $N=(18,20,13,18)$ and $T=(100,150,232,100)$. With zero raw correction
on unused keys, two flips confined to any such pair also succeed. Hence a sufficient sparse event has probability
\[
 Q_{\rm sparse}(L)=Q_1(L)+N\eta^2(1-\eta)^{L-2}.
\]
For repetition, let $a,b,c,d$ be the binomial probabilities of zero through three flips at a coordinate.
Use the sparse length $L$ before tripling. A sufficient event has probability
\[
\begin{aligned}
 Q_{\rm rep}(L)={}&(a+b)^L+L(c+d)(a+b)^{L-1}\\
                 &+\binom L2 c^2a^{L-2}-3Tdb^2a^{L-3}.
\end{aligned}
\]
Start with at most one wrong majority. The only false acceptance of the alternate candidate there
requires a unanimous wrong bit and two split correct majorities forming a zero-sum triple.
There are $3T$ choices of triple and unanimous position. Also include the disjoint case of exactly
two split wrong majorities and no other faults.

Multiply the four tag probabilities, each raised to $M$. The following lower bounds are rounded down using
integer intervals. A zero is below the displayed precision.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
$\eta$ & Sparse & BCH-type & Three sparse snapshots\\
\midrule
$10^{-4}$ &0.885456634 &0.999999334 &0.999999999\\
$10^{-3}$ &0.000007400 &0.993657450 &0.999984342\\
$1/200$   &0           &0.038565453 &0.964144923\\
\bottomrule
\end{tabular}
\end{center}
At $\eta=10^{-3}$ the one-fault protection gives a system-wide guarantee of at least $6.3\times10^{-6}$,
whereas three snapshots give at least $0.99998$. The table sharpens both inequalities.
The calculation bounds a sufficient event for restoring \emph{every} word. Actual success may be higher.
The bounds apply to logical recovery on the corresponding data promise.
Circuit-level gate faults, hook errors, data motion during snapshots and scheduling simultaneous checks
that share qubits remain open.

\section{Scope and open problems}\label{sec:limits}

The sharp statements concern exchange count. We have no converse forcing $236$ bits for general protocols; the $360$-bit
result applies only to a self-contained two-hop description, and the nine-bit cut depends on the prescribed outputs.
Many binary AND gates may operate in parallel or share a word, so the circuit bounds of Appendix~\ref{app:lower} cannot
rule out an implementation within the five limits. On this instance the largest radius certified by the visit argument
is six jointly and seven for $X$ under the chosen cap; neither number bounds what another search could do.

\subsection{What persists in a connected cyclic cover}\label{sec:cyclic}
For $j\ge1$ set $s=8j$, $L=4s-6=32j-6$. Replace $G$ by $G\times\mathbb Z/L$ and each left and
right generator by $(s_i,v_i)$, where $v_i=\mathbf1_{i=10}-\mathbf1_{i=11}$. The marked labels are
inverses. Retain the local bases. With perfect readout and unrestricted computation and packets,
\begin{gather*}
[[479808L,\,58790L+48,\,d_j]],\qquad 24\le d_j\le48,\qquad R_3\ge11,\\
(R_0,R_1,R_2)=(R_0(Z),R_1(Z),R_2(Z))=(R_0(X),R_1(X),R_2(X))=(1,4,10).
\end{gather*}
Moreover, each channel can reproduce any fixed centralized syndrome fit modulo stabilizers in $8j+1$
exchanges. Collecting all blocks at every owner for arbitrary inputs requires exactly $8j+2$.
These CSS lifts~\cite{Guemard} have bounded distance as the covering degree grows.

\begingroup\small
\paragraph{Local transport}
Projection preserves slots and can only split neighbour groups. In Lemma~\ref{lem:geometry}(d)
use the union of fragments of the large group. A slice four-cycle would project to a four-cycle by
local bijectivity. Thus the singleton, one-exchange and forced-rectangle arguments still apply.
For the pure-$Z$ converse differences of Table~\ref{tab:pairs} split each nonsilent vertex into leaves,
one per incident edge. The three- and nine-edge trees lift from any root. For each $21$-site $Z$ difference
the right label is fixed and the left labels avoid $10,11$, so one source height gives a common target
height. For the pure-$X$ trees $J_0\subset J_1\subset J_2$, both $a_0=0$ and $B=(3,5,7)$ avoid $10,11$, so
$v_a=v_b=0$ on every site and each $J_r$ lies intact on a single sheet. Silent vertices stay silent in all cases. Pull each probe back on all sheets. Checks retain the
same labelled restrictions, every communication path projects, and the intersection with the single-sheet difference
remains a singleton and hence odd for every $L$.
The same argument lifts $L_Z$ on one sheet and $L_X$ on all sheets, giving $d_j\le48$.

\paragraph{Small silent words}
For a globally silent nonempty selection of at most $23$ sites count exceptional grids and occupied
ordinary lines on the two sides by $(m,k),(n,\ell)$. If $m\ge1$ and an opposite grid is exceptional,
at least $a(m)=7-2m$ distinct ordinary labels are needed, so $k=a(m)$.
Indeed $k\le7-2m$. At most $2m+1$ exceptional sites reach that grid unless they use a large group.
In that case the four-label rank test excludes it unless $m=1,k=5$. The sole exceptional source then
has at most eight sites, hence rank one, at most two nonsingleton labels and at most one singleton
reaching this neighbour. Thus the same bound holds. At most eight labels are active opposite, forcing
rank one. Among labels supplied solely by exceptional sources, at most $m$ are singletons. Counting
the rest twice gives at most $1,3,5$ active labels for $m=1,2,3$ respectively (one source cannot
repeat a label). Subtract from six.

If both sides are ordinary, a nonempty slice has minimum degree three, no four-cycle and at most
seven vertices per part. It must be cubic on seven per part, with each pair sharing a neighbour,
so projection is injective on each part. Translate one source to the identity. Enumerating a zero-sum
triple there and one through each neighbour gives seven sources, with at most four targets reached
three times, a contradiction. If exactly one side has exceptions, the ordinary side needs six labels
among at most seven lines. Thus no opposite ordinary line can get three suppliers. Exactly three
exceptional neighbours receive every line, with no repeated label by absence of four-cycles.
Their rank-one lists give a stabilizer rectangle as in Lemma~\ref{lem:rectangle}.

If $m,n\ge1$, impose $\ell\ge(3-n)a(m)$ and
$m(12-\min(6,n+\ell))+3k\le23$, and their reversals. Also $m+1+k-a(m)\ge3$
and conversely, since at most $1+k-a(m)$ ordinary lines can have any one label.
Each ordinary label needs three suppliers,
and singleton labels at an exceptional grid require distinct neighbours. Only $(m,n,k,\ell)=(2,2,3,3)$
remains. Each exceptional grid has at most five neighbours. Six active labels then require seven sites,
five singletons and one double by the tight $23$-site budget. Hence the channel
is $Z$. Each ordinary triple meets both exceptional grids and its opposite ordinary line. Each exceptional grid sends its five singletons to distinct neighbours. The ordinary lines are full,
so the double sends one cell to each opposite exception. Each exceptional pair carries two cells. The rank test excludes large groups, and four cells cannot project into
one small group. Of $169{,}632$ base choices of two sources, two targets and two cells in each of the four
groups, none gives three equal nonzero label sums on the four cells at every corner. This proves $d_j\ge24$.

For a difference of weight at most $22$ silent in a three-hop view and touching its owner, count sites
on owners within two hops. At most twenty give the rectangle proof on these sites, since
each immediate neighbour sees only counted owners. Otherwise at most one site lies beyond them.
Discard it if both endpoints are outside. All opposite blocks now vanish and equality of canonical
block sums excludes a lone outside owner site. Global silence then gives a stabilizer by the preceding
argument. Theorem~\ref{thm:contained} yields $R_3\ge11$.

\paragraph{Dimension}
Fix a primary label and strip its multiplier as in Section~\ref{sec:model}, inverting and swapping sides
for a left action. Matching tag coefficients gives
$q_i^\top(\alpha_{x,z}+\beta_{xs_i,z+v_i})=0$ for $q=u,w$, of widths $c=4,5$.
On one height the unmarked equations have nullities $13,5$. On two adjacent heights the two crossing
directions add ranks $20,2$, leaving $2c-2$ dimensions in each case. Common layer constants differing
by a vector annihilating $q_{10},q_{11}$ exhaust these dimensions. Undoing the primary shift, the
two coefficient matrices agree off the marked columns, hence everywhere by dual distance three.
The marked columns are constant across heights. With $h=9,10$ the primary dual dimension, the
intersection dimension is $ch+(L-1)(c-2)(h-2)$ by shortening at two independent coordinates.
Thus $k=(196-2(36+50))ML+86+38(L-1)$.

\paragraph{One exchange saved}
Let $D_t(k)$ be length-$t$ base products of height $t-k$ before reduction. From $D_0(0)=\{1_G\}$
iterate $D_{t+1}(k)=\bigcup_iD_t(k-1+v_i)s_i$, with impossible sets empty.
For $k=0,\dots,4$, $D_8(k)=D_{16}(k)$ with sizes $1,24,489,2404,2448$. The recurrence closes on
these indices, giving $D_s=D_8$ there. Also $D_t(k)=G$ for $t\ge8$ and $4\le k\le t$ by checking $t=8$
and appending height one or zero. Independent left and right words thus reach all base points
at displacement $|z|\le2t-4$ by splitting the loss $2t-|z|$ between them and using inversion for
negative heights. At $s+1$ only same-side antipodes can be missing, since $L/2=2s-3$ and the same side uses $s$ steps. Testing
$\bigcup_{i=0}^3D_s(i)xD_s(3-i)$ and the corresponding products with both factors inverted leaves
twelve holes precisely for the sixteen sources in $N_G(\langle s_{10}\rangle)$. All gaps close at
$s+2$, proving connectivity.

Prescribe owners over this normalizer as in Section~\ref{sec:three}. Each stabilizer grid has at most
two prescribed parallel lines, so the companion factor can isolate either by dual distance at least
three. The line spaces span each local kernel (ranks $160,146$), yielding the required right inverse.
To see that collection really needs the last round, take an unmarked primary slice and the two-height
strip containing the antipode and an adjacent height. A common nonzero colour at two missing grids
and zero elsewhere annihilates the layer constants above. It therefore lies in the image of the
transposed matching equations, realized by a site selection changing only those two blocks.
This last test uses unrestricted input weight.
\par\endgroup

\subsection{Open questions}
\begin{enumerate}[leftmargin=*]
\item Which radii from $11$ through $23$ are achievable with three exchanges under all five limits?
The cached implementation exceeds two limits even on the clean input.

\item What are the smallest widths for radii $4$, $10$ and $23$? Only the self-contained two-hop description has a
matching lower bound.
\item What is the exact pure-$X$ logical radius $R_r(X)=\lfloor(d_X-1)/2\rfloor$ for $r\ge3$? Through two exchanges
Table~\ref{tab:pairs} fixes $R_0(X)=1$, $R_1(X)=4$ and $R_2(X)=10$, whereas from three exchanges onward the exact
value reduces to the open pure-$X$ minimum distance $d_X\in[48,408]$~\cite{ExactDistance}.
\end{enumerate}

\appendix
\section{Word schedules and resource accounting}\label{app:word}

\subsection{A one-exchange implementation within all five limits}

\begin{theorem}[Physical radius four under the word budget]\label{thm:onework}
Fix either owner tag in each channel. One synchronous exchange of $18$ bits per active directed port, header included,
returns every original bit at joint radius four. The peak reservations are $51{,}029$ operations and $5{,}184$ mutable
bytes at a grid, with $40{,}617{,}088$ shared immutable bytes in total. No distance bound is used.
\end{theorem}

\begin{proof}
Group the labels at owner $x$ by their opposite endpoint, called a relay. Write $C_j$ for the raw owner column of label $j$
and $D_j$ for the raw relay column. Two incidence facts from Lemma~\ref{lem:geometry} are used: the columns of any one
group, or of any two groups together, are independent; and the smaller of any two groups has at most two labels, because
the two largest group sizes sum to at most five except for a $14$-site group, whose companions are single sites. Both
facts hold in both orientations.

Every relay with raw block $s$ sends on port $j$ the two bits $[s\ne0]$ and $[s=D_j]$, also when $s=0$; there are no
reverse transmissions. The first bit lets the owner count each active group once, at its least label; let $q$ be this
count. The second bit estimates the incident bit. A relay carrying at most one error produces correct estimates on all
its ports, including those to owners other than the one carrying its error; the test uses only the sender's basis.

If two relays adjacent to $x$ carry at least two errors each, then each carries exactly two, both are active, and all
four errors are accounted for, so $q=2$. Hence for $q\ne2$ the estimates are wrong in at most one group. Their
difference from the truth there has weight at most five, because at most one estimate at a relay is set. XOR the
columns $C_j$ of the estimated labels into the raw owner block. The resulting syndrome determines the difference, since
columns of any two groups are independent; toggle the labels it returns.

For $q=2$, a third relay hiding an error behind a zero block would need at least three errors besides the two active
groups, so the owner discards its estimates and solves on the two active groups alone. For each of the at most four
subsets of the smaller group, XOR its columns into the original owner block and look up the remainder in the other
group. Accept zero or a hit confined to that group. The true choice succeeds, and any successful choice is correct by
independence, even if a trial would produce more than four bits. Both branches use the same table, and the two channels
run on separate processors, each under the four-error hypothesis.
\end{proof}

\paragraph{Compiled tables} At each owner, list the empty set and every nonempty subset of a single group through size
five, sorted by the XOR of their raw columns. Each entry has two words: a key, and a value holding the group
representative, the length and up to five label bytes. Zero maps to the empty set. Keys are padded with all-ones
sentinels to $256$ entries, or to $4096$ at owners with a $14$-site group. There are $2{,}424$ ordinary and $24$ large
tables per channel; the largest have $222$ and $3{,}655$ entries before padding, zero included, and there are $588{,}696$
nonempty entries in all. A lookup starts at index zero and tries steps from half the capacity down to one, halving each
time, keeping a step if the probed key does not exceed the target; the final key must equal the target for a hit. All
targets have at most $50$ bits.

Each labelled port has a shared map word holding the $19$-bit physical identifier, the $13$-bit opposite grid identifier,
an eight-bit representative, a four-bit group size and an eight-bit second label if present. Two words per grid store the
role, port base, table base and capacity, and both raw column lists are present. For each installed channel, with one
owner tag fixed, the byte count is
\[
8\bigl[2M\cdot196+4M+392+2(2424\cdot256+24\cdot4096)\bigr]+2^{20}=20{,}308{,}544,
\]
where the last term reserves program and constants for $65{,}536$ two-word instructions; no transposed installation is
needed at run time. Every grid keeps $392$ distinct simultaneous one-word port buffers and $256$ private words: one input,
one status, four output limbs, two saved group records, eight label words, sixteen words for a trial and its result, $32$
for addresses and control, and $192$ registers and scratch words. No stack or cache is needed.

\paragraph{Word tariff} Use the scalar units with a scalar slot reserving $(A,R,W)=(4,4,1)$ throughout. A slot covers
a scalar primitive, an indexed load or store, or a control transfer; direct operand offsets, one base-plus-index address
and one destination suffice, with one instruction read and up to three further reads including literals. Large
immediates may be built by shifts. All label loops are unrolled with constant output-limb offsets. The low sixteen wire
bits are $2^{12}+2$ (opcode one, length two), followed by the activity and estimate flags, both computed from the input
before the exchange. The owner retains its original block.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
Reservation in scalar slots & Relay & Owner\\
\midrule
Entry, role and bases, initialization, status and exit & 128 & 128\\
Build and write each packet & $196\cdot12$ & 0\\
Inspect each received port and update estimates & 0 & $196\cdot20$\\
Save groups, count and guard & 0 & $4\cdot16$\\
Select mode, prepare trials and reset limbs if needed & 0 & 256\\
Trials including lookup and validation & 0 & $4\cdot256$\\
Unpack and toggle the result, write four limbs or clear on failure & 0 & 256\\
\midrule
Total slots & 2,480 & 5,648\\
Additional $(A,R,W)$ for barrier and transmission & $(197,196,0)$ & $(1,0,196)$\\
All operations & 22,713 & 51,029\\
\bottomrule
\end{tabular}
\caption{Fixed reservations at every grid, including the zero input. Each directed send adds one ALU operation and one
word read, each receipt one word write, and every grid pays the barrier.}
\label{tab:onework}
\end{table}

Building a packet allows, per label, a column load, two comparisons, two shifts, two ORs and a buffer store. On receipt
the owner allows a load, mask, comparison and branch for the header; a shift, comparison and branch for activity; a
port-map load, mask, comparison and branch for the representative; and a shift, comparison and branch for the estimate.
An estimate costs a column load, two XORs and at most two slots to form a limb bit. A representative hit pays separately for
the count, tests, branches and saving of the first two descriptors. Processing stops locally on a fifth active group,
with the overflow guard covered by setup slack, and the reservation includes receipt of every packet before processing.
Choosing the smaller group uses two size extractions and a compare-and-swap; at most two labels are extracted and their
columns loaded before the trials. Each trial allows $64$ slots to select a subset, form the key and save its labels,
$12\cdot8$ for the ordered probes (add, double the index, indexed load, compare and select), and $96$ for the final
address, two loads, comparisons, field extraction, group test, result selection and branches. For $q\ne2$ a single search
suffices. Each of at most seven output toggles fits in $24$ slots for a length guard, byte extraction, limb index and bit
computation, indexed read, XOR, store and control; the remaining slots cover finalization. Local failure clears the frame
and sets the status on an invalid header, an overflow or an exhausted search; it never occurs on the promise. There is
no further communication and no shared signal. The one-exchange verifier reconstructs the ports and raw
columns, verifies the table and rank conditions, runs packet and recovery controls and recomputes the reservations; these
finite checks support the proof but do not enumerate every weight-four error.

\subsection{A priced implementation of the restricted decoder}

This installation implements the $19$- and $20$-bit framed messages of Theorem~\ref{thm:restricted}, separately from the
one-exchange decoder. Bits on a wire have fixed site labels; no packet is addressed to a dynamically chosen site.

\paragraph{Removing signs} For binary variables $m_i$ with prices $d_i$, replace $m_i$ by $m_i+f_i$ over $\F$ with
$f_i=[d_i<0]$. The objective changes by a constant, the new prices are $|d_i|$, and the colours selected by $f$ are XORed
into the target $z$. All prices are integers: a relay receives $d_i\in[-1,3]$, and an owner at the last step uses
$d_i=1+B_i(1)-B_i(0)\in[-5,7]$.

\paragraph{Fourteen replies at once} Split a line into two halves of seven sites. For each half use its seven absolute
prices as a base-four address, and for every possible half syndrome store three words. The first two hold seven byte
lanes: lane $i$ is the least cost on that half when the shifted bit $i$ is forced to zero or to one, respectively. The
third repeats the unconstrained minimum in every lane. Exhausting the $128$ half masks defines these entries exactly, with
$48$ marking an impossible value. For every half syndrome $h$, load the three words of the left half at $h$ and the three
of the right half at $h+z$, with $z$ already adjusted; add the right unconstrained word to each left conditional word, and
conversely, and reduce the four resulting vectors by lane-wise minima over $h$. Every feasible mask has exactly one such
split, so the minima condition one bit of the full line. A feasible full cost is at most $42$ and every sum at most $96$,
so no byte overflows and an impossible term never wins; the two-colour covering fact makes both conditions on every bit
feasible. With conditional costs $L_i(0),L_i(1)$ at slot $i$, the reply is $(-1)^{f_i}\bigl(L_i(1)-L_i(0)\bigr)-d_i$;
subtracting the incoming price removes the target edge's own term, as the extrinsic message of
Theorem~\ref{thm:restricted} requires.

The packed minimum is explicit. Let $H$ have the upper bit set in each of seven bytes. For packed $x,y$ with all lanes
below $128$ compute
\[
b=((x\ \mathrm{OR}\ H)-y)\ \mathrm{AND}\ H,\qquad m=b-(b\gg7),\qquad x\ \mathrm{XOR}\ ((x\ \mathrm{XOR}\ y)\ \mathrm{AND}\ m).
\]
The subtraction cannot borrow across lanes, the mask is $127$ in a lane with $x_i\ge y_i$ and zero otherwise, and eight
scalar primitives suffice. Four running vectors start with every lane at $127$.

\paragraph{Final bit decisions} Owner prices have magnitude at most seven. Divide each half into four and three slots and
pretabulate, for each price tuple and each subset, its cost times $2^{14}$ plus its shifted physical line mask. Adding one
entry from each group for all $16\cdot8$ combinations, store the minimum key for every half syndrome; the syndrome
destination is a constant of the unrolled instruction. Minimize the sum of the two half keys at $h$ and $h+z$ over at most
$32$ choices. Disjoint masks make the low fields add without carry, and $2^{30}$ serves as an invalid key that dominates
every finite sum. Unshifting the winning bits by $f$ leaves the secondary order on the shifted mask, and the uniqueness
argument of Theorem~\ref{thm:restricted} applies to every minimizing mask.

\paragraph{Storage} Each installation uses the fixed labelled incidence wiring. Relay tables pad both syndrome ranges to
$32$. Across both channels the reservation is
\[
4\cdot4^7\cdot32\cdot3\cdot8+4(8^4\cdot16+8^3\cdot8)\cdot8+2^{20}+2^{22}=57{,}802{,}752\ \text{bytes}.
\]
The first two terms are the relay and owner tables. The third holds inverse-plane words, inverse colour maps, initial
message tables and descriptors: four banks of $1024+32+32\cdot14+512$ words fit, even with two further descriptor words at
each of the $4M$ grids. The last term holds static control and constants, enough for four distinct tag programs of
$41{,}000$ two-word instructions. There is no table of trial outputs and no per-site routing. Each grid reserves $392$
simultaneous port words and $512$ other words, $7{,}232$ bytes in all: $64$ words for the input, planes and symbols,
$64$ for signs, addresses, masks and status, $48$ for partial keys, $64$ for their reductions, $16$ for running vectors
and output, and $256$ registers and scratch words, reused after each line.

\paragraph{Complete reserved charges} We count each primitive of the unrolled program directly.
Fixed wiring and register operands have no data-memory access; every table load, working array read and write, dynamic
address, send and both barriers count. The dispatch allowance is for direct control, with no general-purpose instruction
interpreter. The host program may construct shared table entries on demand and repeat identical calculations, but every
grid is charged the full schedule independently on every input.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrr@{}}
\toprule
Event & Multiplicity & $(A,R,W)$ per event\\
\midrule
Both roles: setup, status and output & 1 & $(260,16,20)$\\
Gather planes, invert and unpack & $50$; $5$; $14$ & $(4,0,0)$; $(8,1,1)$; $(22,6,1)$\\
Barrier & 2 & $(1,0,0)$\\
Send, placement, transmit read, receive write & 196 & $(1,2,1)$\\
Control, spills and address reserve & 1 & $(2048,2048,1024)$\\
\midrule
Relay: input, sign shift and table address & 196 & $(32,2,2)$\\
Relay: line setup & 14 & $(52,2,0)$\\
Relay: joint half lookup and four packed minima & $14\cdot32$ & $(58,10,4)$\\
Relay: unshift, subtract and frame & 196 & $(25,2,1)$\\
\midrule
Owner: first message, including buffer write & 196 & $(9,2,1)$\\
Owner: read reply, shift sign and form address & 196 & $(33,2,0)$\\
Owner: line setup & 14 & $(62,4,0)$\\
Owner: partial-key preload & $14\cdot48$ & $(2,1,1)$\\
Owner: clear both half arrays & $14\cdot64$ & $(1,0,1)$\\
Owner: combine and minimize & $14\cdot256$ & $(5,3,1)$\\
Owner: join complementary states & $14\cdot32$ & $(9,2,0)$\\
Owner: extract and pack & 196 & $(9,0,0)$\\
\bottomrule
\end{tabular}
\caption{Each role pays the top panel and its own panel. The relay pays $(40{,}938,\,7{,}837,\,3{,}639)$, in total
$52{,}414$ operations; the owner pays $(38{,}110,\,15{,}705,\,6{,}607)$, in total $60{,}422$.}
\label{tab:restricted}
\end{table}

To check the slack: each gathered bit needs a shift, mask, shift and OR, and each inverse-plane address a base addition,
load and invalid test, an invalid entry selecting the zero list. A symbol uses at most five shift--mask--OR triples and an
inverse lookup. Per incident price the schedule allows header masking, a shift, bias removal, a sign test, absolute
value, a conditional colour XOR, mask insertion, and two shifts and ORs into the half index, with a bias of one on the first
send and six on the reply. Packets carry a fixed $16$-bit header, and even the larger per-line offset is a constant
number of shifts and adds, since three words occupy each half state. For one relay split the $58$ ALU operations cover
$32$ lane operations, four additions, an XOR, scaling of the two offsets by three, six load addresses and control; six
table words and four running vectors are read and the four new vectors stored. At the owner each combination uses two
partial keys and the incumbent with an addition, comparison, select and store; a join adds an XOR index and address to
the same comparison, and the line winner stays in a register. Unpacking uses fixed offsets into four output limbs. The
restricted-decoder verifier checks the tariff, $28$ physical examples and both local optimizations
against a full-domain dynamic program. Correctness on the entire promise follows from the decompositions.

\subsection{Two exchanges through ten errors}\label{app:tenbill}

For Theorem~\ref{thm:ten}, write the charge of an event as $(A,R,W)$,
its number of 64-bit primitives, data reads and data writes.
A row of multiplicity $n$ contributes $n(A,R,W)$. Each processor pays
all of its own costs. No spare work passes between processors.

\subsubsection{Relay reservations}
The first seven rows are charged once in full at the stated multiplicities.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Event & Count & ALU & Reads & Writes\\\midrule
Setup, controls, exception paths and scratch & 1&4800&1750&950\\
Parse ports and group descriptors &196&24&6&4\\
Find anchor, restrict and classify &10&485&137&48\\
Prepare an option list &12&430&138&82\\
Assemble and place reply &196&32&9&4\\
Link charge, outgoing three words and incoming two &196&1&3&2\\
Barrier &2&1&0&0\\\midrule
Open parent, including first infeasible test & variable&16&6&2\\
Enter child and restore parent & variable&32&12&8\\
Leaf, no generic toggle & variable&16&6&3\\
Leaf, one & variable&145&43&8\\
Leaf, two & variable&242&64&14\\
Leaf, three & variable&1950&480&170\\
Quotient leaf, any case & variable&480&130&30\\\bottomrule
\end{tabular}
\end{center}
The base charge is $(25984,8304,4374)$. The relay verifier gives a peak total of $60{,}808$ at five type-3 groups
and one type-11 group. The recurrence counts $173$ parent openings,
$254$ accepted children, $66$ leaves without a toggle and $16$ one-toggle
leaves. Hence the price vector is $(40256,13474,7078)$. This is a reservation over a superset of
inputs. It need not be attained.

For clarity, the following implementation details justify slack in
the event costs. Port descriptors are grouped by owner and store a
representative and up to three labels. A large group has a separate
static list. A fixed scan reads the two input words, checks the
header, unpacks and saves the raw block by port, and records nonzero
representatives and the exceptional group, if any. There are at most
ten nonzero owners. A sorted search uses fifteen probes, with
index increment, scaled address, read, comparison and select. The
anchor charge allows eight ALUs per probe, two labels compared
against at most fourteen, two masks accumulated and one insertion
into a type bucket. Small option lists use at most eight entries
with at most three fixed labels each. Allow fifty ALUs, sixteen
reads and nine writes per entry to form and store the three-word
XOR and price. The list can be produced in price order by the
finite menu cases. The launch allowance includes bucket scans,
large-list setup, status, constant loads, one final extraction of
the differing colour and clearing the reply symbols on ambiguity.
The reply uses the fixed two incoming port indices and a fixed
output field, with shifts and masks and three buffer writes.

Use depth-indexed records for recursion. One child fetches the
choice, tests and subtracts the price, forms three XORs, updates
the cursor and saves or reloads the tuple on return. A parent
also has one terminal test. For a dictionary leaf the compact
key array is separate from the values. Allow seven ALUs per
probe plus forty for validation, two XORs, and comparison with
the first surviving two-word list. Save the first two distinct
lists and ignore further hits. For the three-toggle case gather
at most fifty bits, then test at most four supports against five
planes with four masks each. Each trial makes fourteen colour
lookups from at most five bits, applies its cost test and packs
the survivor. The quotient leaf allows two seven-byte transforms,
fifteen ordered probes, two subtracted labels and fourteen
conditional accumulations. No table lookup or reply needs a
loop over all true inputs.

\paragraph{Storage}
Reserve $392\cdot3$ simultaneous port words plus 2,048 words for
two hundred received blocks, twelve menus of eight four-word
entries, 128 stack words, 256 descriptors, 192 words for masks
and plane scratch, and 888 further words for registers, addresses
and control. This is $25{,}792$ bytes at each relay. Across both
channels reserve
\[
8\big[2M\cdot196+48\cdot32768+48\cdot7\cdot256
 +2\cdot32768\cdot5\big]+2^{20}+2^{22}
 =28{,}812{,}288
\]
immutable bytes. The terms cover descriptors, the padded quotient
dictionaries, their byte transforms, and the padded anchor and
residual dictionaries (two and three words per entry). The final
allowances cover small tables and instructions respectively.
In particular a four-mask inverse plane entry with a count fits
one word, there are at most $2\cdot1024$ of them, and the 48 large
groups need only fourteen port entries each. Binary searches handle
misses explicitly. Host dictionaries and cached compilation in
the verifier implement these finite functions, while the tariff
charges the specified sorted probes at each grid.

\subsubsection{Owner reservations}
Pay the common rows, exactly one middle panel and at most one grid
calculation, even when several ports signal ambiguity.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}\toprule
Owner event & Count & $A$ & $R$ & $W$\\\midrule
Setup, input, output and status &1&1200&600&300\\
Form and place the outgoing words &196&6&1&2\\
Link reads, sends and arrivals &196&1&2&3\\
Barrier &2&1&0&0\\
Scan response headers and ambiguity indices &196&13&1&1\\
Control, registers and spill allowance &1&1200&800&600\\\midrule
\multicolumn{5}{@{}l}{\emph{No signalling port}}\\
Inspect a symbol and a diagonal block &196&9&2&0\\
Convert a nonzero leaf or root &11&35&8&1\\
Process a nonzero symbol &10&38&5&2\\
Project a nonzero leaf or $H(z)$ &20&208&48&10\\
Row initialization, supports and final prediction &14&110&22&12\\
Try a small mask &112&22&4&1\\
Initialize or finish its sample sum &42&14&3&1\\
One distance term &1344&6&1&0\\
Two quotient repairs, including validation &1&1200&360&180\\
Score a lift and maintain two minima &448&16&1&0\\
Prepare a possible grid solve &1&420&100&52\\\midrule
\multicolumn{5}{@{}l}{\emph{Signalling port present}}\\
Unpack and transform one raw block &28&54&11&2\\
Split a column observation &14&160&28&4\\
Outside-owner case or append one extra bit &1&500&200&80\\\midrule
\multicolumn{5}{@{}l}{\emph{One grid, either route}}\\
Extract and test one row observation &14&90&15&5\\
Repair at most two exceptional rows &1&630&118&40\\
Initialize one base row and update residual &14&75&10&5\\
Choose the directions and the largest three costs &1&470&100&50\\
Solve on a set of at most three rows &9&220&46&12\\
Score one grid and update the incumbent &40&132&36&20\\\bottomrule
\end{tabular}
\end{center}

\paragraph{Traffic and sparse projection}
Owner messages are the same raw value on all ports. Split once
at bit 48. Each port pays for its two buffer writes and transmission.
For the return scan, a mask and comparison check the header, a
shift and mask identify $\alpha$, and two comparisons and selects
record the signalling and matching states. Record a matching index
when present. With no signal, traverse in fixed row order. Read two
words per port. A shift and mask extract the symbol and a mask
extracts the diagonal block. Skip $i=t$ by fixed wiring. Test both
for zero. A nonzero block is transformed by at most five ten-bit
chunk lookups and XORs. For each nonzero symbol use precomputed
values indexed by $t,p,z_p$ to update the support mask, the
projection $H(z)$ and the four price planes below. These five
updates can use a packed 56-bit price word and a separate tensor
word. Reserve the remaining slots for tests, tracking active
positions and temporary stores. There are at most ten nonzero
leaves and at most ten affected rows $H(z)$, even on a fully
concentrated input.

For a given row keep all sample values in at most six registers,
six ten-bit lanes per word. For each of the at most five planes
of an input matrix, broadcast the plane by one precomputed
lookup. For each packed word AND this broadcast with the plane's
precomputed sample mask and XOR the result into the running
register. Plane extraction and lookup take at most five ALUs.
Each of six masks needs at most one indexed address, one load and
two ALUs. Thus even five planes take at most $5(5+18)$ ALUs and
35 reads, leaving room for the input and row bookkeeping.
No step looks up the result for a full measured matrix.

\paragraph{Prices and sparse correction}
At each $p$ encode the two-bit summand for $v_p=0$ in two bit
planes $a,b$ over the fourteen positions. Encode its XOR with
the summand for $v_p=1$ in planes $d,e$. The all-zero colour list
starts at $a=b=0$ with $d=e=2^{14}-1$. The price is
\[
 |a\mathbin{\mathrm{XOR}}(d\mathbin{\mathrm{AND}} v)|
 +2|b\mathbin{\mathrm{XOR}}(e\mathbin{\mathrm{AND}} v)|.
\]
Two masks, two XORs, two population counts, a shift and an add
suffice. For a short trial form the mask from at most three
stored bits by fixed ORs. The all-zero-symbol case checks the
singleton condition by comparing the packed samples with one
broadcast. Store each coset in consecutive addresses. For a
retained trial extract a lane by shift and mask, XOR the trial
syndrome, add the table base, read a distance and add to an
accumulator. Round by adding $N-1$ after scaling and shifting
right by $r$. For the lift scan one address increment, the price,
two comparisons and three selects suffice with a running best
row and second price.

In the two repair calculations, form the residual by conditional
XOR of the row quotients into at most five planes. Maintain the
largest two charges with ties by label. Allow thirty ALUs per row
for both tasks. Extracting a nonzero column uses a scan of the
OR of the planes and at most five bit extractions. Tables on
ordered labels hold up to two left inverse functionals. A trial
uses at most ten conditional XORs for projection, ten for
reconstruction, at most two changed prices, and a consistency
test. Even allowing four ALUs per conditional XOR, two hundred
ALUs per trial suffice. These operations also cover the smaller
one-grid quotient repair.

\paragraph{One-grid scoring}
The alternative path reads only the fourteen selected relay and
owner words after the common scan. Use twelve ordered probes in
each padded 4096-entry split dictionary, with at most eight ALUs
and one read per probe. The outside-owner dictionary has at most
196 keys. Include validation, extracting the extra site and
converting the columns to canonical matrices. In the grid
calculation the colour of an aligned observation is known in
advance. Extract one plane and test the other three, updating the
aggregate by XOR. Initialize base rows by lookup and form $D$ in
four planes. Take the first two different nonzero directions by
scanning the OR, then the OR masked off wherever the first direction
occurs. A pair list is indexed by the resulting directions.
Three comparisons and conditional swaps per row select the top
three $\mu_i$ together with their indices.

For a proposed set use the stored left inverse on at most three
labels. Allow twelve conditional XORs for solving and twelve
for checking, three primary-syndrome lookups, and charge the
dependency test and loop controls. Each trial changes at most
three rows. Keep the base grid and its key in four limbs of up
to four 14-bit fields each, reversing bits within a row by
lookup so that the first index has highest priority. At a tie
the larger membership key wins. Copy the four-limb base key,
apply the trial changes by three indexed field XORs, and update
the weight by at most three differences of population counts.
For each row allow 26 ALUs, eight reads and four writes for the
row value, address, reversed field, shift, score and replacement.
The remaining 54 ALUs, twelve reads and eight writes cover key
comparison, copying, incumbent update and control. The final output
uses fixed shifts, masks and ORs to pack 196 bits, including the
$X$ transpose. The common setup and output allowance covers three
ALUs per bit and four word stores.

\paragraph{Memory and totals}
At each owner reserve $392\cdot3$ buffer words and 2048 additional
words. Allocate 256 to converted blocks and flags, 256 to symbols
and support descriptors, 256 to sample fields and prices, 256
to row and solve scratch, 256 to grid scoring, 256 to selectors,
addresses and control and 512 to registers, spills, status and
input/output. Reuse scratch across rows and trials. Direct offsets
in the port wiring require no inferred site IDs.

For both owner tags together reserve 22 MiB of immutable memory.
One MiB covers the $14\cdot4096$ padded two-word split entries.
Four MiB hold the following maps. In each channel reserve three
$2^{14}$-word arrays for the primary syndrome, cosets and bit
reversal, 1024 distances, $14^2\cdot5\cdot6$ sample masks,
$3\cdot1024$ broadcast and small projection entries, and
$512\cdot4$ small selectors. Each of four raw conversions needs
at most $5\cdot1024$ words. One further MiB covers two-word
symbol tables ($2\cdot14^2\cdot32$ addresses), left inverses,
pair lists, constant data and status masks. The remaining 16 MiB
cover direct control, allowing $2^{20}$ two-word instructions.
The repeated arithmetic can use the same labelled routines on
all processors of one tag. Even reserving separate program
regions for both channels, four complete paths per channel and
65,536 two-word instructions per path stays within that cap.
The two channels are installed simultaneously.

The common, ordinary, signalling and grid panels sum, respectively, to
\[
 (6322,2184,2076),\quad (28133,4624,785),\quad
 (4252,900,192),\quad (10670,2422,1138).
\]
The ordinary path with a grid solve costs $(45125,9230,3999)$,
total $58,354$. The signalling path with a grid solve costs
$(21244,5506,3406)$, total $30,156$. The relay peak is $60,808$.
Each processor needs at most 25,792 mutable bytes. Joint immutable
memory is $28,812,288+22\cdot2^{20}=51,880,960$ bytes. Both
exchanges fit the packet gate. This proves the resource bounds of Theorem~\ref{thm:ten}.

\subsection{Readout repair before the first exchange}\label{app:noisytariff}

Acquisition supplies two $64$-bit words (raw and supplemental), or three pairs for repetition.
The reservation includes all subsequent accesses and the final write to the original input slot.
Use the scalar tariff $(A,R,W)=(4,4,1)$, with one instruction read and up to three other reads per slot.
A parity step loads a coefficient mask, forms the AND with the raw word, counts its set bits,
keeps the low bit, shifts and XORs into the discrepancy. Reserve eight slots per step.

\begin{center}\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lrrr@{}}
\toprule
Scalar slots & Sparse & BCH-type & Three snapshots\\
\midrule
Parity steps & $8\cdot8$ & $21\cdot8$ & $2\cdot8\cdot8$\\
Ordered probes & 0 & $16\cdot8$ & 0\\
Decode positions & 0 & $3\cdot12$ & 0\\
Input, selection, lookup, control, output & 64 & 96 & 128\\
\midrule
Total slots &128&428&256\\
Added operations &1,152&3,852&2,304\\
\bottomrule
\end{tabular*}
\end{center}

For sparse readout, index a $256$-word table per tag by discrepancy. Return the raw correction mask,
with zero on unused entries. For repetition form each majority by three ANDs and two ORs, and each
nonunanimity mask by two XORs and an OR. Two population counts and an addition give $|J|$.
The second parity pass tests the alternative word of Proposition~\ref{pr:noisyrep}.
The fixed allowance covers six loads, $32$ slots for votes, masks and counts, $32$ for candidate
formation and testing, and $58$ for lookup, control and writeback.

For the BCH-type list, store one sorted array of $65{,}536$ words per raw width shared by its two tags.
Pack the $21$-bit discrepancy above three six-bit raw positions, using $63$ for empty positions.
Pad with all-ones words. Starting at index zero, try steps $2^{15},\ldots,1$, keeping the advanced index
if its entry is at most the requested discrepancy with all $18$ low bits set. Zero is a stored key.
An addition, address formation, load, comparison and selection suffice for each probe. Extract each
position by a shift and mask, test it, form its bit and selectively XOR. Off the fault promise the result
can be arbitrary.

Reserve $32$ extra mutable words per grid, including the six input slots, and $65{,}536$ shared program
and constant bytes. Four unrolled programs at two words per slot, the coefficient masks and $4{,}096$
descriptor bytes fit since $4\cdot428\cdot16+4\cdot21\cdot8+4096\le65536$.
Add $8\cdot4\cdot256$ table bytes for sparse or repeated readout, or $8\cdot2\cdot65536$ for BCH-type
readout. Adding to $(60{,}808,25{,}792,51{,}880{,}960)$ gives the three rows of
Theorem~\ref{th:noisycompose}. No extra message or overlap of the two phases is assumed.

\section{Routing the third exchange}\label{app:packets}

\begin{proof}[Proof of Theorem~\ref{thm:packets}]
Label the first and opposite parts of one channel by the $M$ group elements. Let $s_v$ be the least weight of a set of the
$196$ columns at $v$ that explains its measured block. Within either part the stars partition the sites, so for every
subset $I$ of one part
\[
\sum_{v\in I}s_v\;\le\;\sum_{v\in I}|E\cap\operatorname{star}(v)|\;\le\;23 .
\]
This pays for a collection of distinct origins of one part at once; it need not hold for mixed parts or when an origin
occurs twice.

\emph{Wire format.} A zero block contributes no token. For $1\le s_v\le6$ the token is the sorted labels of a minimum
support, eight bits per label plus a continuation bit; for $s_v\ge7$ it is the reserved byte $255$ followed by the
original $50$ or $36$ bits. A token therefore takes at most $\min(58,9s_v)$ bits. Every packet has a $16$-bit opcode and
length header, and an empty packet costs $16$ bits. In exchange one, each nonempty source sends one token along every
port in both directions. Every later nonempty packet starts with thirteen occupancy flags before its ordered tokens, and
port and lane determine the origin from fixed tables. Hence a packet has at most
\[
16+13+9\cdot23=236\ \text{bits},\qquad\text{and}\qquad 16+13+13\cdot58=783\ \text{bits without the promise},
\]
and the larger buffer is reserved as well. Label zero survives through the occupancy and length fields.

\emph{Scheduling.} Exchange two carries disjoint subsets of the tokens received in exchange one, in both directions, so
that each target obtains one occurrence of every reachable same-part block, including its own. In exchange three the
opposite grids forward same-part tokens to the first-side owners, after which every owner holds every opposite block. The
$192$ owners with one missing first-side block recover it from the parity identity after basis conversion, and the $240$
remaining deficient owners use their own input as prescribed owners. Construction B shows that these data suffice.
Uniqueness modulo stabilizers at half the distance enters only through the correctness of the preliminary search.
\end{proof}

\paragraph{Indexing} Write $A[z,j]=s_azs_b$ with $j=14a+b$. A physical label is normalized by inverting neither generator
at tag $00$, both at $11$, the right one at $01$ and the left one at $10$; a route is reversed by inverting both generators.
All entries are compared with the physical adjacency arrays, and parallel incidences keep separate ports.

\subsection{Exchange two}

For each of the eight seed destinations $z$ enumerate the paths $z\xrightarrow{\,j\,}v=A[z,j]\xrightarrow{\,k\,}t=A[v,k]$, which carry a
token from $t$ to $z$ in the reverse direction, and select exactly one pair $(j,k)$ for each reachable $t$. Origins are
processed in increasing order of path count and then of index, and each takes the least-loaded eligible $j$, ties going
to the first label. The resulting load bound is verified on this graph.

\paragraph{Compressing the table} The $24$ elements $g$ with $Sg=gS$ induce, through the maps $z\mapsto gzh$ for two such
elements, permutations of the labels by conjugation. Propagating the eight templates at destinations $0,1,9,16,18,22,128,214$
covers all $2448$ destinations. Use the first eligible pair of multipliers in index order to transport the seed route. The greedy tie rule is applied only at the seeds. Of their $8\cdot196$ input ports, $819$ take twelve lanes and $749$ take thirteen. The
expanded check confirms origin identity and uniqueness on all $5{,}991{,}744$ reachable pairs per part and independently
computes the complement among all $M^2$ pairs: the $960$ holes are distributed as
$2016\cdot0+192\cdot1+216\cdot2+24\cdot14$. The finite check of the expanded table suffices without the symmetry argument.

\subsection{Exchange three}

For each receiver $z$ and opposite origin $t$ write $t=13j+i$. The main port is $L(j)=(23j+17)\bmod196$, in lane $i$. If
$A[z,L(j)]$ lacks $t$, the main lane stays empty and a spare is chosen from $L(189),\dots,L(195)$, in that order, with room
and visibility. There are $960$ repairs, at most twelve per receiver; the initial identity ordering failed this test. The
final check verifies all $5{,}992{,}704$ ordered pairs against the relay's inventory. There is no request message.

After these exchanges the owners apply the transported parity identity and Construction B. A lane assigned to a silent
origin carries no token. All terminal input is in raw order, although sums are formed in the common basis. The schedule
sends $5\cdot479{,}808$ directed packets per component, against $3\cdot479{,}808$ in the literal flood, counting empty
headers. No relay ever sends a full two-hop view, so the lossless two-hop bound of Proposition~\ref{prop:twohop} does not
apply to it.

\paragraph{Sharpness of the format} At the first full template into grid $0$, put a pair of labels on ten first-side
origins and a singleton on the last three; the pair is $(0,2)$ for $X$ and $(0,1)$ for $Z$. The pair sums are nonzero and
absent from the singleton columns, the $23$ physical sites are distinct, and both serialized packets have exactly $236$
bits. Optimality over other formats is open.

\section{Pair tests and the extension of partial outputs}\label{app:pairs}

\paragraph{The exact test for one pair} Write $S_Z=\rowsp H_Z$ and let $J$ be the set of sites whose owners see identical
measured blocks within two exchanges on inputs $e$ and $f$. With $E=e+f$, a pair can be served by some decoder if and only
if
\[
\pi_JE\in\pi_JS_Z\iff P\cdot E=0\ \text{for every }P\in\ker H_Z\ \text{supported on }J .
\]
Indeed the two outputs must agree on $J$; if a stabilizer $s$ has the required projection, assign the outputs $e$ and
$f+s$, using the different views elsewhere to choose between them. The duality follows by extending a separating
functional by zero.

\paragraph{The supports} With the subgroup $H$, the generators and the representatives $r_a$ of
Section~\ref{sec:model}, the sets $L_{Hx,b}=\{(\tau_ahx,a,b):h\in H,\ a\ne10,11\}$ are disjoint as $Hx$ and $b$ vary; for
fixed $a$ and $b$ the translated cosets partition the group. Each support has sixteen triples in each measured part, and
every triple consists of distinct nonzero columns summing to zero. These facts are checked at the seed, transported by
right multiplication on the two parts, and the column test is repeated for every $b$.

\paragraph{Why two inputs do not suffice in general} Take three bits with $S=\langle111\rangle$ and the cyclic rows
$x_i+x_{i+1}$; processor $i$ sees row $i$ and owns bit $i$, and the promise is zero and the three unit vectors. Each pair
of units agrees at exactly one row, where the projection of $S$ is full, so every pair test passes. Yet if the frame on
the unit $e_i$ is $e_i+c_i\cdot111$, indistinguishability at processor $i$ forces $c_i+c_{i+1}=1$, and summing the three
equations gives $0=1$. No local truth table exists although each pair passes separately.

\subsection{An exact extension criterion}

Let $T_i$ be the disjoint owned blocks of arbitrary partially informed processors and $T$ their union. Assume that a
nonempty promise admits a common successful representative $f(y)$ for each full syndrome $y$, and that every remaining
owner can reconstruct $y$ and reproduce the prescribed answers $u_i(v_i(y))$. Then these rules extend to a correct
decoder precisely when
\[
u(v(y))+\pi_Tf(y)\in I=\pi_TS\qquad\text{for each promised }y .
\]
Necessity follows by subtracting two successful frames; for sufficiency, add a fixed linear lift on $I$ to $f$ and issue
each owner's part. No terminal coordination is used.

\paragraph{A rank test} For a measurement matrix $M$ and linear views $v_i=V_iy$, let $K_i=\pi_{T_i}\ker(V_iM)$ and
$D=\bigoplus_iK_i$. If a local answer may be the projection of any solution of its visible equations, all such independent
choices extend if and only if $I=D$: each discrepancy lies in $D$, and conversely, at a single reachable syndrome the
blocks can be varied independently by all of $D$. The kernel is taken before projection because unowned coordinates also
affect the view. With a smaller menu of allowed choices this equality can be stronger than needed.

\paragraph{A promise-aware version} Even for nonlinear views, let each owner choose any restriction of a successful frame
for some promised input that produces its view, and replace $K_i$ by the span of differences between two allowed choices
at the same view, over all reached views. Again every table extends precisely when $\bigoplus_iK_i=I$. The restriction of
$f$ is always allowed, and stabilizer variation gives $I\subseteq\bigoplus_iK_i$. Conversely, if every table extends,
change one entry and subtract the two completions on an input reaching it; each generating difference, isolated in its
own block, lies in $I$.

\subsection{Nine logical conditions and two transcript tests}

\paragraph{The enlarged prescription} Let $L$ be the nine-bit observable constructed below for either $X$ orientation.
In this subsection $W=[w_0\ \cdots\ w_{13}]$ is the five-row colour matrix.
The matrix $R=[R_0\ \cdots\ R_{13}]$ has nine-bit columns, listed in decimal by increasing $b$.
\[
R=(0,0,0,1,0,0,2,4,8,16,32,64,128,256).
\]
For one owner part let $A$ be the $432$ owners with missing same-part blocks. On their sites write $I$ for the projected
stabilizers, $J$ for the projected measurement kernel and $D$ for the direct sum of the local kernels, so that
$I\subseteq J\subseteq D$. In each stabilizer grid eliminate the coordinates of all active owners except $u$; the surviving
rows on $u$ belong to $I$. Pool them by owner, take their direct sum, and reduce every projected generator modulo this sum;
the kernel of this reduction on $I$ is exactly the sum used. The recorded dimensions are:
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Orientation & Isolated & Residual & $\dim I$ & $\dim D$\\
\midrule
00 & 67,488 & 1,632 & 69,120 & 69,120\\
11 & 67,680 & 1,440 & 69,120 & 69,120\\
01, 10 & 54,600 & 8,463 & 63,063 & 63,072\\
\bottomrule
\end{tabular}
\end{center}
For each of $01$ and $10$ introduce one bit per pair $(u,a)$ with $u\in A$, extended by zero, and require orthogonality to
the four planes of $U$ at each owner and at the transverse stabilizer grids after transporting row labels. Each system has
nullity one. Assigning the column $R_b$ to a selected $(u,a,b)$ and zero elsewhere, XOR over all $176{,}256$ raw $H_X$ rows
verifies annihilation by both families. Stacking the nine rows at $u$ with the $50$ measurement rows raises the rank by nine
for all $192$ one-hole, $120$ two-hole and $24$ fourteen-hole owners and by zero for the other $96$; this increase is the
rank on the local kernel, so each family identifies $D/I$ with nine bits. A one-hole owner can cancel all other images, so
the remaining projection has rank $431\cdot146=62{,}926$.

\paragraph{Eighteen pairings} To test logical independence, first impose $W$ at each $g$ on a fixed $a$-slice, then
eliminate the remaining $W$ checks at $gs_b$ and test each dependence at all row labels until the physical pairings span
eighteen bits. The verifier regenerates each witness as a fixed $a$ and pairs $(g,b)$, giving sites $196g+14a+b$; the low nine bits of a
pairing refer to $01$ and the high nine to $10$. Both halves of the $H_Z$ syndrome vanish on each pure $X$ witness, and
pairing rank $18$ excludes every nonzero combination from the measured row space. Each orientation therefore has
$\dim(J/I)\ge9$, so $J=D$: these are eighteen independent logical pairings on the measured kernel, with no distance
assumption.

\begin{proposition}[Sensitivity of a released owner]\label{prop:sensitivity}
In the separate $X$ network with $01$ ownership, release owner $1$, and suppose that the other $431$ prescribed outputs
stay fixed whenever all first-side masks stay fixed. Correctness through weight $12$ then requires at least $512$
distinct incoming third-exchange transcripts at owner $1$.
\end{proposition}

\begin{proof}
Every successful output $F$ satisfies $L(F)=L(e)$. The inputs $\{16661\}$ and $\{16856,18040\}$ already have identical
first-side masks and dual difference $8$, so fixing all $432$ outputs from that side alone would fail at radius two. At
owner $0$ use the sites with labels $(8,b)$ selected by $v\in\F^{14}$, and write $Wv$ for their five-bit column sum; its
value determines the owner block. The dual columns at these sites are the entries of $R$, and the stacked matrix $(W;R)$
has rank $14$. All $512$ solutions of $Wv=3$ have weight at most $12$ and distinct values $Rv$. Owner $0$ is the only hole
of owner $1$ and shares no opposite neighbour with it, so owner $1$ has identical observations through exchange two.
Since $L$ vanishes off the $432$ owners, owner $1$ must distinguish all $512$ values: nine bits of capacity across its
whole incoming transcript, with no per-port inference.
\end{proof}

For sharpness within the family, each row of fourteen dual columns at a fixed owner and $a$ is zero or $R$. XORing the
physical rows of the latter kind gives $p$ with $\wt(p)\le\wt(e)$ and $L(e)=Rp$, and elimination on each local column list
shows that the contribution to $Wp$ factors through its measured mask; fixing the first-side masks therefore fixes $Wp$.
The maximum number of values at radius $t$ is exactly $\max_s|\{v:Wv=s,\ \wt(v)\le t\}|$, attained on a single row, and
enumeration of $2^{14}$ vectors gives $511$ at $t=11$ and first $512$ at $t=12$.

\paragraph{Changing the first-side masks} Now prescribe a minimum section at all deficient owners except a released
one-hole owner $x$ on $01$, and, for the analysis, prescribe it virtually at $x$ too. XOR the rows defining $L$ across the
$432$ owners, applied to the error plus its prescription, to obtain a fourteen-bit vector $p$. Each plane of the change of
row sums lies in $U$, so $Wp=0$ by selector orthogonality, and the required contribution of $x$ differs from its virtual
contribution by $Rp$, while the virtual contribution is fixed on the clean view of $x$. The following construction
saturates this observable by radius eight while letting the masks at other owners vary. For each five-bit $h$ let $j(h)$
be the lowest-weight preimage under $W$, ties broken lexicographically on the sorted labels; put
$c(z)=\min_h\wt(z+j(h))$ on $\ker W$; start from $d_0(0)=0$ with all other costs infinite; and compute
$d_{m+1}(z)=\min_{q\in\ker W}\bigl(d_m(q)+c(z+q)\bigr)$. Each summand realizes one additional selected row, since a row
error with residual $z$ has the form $z+j(h)$. The third and fourth tables agree entrywise, and the numbers of words $z$
with $d_3(z)\le t$ for $t=0,\dots,8$ are $1,1,32,102,297,438,508,511,512$. The verifier realizes each residual on
the selected rows $8,9,12$ of every possible hidden owner with the same local labels. For a nonzero rank-one shift of row
cost $\gamma$, at least four outside rows change, costing at least $4\gamma$ against a saving of at most $3\gamma$ on the
three inside rows; higher ranks introduce at least eight other nonzero rows against an original prescription cost of at
most six, because two independent planes in $U$ have joint support at least eleven and each row leader costs at most two.
In rank one the bound on savings follows from the triangle inequality for minimum row costs, and the factor $\gamma$
matters: in the recorded example with dual value $127$ and inside colours $(20,14,9)$, adding symbol $20$ on the $U$ word $13251$ saves four inside while
$\gamma=2$. Hence the minimizing list is unique. These inputs leave the released owner's first two exchanges unchanged,
since the hidden owner shares no neighbour with it, and because $(W;R)$ has rank $14$ all $512$ contributions are distinct
and exhaust the nine-bit observable by radius eight. The counts are cumulative for this construction, saturation at $512$
follows from the codomain, and the statement concerns the prescribed architecture only: in Construction B the one-hole
owners all solve, and the same single-inbox inference would be unjustified.

\begin{proposition}[A self-contained two-hop message]\label{prop:twohop}
For a fixed sender in either separate channel, the exact fixed payload length for a lossless description of its closed
two-hop view, with no side information beyond public data, is
\[
B_t=\lceil\log_2U_t\rceil,\qquad U_t=\sum_{i=0}^{t}\binom ni,\qquad0\le t\le23 .
\]
\end{proposition}

\begin{proof}
The supports bound the number of views by $U_t$, so a sorted index suffices. Conversely, at least $2434$ same-side owners
are visible and disjoint, each with $196$ different singleton masks; pair sums other than zero and singletons give $17{,}850$
further masks in $Z$ and $18{,}074$ in $X$. Fixing one representative for each retained mask, independent choices on these
owners give distinct views, at least $[z^t](1+196z+17850z^2)^{2434}$ of them even at exact weight $t$. For
$1\le t\le23$ exact integer expansion puts this coefficient strictly above $2^{B_t-1}$, while $U_t<2^{B_t}$; at $t=0$ there
is one view. The lengths at $t=14,15,16,23$ are $228,243,258,360$ bits, so with a $16$-bit header the $256$-bit port first
fails at $t=15$. If the length may vary, strings of length at most $b$ number $2^{b+1}-1$, which saves exactly one bit for
positive $t$. The bound addresses only independent descriptions of the full view.
\end{proof}

\section{Lower bounds on any correct frame}\label{app:lower}

A protocol may collect the complete syndrome in three exchanges and still be unable to evaluate its frame cheaply. This
appendix counts the independent high-degree functions that every correct frame must supply and locates them on owners and in circuits.

Fix $16\le t\le23$. In one component write $M$ for the measurement matrix and $S\subseteq\ker M$ for the same-type
stabilizer space. On the set of syndromes $Y_t=\{Me:\wt(e)\le t\}$, quotient the space of binary functions by the
restrictions of polynomials of degree below $32$ in the raw syndrome bits, and write $[\,\cdot\,]$ for a class. Linear
changes of basis preserve this filtration. For two components the domain uses union weight at most $t$.

\begin{theorem}[High-degree output dimension]\label{thm:degree}
Among deterministic correct frames $F$, the least possible dimension of $\operatorname{span}\{[F_i]\}$ is $k=58{,}838$ for
one component and $2k=117{,}676$ jointly. Three unrestricted exchanges attain these dimensions \usesdge{47}; the lower bounds use
no distance bound.
\end{theorem}

\begin{proof}
The linear map $p\mapsto[p\cdot F]$ on $S^\perp$ vanishes on $\rowsp M$ because $MF(y)=y$. Take any other $p\in S^\perp$
and choose $c\in\ker M$ with $p\cdot c=1$. Suppose $p\cdot F$ had an extension $g$ of degree below $32$. Restrict $x$ to
the coordinates of $c$ and multilinearize $h(x)=g(Mx)+p\cdot x$. Correctness gives $h(x)=0$ at every $x$ of weight at
most $t$, and evaluating in increasing order of support annuls every coefficient of degree at most $t$. Since $Mc=0$,
$h(x+1)+h(x)=1$ on the whole cube on $\operatorname{supp}c$, so the sum of all coefficients of $h$ is $h(1)=1$. The
difference $h(x+1)+h(x)$ is constant, so the sum of its degree-$16$ coefficients is zero; that sum equals
$\sum_j\binom j{16}$ times the coefficients of degree $j$. The surviving coefficients have $16<j<32$, where
$\binom j{16}\equiv1\pmod2$ because $(1+z)^j=(1+z^{16})(1+z)^{j-16}$ in characteristic two. Hence the sum of all
coefficients of $h$ is zero, a contradiction. No value of the decoder outside its promise was used.

Thus $S^\perp/\rowsp M$ injects into the output span, which gives $479{,}808-176{,}220-244{,}750=k$ dimensions. Jointly,
restrict a putative relation first to pure $X$ and then to pure $Z$ inputs: the parity from the absent channel vanishes
because its output is a stabilizer, so the two injections contribute independent dimensions.

For attainment, $d>2t$ suffices. Any deterministic feasible support $E(y)$ of weight at most
$t$ agrees modulo $S$ with every promised preimage. Take a linear right inverse $R$ on $\operatorname{im}M$ and a linear
section $\sigma$ of $\ker M/S$, and put $f(y)=Ry+\sigma\bigl((E(y)+Ry)+S\bigr)$. Then $f(y)+E(y)\in S$, and only the $k$
coordinates of the coset can add nonlinear classes. In the three-exchange Construction B use linear local right inverses
at the $240$ prescribed owners; every other owner reproduces $y$, the prescribed bits and $f$, the difference between the
prescribed bits and the projection of $f$ lies in the direct sum of local kernels, and the surjective stabilizer
projection has a linear right inverse there. Adding that lift to $f$ and issuing the owned bits adds no new classes.
Applying the construction to both components proves joint attainment.
\end{proof}

The count concerns dimension modulo degree below $32$; the construction places no upper bound of $32$ on the degrees of
the surviving functions. For smaller radii the same feasibility argument needs only \usesdge{13} through radius six and
\usesdge{37} through radius eighteen.

\begin{proposition}[Active owners]\label{prop:active}
On the pure-component promise, at least $411$ owners in $X$ and $376$ in $Z$ have an output bit with no extension of
degree below $32$. The bound holds in either ownership orientation, even with full syndrome access.
\end{proposition}

\begin{proof}
Suppose all such owners fit in a set of $a$ grids with union $T$, padded if necessary. The output classes satisfy
$M[F]=0$; applying independent linear functionals on their span gives at least $k$ independent vectors of $\ker(M|_T)$,
because the classes span and vanish outside $T$. Hence $k\le196a-\operatorname{rank}(M|_T)$. Select $b$ of these grids
uniformly at random. At each opposite block with $h$ distinct selected neighbours the selected columns have rank at least
$\min(h,2)\ge h-\binom h2/3$, since their labels give distinct nonzero columns, and opposite blocks use disjoint sites.
The unselected grids supply another $r(a-b)$ independent owner rows that vanish on all selected sites. Let $D^*$ be the
sum of the $a$ smallest numbers of distinct neighbours in the owner part; for each owner sum its $a-1$ largest
common-neighbour counts with other owners, and let $P^*$ be the sum of the $a$ largest of those sums. These bound the
degree sum from below and the ordered pair sum from above. Averaging, and halving the latter for unordered pairs, gives
\[
k\le(196-r)a+rb-\frac{bD^*}{a}+\frac{b(b-1)P^*}{6a(a-1)} .
\]
Exact evaluation gives the same constants in both orientations of each channel:
\begin{center}\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 & $r$ & $a$ & $b$ & $D^*$ & $P^*$ & Floor of the bound\\
\midrule
$X$ & 50 & 410 & 16 & 73,136 & 4,114,376 & 58,787\\
$Z$ & 36 & 375 & 18 & 66,696 & 3,509,949 & 58,722\\
\bottomrule
\end{tabular}
\end{center}
Both floors are below $58{,}838$, contradicting the assumed sizes.
\end{proof}

\begin{proposition}[AND gates]\label{prop:and}
With free affine wiring over $\F$, a joint decoder needs at least five binary AND layers and at least $117{,}706$ binary
AND gates.
\end{proposition}

\begin{proof}
Degree at most doubles per AND layer, so degree $32$ needs five layers. The $j$th AND gate in topological order has degree
at most $j+1$: treat each gate output as a variable, substitute the gate definitions in reverse order and multilinearize
after each substitution, so that a variable occurs at most once per monomial and the degree grows by at most one
\cite{FindBoyar}. The first $30$ gates therefore contribute nothing in the quotient, and each later gate adds at most one
dimension, so at least $2k+30=117{,}706$ gates are needed. Neither bound counts exchanges or operations on $64$-bit words.
\end{proof}

\section{Search barriers at one informed grid}\label{app:search}

All searches in this appendix run sequentially at one informed processor. A local update takes place at one grid, but
choosing it, or backtracking through its alternatives, can require global information, so a local patch rule does not
imply a fixed message radius.

\paragraph{Local weight} For a grid $v$ with canonical block $S_v$ let $\phi(S_v)=\min\{|J|:\sum_{j\in J}T_j=S_v\}$ and
$\Phi=\sum_v\phi(S_v)$. Left multiplication by an invertible change of coordinates preserves $\phi$ when both syndrome and
columns are transformed. To compute $\phi$, choose a preimage word in each primary coset specified by the syndrome planes,
at most $2^{4\cdot5}$ tuples; for each resulting colour list choose a lightest set giving each symbol on its line. Costs
add over lines, and every explanation arises from one tuple. Direct enumeration shows that a symbol costs zero, one or
two according as it is zero, a colour, or anything else. The same construction works with forbidden and free cells by
changing the line minimization. Every nonempty local dependency on at most five cells lies on one line, since each used
line needs at least three cells when the list is zero and nonzero lists use at least $d_1$ lines.

\subsection{Single-site descent and the exact three-error census}

A step of $\SSF_s$ chooses the largest strict drop of $\Phi$ over nonempty patches of at most $s$ sites of one measured
grid, preferring fewer sites and then lexicographically smaller ordered identifiers. It stops at zero syndrome or at a
nonzero stall. A single flip changes each endpoint cost by at most one, by subadditivity.

\begin{theorem}[Exact failure census for $\SSF_1$]\label{thm:ssf1}
Every component of weight at most two is recovered physically. At weight three the algorithm either stalls immediately on
a star inside one primary line or deletes the three true sites. There are exactly $1{,}919{,}232$ failing $Z$ supports
and $7{,}676{,}928$ failing $X$ supports.
\end{theorem}

\begin{proof}
A false flip at a clean endpoint cannot improve the total. At degree one only the true edge lowers the cost. At degree
two a false lowering flip gives a dependency of size three or four with the true labels, so it lies on their common line and
leads to a third neighbour. Two disjoint edges admit a true drop of two with no false tie. For two edges sharing one
endpoint, either deletion improves, and a false lowering at the shared endpoint leads to a clean grid. A parallel pair costs
two at either end, and only true deletions improve. This proves the first claim, including the final singleton.

Parallel labels differ in both indices. A parallel triple costs three, since any explanation of size at most two yields a
short dependency containing at least two parallel labels, and a fourth parallel edge cannot lower the cost below three: an
explanation on at most two cells would again give a short dependency, or a dependency of size six with four distinct
parallel labels; a zero list would then need at least twelve cells, while a nonzero list would have six singleton positions
with every nonzero plane occupying all six, forcing identical colours. Both are impossible, and the two-, three- and
four-label subsets are also checked directly.

For a disconnected triple an isolated edge has drop two, and a false tie would need two endpoints of degree at least two,
which only a parallel pair could supply. For a simple path, deleting a leaf improves, and a false lowering at an interior
vertex goes to a clean third neighbour. The remaining connected graphs are stars, possibly with repeated leaves. A false
flip to an occupied leaf adds a parallel cell there, raising the cost by one at a single or double leaf and never improving
at a triple leaf. A centre of cost at least two with a single leaf admits a true improving deletion, and the all-parallel
case was settled above. A centre of cost zero or one forces all three labels onto one line by the short-dependency
argument, with distinct leaves. A zero sum makes every deletion tie. If the sum is a colour, deletion improves exactly
when the remaining pair sums to a colour. Enumerating the $\binom{14}{3}$ transverse triples gives $28$ zero sums and no
other failures for $Z$, and $8$ zero sums plus $104$ colour sums without a colour pair for $X$. Multiplying by the
$4896\cdot14$ centre-line choices gives the counts. Each stall is escaped by deleting two of its edges.
\end{proof}

\paragraph{Larger patches} For canonical columns and a nonnegative subadditive cost vanishing at zero, the sites of a patch
that land on a previously quiet partner can be removed as a group, since the centre increase is at most the saving at the
partner. A strictly improving patch therefore has a representative among the sites leading to flagged partners; this
holds for the flagged-grid indicator and for canonical Hamming weight as well, and uses the common endpoint columns. The
remaining subsets, including those at quiet centres, are enumerated with parallel incidences grouped before the objective
is evaluated. For $s\le3$, minimum primary words at a fixed transverse index give stalls of $\Phi$ of weight six ($Z$) and
seven ($X$), for example the site lists $(7869,7870,7873,7874,7875,7876)$ and
$(2760,76722,108068,111470,164292,311964,323318)$; the finite test enumerates the reduced domains at every possible centre
and verifies a four-site escape in each case. Even $s=196$ fails on
\begin{align*}
Z&:\ 70,98,112,9226,9282,9380,9478,9576,37548,341698,\\
X&:\ 1386,1392,1393,192682,216404,216405,217776,217777,343994,478842,478848,478849,
\end{align*}
with largest reduced domains five and three. Both pass all three canonical stall tests. For split raw Hamming weight,
flipping $341698$ lowers the first score from $30$ to $24$ and flipping $192682$ lowers the second from $28$ to $27$, so
a change of objective invalidates the transferred stall claim; the canonical $s=1$ witness triples and the $s\le3$ primary
words also admit raw Hamming escapes.

\subsection{A different census in the measured basis}

\begin{theorem}[Split $H_X$ Hamming descent]\label{thm:split}
There are $822{,}048$ initial weight-three $Z$ stalls for strict Hamming descent with any patch on one measured grid. All
of them are corrected physically by canonical $\SSF_1$.
\end{theorem}

\begin{proof}
Write $h_j,g_j$ for the left and right raw columns. On each of the nine four-bit slices $g=T'h$ with
$T'z=z+(\mathbf 1^{\top}z)\mathbf 1$, a parity-preserving involution. An isolated edge can be removed and a star erased in
one patch, so the only remaining possibility is a simple path, oriented from its unique left leaf, with labels $j,k,l$. Its
masks at the left leaf, left interior, right interior and right leaf are $X=h_j$, $Y=h_k+h_l$, $U'=g_j+g_k$ and $V'=g_l$.
If $W'$ is their total weight, deleting either end or either incident pair gives the necessary conditions
\[
|X|+|U'|\le|g_k|,\qquad|Y|+|V'|\le|h_k|,\qquad W'\le\min(|h_j|+|g_j|,\ |h_l|+|g_l|).
\]
Enumerating the $196\cdot195^2$ triples leaves $336$ templates, each using one primary line and four unit masks on each of
the same $r$ active slices; the choice of the internal left vertex completes the path uniquely, and the middle edge and
direction recover these data from the physical support. In an improving move at some centre a slice must fall from four to
two while at least one same-side unit stays. Parity rules out odd weight, and $T'$ maps units to weight three, so both
opposite units in that slice must be cleared. Keep all centres, including quiet ones, at which the projected spans of the two
parallel bundles can do this in a common slice. For full opposite masks $M_1,M_2$, centre mask $C$ and full bundle changes
$u,v$ put $z=C+T'(u+v)$. With untouched weight $J=r$ on the centre side if it was initially active and $2r$ otherwise, a lower
bound for the new score is
\[
J+|M_1+u|+|M_2+v|+\sum_{i=1}^9\min_{w\in\F^4}\bigl\{|w|+|z_i+T'w|\bigr\},
\]
because the other opposite grids were quiet and the weight of their XOR is at most their total weight; the five minima by
slice weight are $0,1,2,1,2$. Enumerating both full bundle spans, a bound of at least $4r$ excludes strict decrease, while an
escape requires an actual bundle move, tested with $w=0$ throughout and all changed sites replayed. The two tests leave no
undecided path. Every candidate is a path, so Theorem~\ref{thm:ssf1} proves the asserted recovery.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$r$ & Templates & Paths & Witnessed escapes & Stalls\\
\midrule
1 & 24 & 58,752 & 0 & 58,752\\
2 & 240 & 587,520 & 480 & 587,040\\
3 & 72 & 176,256 & 0 & 176,256\\
All & 336 & 822,528 & 480 & 822,048\\
\bottomrule
\end{tabular}
\end{center}

For example, $(48,118,22154)$ stalls, while $(19301,19329,427093)$ passes the deletion tests but the patch
$(19301,19326,427090)$ lowers the weight from eight to six. For independent pure $Z$ errors with probability $p$, a rule
restricted to this split-basis descent that reports failure at a nonzero stall has block failure at least
$822048\,p^3(1-p)^{479805}$, a count of disjoint exact supports; conditional on uniform weight three the initial stall
fraction is $8563/191768493109186$. Substituting the counts of Theorem~\ref{thm:ssf1} gives the exact weight-three
contribution to canonical single-site failure in each pure channel. These decoder-specific statements allow a restart to
escape the stalls.

\subsection{Vertex-closing search}

At a search node let $\rho$ be the residual syndrome. A closed grid has had all its incident bits decided; an open grid may
use only sites whose partner is open. Write $a_v$ for the least weight of an available explanation of $\rho_v$, and call a
grid flagged when its block is nonzero. For side $i$ let $A_i$ be the sum of $a_v$ over its flagged grids, and for each
flagged opposite grid minimize the number of sites connecting to clean grids of side $i$, treating connections to flagged
ones as free; let $D_i$ be the sum of these minima. Inconsistent systems are rejected at once. Every completion costs at
least $L=\max_{i=0,1}(A_i+D_i)$: the first sum counts sites at flagged endpoints and the second counts distinct sites at
clean endpoints of the same side, so the addition is justified although the minimizing assignments need not agree.

\begin{proposition}[Completeness]\label{prop:vcs}
Iterate the total budget from the root bound through $23$. At each surviving node choose a side attaining $L$, preferring
canonical side zero, and on it a flagged grid $v$ of least $a_v$, ties broken by index; if the side has no flag use the
other side. With remaining budget $b$, try every available local explanation of weight $a_v$ through $b-L+a_v$, ordered
by weight and then by increasing slot tuple; close $v$, update the opposite masks and recurse. The search returns a
minimum-weight feasible support whenever one exists.
\end{proposition}

\begin{proof}
If the chosen side has no flags the two bounds agree, since there are no free sites toward that side. Removing the chosen
contribution from the disjoint count leaves at least $L-a_v$ outside the chosen star, so every feasible solution keeps a
branch. No later choice touches a closed bit, and every closure consumes positive weight. Induction gives completeness and
iterative deepening gives minimality. Streaming page refills keep a lexical cursor and re-enumerate later solutions, so the
page size never truncates a branch.
\end{proof}

\subsection{When search and local prescriptions agree}

Prescribe a fixed minimum-weight local explanation at each selected owner, ties broken by the coset traversal of the
evidence; this is a section of the local syndrome map. For a global fit $f$ of weight at most $23$ let $\eta$ be the
difference between these prescriptions and the restriction of $f$ to the selected grids, which partition a subset of the
sites.

\begin{proposition}[Sparse disagreement]\label{prop:sparse}
At most eleven owner blocks of $\eta$ are nonzero, and $\wt\eta\le46$.
\end{proposition}

\begin{proof}
Distinct nonzero columns force agreement at weights zero and one, so every disagreeing owner consumes at least two sites
of $f$. Each prescribed weight is at most the corresponding weight of $f$; sum the triangle inequality over the disjoint
grids.
\end{proof}

\begin{theorem}[Matching inputs]\label{thm:matching}
If no two sites of a component of weight $1\le w\le23$ meet a common measured grid, vertex-closing search takes exactly
$w+1$ visits and $\SSF_3$ exactly $w$ steps; both recover the input physically, and $\eta=0$.
\end{theorem}

\begin{proof}
Both sides have $w$ singleton flags, each explained by an edge to a flag, so $L=w$ and only one singleton is possible at the
chosen grid; repeat until the empty visit. In descent every true edge lowers the potential by two. A patch of at most three
sites can clear at most one opposite flag: clearing two would need a singleton clearance, necessarily a true edge, and
either another true edge at the same centre or two parallel edges clearing one flag, which would give a short dependency on
one primary line, impossible for parallel edges. The centre contributes at most one further drop, so size tie-breaking
selects a true singleton, and induction with the previous proof gives the claim.
\end{proof}

A uniformly random $w$-subset is a matching with probability at least $\prod_{i=0}^{w-1}(n-Bi)/(n-i)$, by sequential
exposure. For a single component $B=391$ suffices, from two grids sharing at least one site. To cover every Pauli labelling
all four tags must be collision-free: around one square the first grid excludes $196$ sites, the next two in cyclic order
add at most $182$ each and the fourth at most $169$, since two shared lines meet in one site, so $B=729$. At $w=23$ the two
bounds exceed $0.813087531$ and $0.678190613$. These are exact lower bounds on a class of successful inputs even at a
$32$-visit cutoff; they say nothing about the word-operation budget.

\paragraph{A stress mechanism} In a fixed primary slice, grow a tree from a zero-sum transverse triple, extending a leaf
by two edges that complete a zero-sum triple there and rejecting repeated vertices. With $j$ internal vertices there are
$2j+1$ errors but only $j+2$ flagged leaves. For weights $15,17,19,21,23$ the corresponding leaf counts are $9,10,11,12,13$.
This example explains why the number of flagged grids alone is a weak estimate of the remaining search cost.
A visit guarantee must also account for the completions that leave an internal vertex silent.

\subsection{Mixed branching and the cost of one informed search}

Two natural policies are to switch to raw-row branching above budget four, and to take, at each budget, whichever rule
minimizes the recursive visit bound; they differ in $Z$. All dimensions, counts and recurrence values below are exact
integers, visit and operation ceilings are proved bounds, and quantities marked measured describe the replay only. The
budget $r$ is the remaining weight in a sequential computation at one informed grid, not a number of exchanges.

\paragraph{A common search invariant} One channel has $V=4896$ measured grids, $D=196$ slots per grid and $n$ sites. Each
nonzero raw block is converted by the invertible map taking its side's labelled columns to the common tensor columns $T_j$;
the two halves of the grid numbering exchange places for $X$. The search deepens iteratively through $K\le23$, and more
than $2K$ nonzero blocks already preclude a solution. The state stores the residual syndrome, the closed grids and the
sites banned by raw choices; a site is allowed if neither end is closed and it is not banned. On a nonempty state sum
$a_v=\min(3,\phi(S_v))$ on each part; these sums $L_i$ remain lower bounds with bans, and a node is rejected if either
exceeds $r$. Choose a part of larger sum, ties toward canonical part zero, then minimize $(a_v,v)$ over its nonzero blocks.

\begin{proposition}\label{prop:mixed}
At each remaining budget either of the two expansions below may be chosen independently. An unrestricted run finds a
minimum support of size at most $K$ whenever one exists.
\end{proposition}

\begin{proof}
For a raw expansion, transform $S_v$ back and take the lowest violated row. Order its slots by preferring a singleton
explanation when present and then by stored row order. Every completion uses an odd number of allowed sites of this row;
branch on the first selected one, subtract its column and ban it together with all earlier available siblings until their
backtracks. This partitions the completions, each child costs one unit of budget, and the largest raw row lengths are
$b=28$ for $Z$ and $b=18$ for $X$. For vertex closing, try every allowed local set giving $S_v$ with weight
$1\le j\le r-L_i+a_v$; the other grids of part $i$ need at least $L_i-a_v$ disjoint sites. Fix the whole star, subtract the
selected columns and descend with $v$ closed and budget $r-j$; the closure applies only to descendants, and every completion
appears in its own star branch. Both expansions respect earlier bans and closures, undo failed children and consume
positive budget, and an empty residual succeeds. Induction gives completeness, and the first successful pass proves
minimality.
\end{proof}

\paragraph{Which bound wins} For a nonzero block let $M_j$ bound its number of local explanations of size $j$. Exact
recounting through $j=4$ gives $(1,7,28,426)$ for $Z$ and $(1,5,18,140)$ for $X$; the replay uses the exhaustive counter
on all $\binom{196}{4}=59{,}626{,}385$ four-sets per channel. For the silent counts $A_j$ through degree nine, enumerate the
$2^{20}$ choices of primary code planes, each of which fixes fourteen symbols, multiply the transverse subset
enumerators truncated at degree nine, and sum over plane tuples; each silent set is counted once through its unique plane
tuple, and partial unions of more than nine active lines can be skipped. The result is
\begin{center}\small
\begin{tabular}{@{}l*{10}{r}@{}}
\toprule
 & $A_0$ & $A_1$ & $A_2$ & $A_3$ & $A_4$ & $A_5$ & $A_6$ & $A_7$ & $A_8$ & $A_9$\\
\midrule
$Z$ & 1 & 0 & 0 & 392 & 1078 & 1568 & 73906 & 403200 & 1254449 & 12293848\\
$X$ & 1 & 0 & 0 & 112 & 588 & 896 & 7014 & 62832 & 256340 & 820400\\
\bottomrule
\end{tabular}
\end{center}
For $j\ge5$ use
\[
M_j=\Bigl\lfloor\frac1j\min\Bigl\{\binom{196}{j-1},\ 195M_{j-1}+\max(M_{j-1},A_{j-1})\Bigr\}\Bigr\rfloor,
\]
omitting the second term for $j>10$. Deleting one marked site determines its label from the remainder and the target, since
all columns are distinct; grouping instead by the deleted label gives the second term, since at most one choice leaves
target zero.

\begin{theorem}[Visit ceilings]\label{thm:visits}
For $F_0=1$ and $1\le r\le23$ put
\[
R_r=1+bF_{r-1},\qquad C_r=1+\sum_{j=1}^rM_jF_{r-j},\qquad F_r=\min(R_r,C_r),\qquad N_K=\sum_{r=0}^KF_r .
\]
The corresponding rule uses vertex closing at $r=1,\dots,4$ in both channels and additionally at $r=9,10,20,21,22,23$ for
$Z$, and it takes at most $N_K$ visits, every failed root included.
\end{theorem}

\begin{proof}
Induct on $r$ using Proposition~\ref{prop:mixed}. A closed star is flagged and restrictions only delete choices, so $M_j$
bounds its children of cost $j$, and a raw row has at most $b$ children of cost one; count the current node in either case.
The first integer comparison where the rules differ is $Z$ at $r=9$, with $C_9=9{,}646{,}655{,}752<R_9=10{,}430{,}120{,}429$.
Each policy uses its own earlier values of $F$. The comparisons concern the stated bounds and need not minimize actual
visits or operations.
\end{proof}

\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Proved visit ceilings $N_K$ & $K=6$ & $K=7$ & $K=23$\\
\midrule
$Z$, smaller bound & 492,774 & 13,796,499 & 616289969280822913460900521930\\
$Z$, switch after four & 492,774 & 13,796,499 & 1969228120772666508362674757731\\
$X$, either & 87,190 & 1,568,861 & 190517758541919244413131613\\
\bottomrule
\end{tabular}
\end{center}
A true component of weight $w\le K$ stops the run by pass $w$, so a cutoff of $2{,}500{,}000$ visits per channel suffices for
joint weight six and for $X$ alone through seven; a cutoff refuses only the next visit. Passing from a fit to logical
recovery, the commuting difference weighs at most $2w$, so $d\ge2w+1$ suffices: \usesdge{13} at six, \usesdge{15} at seven,
\usesdge{37} at eighteen and \usesdge{47} at twenty-three. For joint errors apply the argument to each pure component. The counts
and the search theorem have no distance premise.

\paragraph{A scalar reservation schedule} Each scalar slot reserves $(A,R,W)=(4,4,1)$ on $64$-bit words, nine
operations even when underfilled. A slot implements a direct scalar primitive, one indexed load or store, or one control
transfer; operands, destination address arithmetic and result fit this allocation. Direct scratch offsets, fixed unrolling
and stored loop cursors are used, a comparison and a subsequent branch may each take a slot, and there is no unit-cost
multiword primitive. The program records event counts, abandoned paths included, and takes their dot product with the
fixed reservations; instrumentation, static compilation and reference checks are offline, and an unlimited implementation
never tests the potentially multiword visit total.

A $32{,}768$-word ordered table stores nonzero singleton and pair keys with singleton priority and an eight-bit tag, and a
separate sorted table of pair syndromes carries a packed pair of slots at each index; both are padded with strict sentinels,
and a lower bound uses fifteen unrolled probes and a final read, each probe within five slots. There is no hash lookup. For
weight $j\ge2$, stream every increasing $(j-2)$-prefix, XOR it off the target, find the equal range in the pair table and
require its first slot to exceed the last prefix slot; a final failed comparison is paid for every prefix. Every explanation
has exactly one ordered split, which works through $23$ with bounded workspace.

\paragraph{Search reservations} The setup and output total at most
$B_{\mathrm{io}}=128+2V+n/64+46\cdot512+128+8\binom{23}2+8\cdot23$ slots: the two dense arrays and the ban bitset clear at
fixed offsets, each input pays a side conversion with up to $50$ map columns at eight slots each, output uses a triangular
exchange sort, and the final allowance includes the controller for at most $24$ passes. The per-event reservations are:
\begin{center}\small
\begin{tabular}{@{}lrp{9.2cm}@{}}
\toprule
Event & Slots & Covered work\\
\midrule
Node & 160 & Entry, stack fields, budget and cutoff, pass control, result and return\\
Flag & 160 & Active index, mask, padded class lookup, part sum and minimum pair\\
Raw row & 512 & Inverse conversion, lowest bit, row address and singleton priority\\
Row probe & 48 & Fetch link, test closure and bitset, release a marked sibling on exhaustion\\
Branch & 96 & Save and restore iterators, mark and log the raw choice, call and test the child\\
Selected cell & 192 & Two forward and two reverse endpoint updates, support and link handling\\
Closure & 48 & Close and reopen, load target and upper weight\\
Weight & 160 & Loop setup, including the singleton table search at weight one\\
Prefix & 160 & Residual and iterator setup, pair lookup and final range test\\
Prefix digit & 24 & Advance or reset one coordinate, read column, XOR and loop tests\\
Pair hit & 24 & Read pair, unpack, check order, advance range\\
Explanation & 64 & Append suffix to prefix view, test state and resume the stream\\
Its cell & 32 & Read link and test closure and raw mark before descent\\
\bottomrule
\end{tabular}
\end{center}
A link packs a $19$-bit site and a $13$-bit partner; mark access uses a shift by six and the low six bits. An endpoint
update is a mask XOR followed by insertion or swap-deletion through a dense inverse index, each of the four updates within
$32$ slots. The prefix iterator needs at most one backward and two forward scans of the digits, each within eight slots per
digit, and descendants keep their own frame, so no prefix stream restarts. The active list has at most $46+2\cdot23=92$
entries. With $B_0=160(1+92)$, the exclusive bounds in slots, failed descents and rollback included but children's own work
excluded, are $B_0$ at budget zero and
\begin{align*}
B_R&=B_0+512+b(48+96+192),\\
B_V(r)&=B_0+48+160r+\sum_{j=1}^rM_j(160+224j)+\sum_{j=2}^r\binom{196}{j-2}\bigl(160+24(j-2)+24M_2\bigr),
\end{align*}
the pair-hit count per prefix being at most $M_2$. With $B_r$ the bound of the rule used at budget $r$,
\[
G_0=9B_0,\qquad G_r=9B_r+\begin{cases}bG_{r-1}&\text{raw},\\ \sum_{j=1}^rM_jG_{r-j}&\text{closure},\end{cases}\qquad
U_K=9B_{\mathrm{io}}+\sum_{r=0}^KG_r .
\]
\begin{center}\small
\begin{tabular}{@{}lrr@{}}
\toprule
Proved operation bounds & $Z$ & $X$\\
\midrule
One raw node & 223,200 & 192,960\\
One closure, $r=4$ & 69,732,360 & 58,587,768\\
$U_6$, either policy & 123,794,018,505 & 32,100,200,361\\
$U_7$, either policy & 3,466,108,473,129 & 577,767,808,233\\
\bottomrule
\end{tabular}
\end{center}
At weight $23$ the proved operation ceilings per search are
\begin{align*}
U_{23}(Z,\ \text{smaller node bound})&=770019580597234188100573242442105497,\\
U_{23}(Z,\ \text{switch after four})&=494732085221701528532177527333758249,\\
U_{23}(X,\ \text{either policy})&=70163597449044058550222627269353.
\end{align*}
At $23$ the switch after four has the smaller $Z$ operation ceiling despite its larger visit ceiling. These charges exclude
dissemination, validation, prescriptions and the lift, and a replicated execution pays for each informed processor
separately.

\paragraph{One best-patch decision} The patch input is the current canonical state. For the weight-$23$ promise an initial
potential above $46$ is rejected before domains are built; otherwise each strict decrease leaves fewer than $46$ active
grids, so there are at most $46$ successful decisions and $138$ accumulated flips, because each site contributes at most
two units of local cost. Write $(t,p)=(4,9)$ for $Z$ and $(5,10)$ for $X$, and $a=2^{14-p}$. A single unrestricted local
minimum uses the light table first; on a miss it chooses one word from each of the $t$ primary cosets specified by the tensor
syndrome, prunes by partial unions of occupied lines at the incumbent, and at a leaf reads one symbol per line, whose least
transverse weight is zero, one or two. There are at most $\sum_{i=1}^ta^i$ arcs and $a^t=2^{20}$ leaves, so a request costs
at most $J=160+96+32\sum_{i=1}^ta^i+512\cdot2^{20}$ slots. For each centre only slots pointing to flagged partners are
kept, a clean centre with one such slot cannot improve, and all other nonempty subsets through size three are enumerated with
parallel changes grouped by XOR. With $m$ flagged grids, current support $h$ and largest domain $l$, the domain sizes sum to at
most $mD$; put $f(k)=\sum_{j=1}^3\binom kj$ and $mD=ql+e$ with $0\le e<l$. Since $f$ has nondecreasing first differences,
$P=qf(l)+f(e)$ bounds all patches; summing the $46$ largest partner multiplicities at each centre gives $l=71$ in both
channels, whence $P=7{,}580{,}811$. One decision, a possible commit included, costs at most
\[
9\bigl(160+6V+24V+40mD+384P+256+24h+(m+4P)J\bigr)
\]
operations, which for $(m,h,l)=(46,138,71)$ proves the ceilings $155{,}970{,}042{,}862{,}656{,}528$ ($Z$) and
$156{,}285{,}133{,}381{,}978{,}128$ ($X$). Without the potential guard, substituting $(V,n,D)$ gives
$126{,}427{,}003{,}398{,}877{,}688{,}928$ and $126{,}682{,}411{,}100{,}427{,}973{,}728$.

\paragraph{Storage and measured controls} The gated schedule reserves $232{,}392$ mutable bytes: dense masks, saved input,
output and $512$ scratch words, plus closure and inverse-index arrays, a site bitset, $92$ live slots and $24$ frames of
$256$ words for search; the alternative patch phase adds old costs, headings, $46D$ contact words, $D$ gather words and $138$
support words. Static reservations are $8{,}614{,}496$ and $8{,}613{,}440$ bytes for $Z$ and $X$. The measured panel agrees
with the reference minimum-weight search on all $72$ clustered inputs of weights one through three per channel and
policy\mtag; two independent tensor streams agree through weight five; the reference best-patch function agrees on $17$
decisions per channel; an inconsistent single-block control forces full rollback through budget five, using $2986$ visits for
$Z$ and $734$ for $X$\mtag; and every node and decision checks its event multiplicities against its envelope. Measured peak
operations over both policies are $75{,}312$ per raw node in both channels, $41{,}471{,}352$ and $38{,}057{,}112$ per closure
node, and $11{,}823{,}480$ and $11{,}006{,}208$ per best-patch decision\mtag.

\paragraph{Pure vertex closing as a reference} Taking $F_r=C_r$ at every budget gives $N_7=18{,}077{,}093$ for $Z$ and
$5{,}964{,}445$ for $X$, and
\begin{align*}
N_{23}(Z)&=99640540447955823463813379860938,\\
N_{23}(X)&=99324284605952932603280421015102 .
\end{align*}
Even the original vertex-closing search therefore has a formal guarantee at about $10^{32}$ visits per channel \usesdge{47}.
The mixed recurrence improves the certificate without establishing what the hardest input actually costs.

\section{A cached three-exchange implementation}\label{app:cached}

This appendix charges every processor of one concrete three-exchange implementation on the $64$-bit machine. It combines
the packet schedule of Theorem~\ref{thm:packets}, the $240$-owner lift of Construction B and two short preliminary tests,
and it keeps the archived raw-row solver as the fallback. The mixed search of Appendix~\ref{app:search} answers a separate
worst-case question and does not enter these measurements. All quantities in Tables~\ref{tab:cached} and~\ref{tab:groups}
are measured on archived test inputs.

\subsection{The frozen cost machine}

A unit is one unsigned $64$-bit ALU operation, one word read or one word written. For event counts $n_e$ and price
triples $p_e$ the charge vector is $\sum_en_ep_e$ and its coordinate sum is the work; the tables reserve the entire bundle,
including unused instructions. Mutable storage includes status, registers, masks, buffers and output. Each grid reserves
$392$ simultaneous port buffers of the maximum size rounded up to whole words, reused only after receipt. Static tables
count once and each access counts again, and there are no other links and no mutable sharing. The input interface deposits exactly
$4{,}896$ ordered $64$-bit words per channel, one at each grid, zeros included, and only these words are visible to the
decoder. Only the verification harness uses trial names and true supports. All schedules start cold. The three barriers are
charged on both networks, including for a clean component. Static computation is offline, no shared mutable cache or
uncharged terminal coordination is allowed, and each identical host calculation is billed to every virtual recipient.

\subsection{The isolation tape and terminal reuse}

\paragraph{Isolating a line} An owner star meets a stabilizer grid along a line, and its fourteen parallel lines lead to
different owners. For a desired line word $w$, choose a companion word $v$ from the other tensor factor with a one at that
line and zeros at every other line of the protected set; the product realizes $w$ without touching another protected
owner. Conversely, a nonzero isolated line supplies such a companion by reading a transverse coordinate equal to one. The
compiler enumerates the companion spaces and verifies the products in the original stabilizer rows. Stage one protects $C$
and stage two all of $B$: first cancel $C$, applying all induced changes to $B\setminus C$, then eliminate the remaining
discrepancy on $B\setminus C$.

\paragraph{Systematic order} The complete family is $U$ in every column for $X$ and $W$ in every row for $Z$. Choose an
information set containing the missing transverse indices, verifying independence before extending it, and use a
systematic basis on every complete line. This cancels every information coordinate and leaves only available transverse
lines, whose systematic words lie in $W^\perp$ for $X$ and $U^\perp$ for $Z$. Independent leading positions give
$14\cdot4+10\cdot9=146$ and $14\cdot5+9\cdot10=160$, the full local kernel dimensions, so the two stages have $35{,}040$ and
$38{,}400$ pivots, each using one stabilizer grid and possibly several of its raw generator rows.

\paragraph{Charging the recipient} The tape stores the visit order, pivot masks, pooled line masks, updates to later
discrepancies and output destinations. A recipient keeps four output words and pays for every fired descriptor and
destination, misses included. The two tapes occupy $1{,}046{,}496$ and $1{,}054{,}944$ bytes, $2{,}101{,}440$ together,
down from $9{,}490{,}760$ and $5{,}745{,}512$. The lift reserves $8{,}224$ private bytes, with search storage still
binding, and algebraic all-pivot tests attain $3{,}676{,}620$ and $3{,}731{,}052$ operations per recipient; reachability
under the error promise is a separate question. For $X$, all $216$ second-stage stars have twelve available rows and
fourteen columns; for $Z$, $144$ have fourteen rows and twelve columns and $72$ have both families complete, as do all
first-stage stars. The first stage may change a discrepancy that was initially zero, so only an entirely zero discrepancy
allows both stages to be bypassed, and each informed owner pays $10\cdot240+4=2404$ operations for this test even then.

\paragraph{The cached section} The minimum section $P(S)$ uses increasing plane order, coset words ordered by weight and
then by integer value, and minimum row supports ordered lexicographically; a light lookup resolves weights one and two
first, and a partial union at least as large as the incumbent is pruned, keeping the first minimizer. The packet and
terminal implementations use identical plane and tie conventions, and the work of a deep minimum is charged even when the
packet sends only the uncompressed mask. Every first-side grid retains its exchange-one minimum in four $64$-bit words,
initialized and copied also for silence, at a reservation of $(5,4,8)$ per owner plus $(2,4,4)$ to emit the cached
prescription at each of the $240$ prescribed grids. This removes the second local minimization there. A relay cannot read
another processor's cache, so each of the $2{,}208$ informed owners still computes all $240$ minima from the received
measurements, and adds a count word to the existing $24$ trial slots. All costs include the memory reservation
whether the circuit takes the fast path or falls through.

\subsection{A metered preliminary solver at the informed owners}

Each informed owner uses the same ordered vector of raw masks. A zero input returns the empty support, and a network
overflow cannot occur at union weight at most $23$, since a component of weight $w$ flags at most $2w$ grids. The following
procedures compute a preliminary correction before any prescribed-owner discrepancy is lifted.

\paragraph{Matched singletons} For each nonzero mask look up its class in the existing row table for its half. On a
singleton hit, follow the label to the opposite endpoint and compare the received mask there with that endpoint's column
for the same label. If all tests pass, emit the indicated sites at the first half. This is a full syndrome check: distinct
columns make the partner point back, so the flagged grids split into pairs, every emitted site contributes its required
column at both endpoints, and no other grid changes. There are at most $23$ pairs. A non-singleton mask rules out this test
and the single-support test below, while a partner mismatch alone still allows the latter in $Z$.

\paragraph{A $Z$ support determined by nonzero blocks} On a support $L_{Hx,b}$ each of the $32$ participating grids sees
three sites with distinct nonzero columns summing to zero, so the true three bits are determined up to complement by the
zero vector or by the unit vector of the indicated site. The indicated site may itself be clean, but because the $8{,}568$
supports are disjoint it still determines the support. All nonzero blocks must indicate sites on the same support. Index
the $48$ slots by the ordered pairs $(h,a)$ of the construction; within either half, changing $x$ and $b$ only permutes the
participating grids and preserves the slot triples. Joining slots that share a triple gives a connected graph, and the
compiler selects a spanning tree rooted at slot zero; along each tree edge the XOR of the two slot values equals the XOR of
their indicated bits in the shared triple, which reconstructs the word with the root fixed at zero. Equivalently, for each
of the $2\cdot48$ possible individual indicators store the $48$-bit word obtained by propagating that indicator alone, XOR
the stored words of all flags, and complement if the weight exceeds $24$, keeping the root at zero on a tie. The full raw
syndrome is then recomputed and must match; inconsistent indications may fail this last check. A true subset of weight at
most $23$ of a single support is recovered physically whenever this rule is reached, and the matched stage can also recover
it directly, since each matched site then lies on that support and the two solutions there are complements.

\paragraph{Fallback and soundness} Any rejected fast proposal falls through to the ordered raw-row search
for a solution of weight at most $23$, called once on the original vector. The $32$-node diagnostic cutoff applies to this
search; the unrestricted version stops on a match or on exhaustion. A nonzero row must contain an unused site of a feasible
remaining support and the side bounds are necessary, so exhaustive branching with earlier siblings excluded preserves a path
to every feasible solution, and interruption produces no correction. For a component error $e$ of weight at most $23$ and a
syndrome-matching proposal $f$ of weight at most $24$, the sum $e+f$ is a kernel word of weight at most $47$ and hence a
stabilizer \usesd; a subsequent stabilizer lift preserves correctness. The criterion is sharp given only the syndrome and
the weight bound: a $23$-site subset of $L_Z$ and its $25$-site complement have identical syndromes and different logical
classes. A row solution of weight at most $23$ needs only \usesdge{47} for this implication.

\paragraph{Exact event reservations} The following table records $(A,R,W)$ for one solver invocation with $V=4896$. All
repetitions count, including probes that precede a rejection, and the recorded event counts multiply these triples. A
row-search event adds the full separate dot product of the ordered row solver on every call, including a cutoff.
The caller separately charges ingress, validation of the returned support, the prescriptions and lift, assembly, and all
$2{,}208$ copies.
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Event & $A$ & $R$ & $W$\\
\midrule
Begin and count test & 18 & 2 & 2\\
Classify one mask & 108 & 20 & 1\\
Check one partner & 48 & 9 & 1\\
Start the support test & 12 & 1 & 1\\
Identify one indicated slot & 32 & 4 & 1\\
Choose the orientation of the word & 12 & 0 & 1\\
Extract one set bit & 18 & 1 & 1\\
Clear the residual, then test all words & $16+5V$ & $V$ & $V$\\
Deposit one target mask & 8 & 1 & 1\\
Toggle one candidate site & 34 & 6 & 2\\
Emit one fast site & 12 & 1 & 1\\
Sort one pair of fast sites & 6 & 2 & 2\\
Dispatch the row search & 8 & 1 & 1\\
Finish & 6 & 0 & 1\\
\bottomrule
\end{tabular}
\end{center}
The class price includes the frozen $(87,16,0)$ lookup, record and link extraction, half selection, indexed addressing and
branch. At most $46$ input records fit in $63$ bits each; six ordered probes and a final read find a partner and leave room
for the opposite signature read, comparison, status and loop control. First-half indications occupy the initial segment of
the flag array, and a triangular compare-exchange schedule sorts the emitted sites. For a site $q=196g+14a+b$ the direct
table at $\lfloor q/14\rfloor$ stores a hit bit, a coset number and a slot in one word. The quotient is
$\lfloor599187q/2^{23}\rfloor$, because $14\cdot599187=2^{23}+10$ and $10q<2^{23}$; the product takes at most ten shifts and
additions or subtractions using $599187=1+2\bigl((1+8)(1+64)(1+4096)-2^{21}\bigr)$, and the remainder costs two shifts and
two subtractions, leaving $17$ ALU slots for the descriptor, checks, addresses, section XOR and control. The reverse entry
holds the base site, the first grid and the local label at $b=0$ as fields of one word, and $b$ is added to the site and the
label on extraction. A site toggle reads the candidate, its link, two columns and two residuals and writes both updated
residuals, and the dense zero test clears all words and ORs all words after the updates. Only $Z$ adds advice, namely
$8(2448\cdot14+612\cdot48+96)=509{,}952$ bytes. The fast stages reuse the row solver's registers, its $46$ descriptors, its
dense mask array and its $24$ trial slots before it starts, so they need no additional peak workspace; the enclosing terminal
uses one additional word for the count of occupied trial slots.

\paragraph{The component identity} Write $N$ for the sum of all packet-stage charges and $C$ for the sum in a single informed
terminal, including ingress, search, validation, prescriptions, discrepancy, zero test, lift and assembly. With $V=4896$ and
$M=2448$ the work is exactly
\[
N+5V+2(M+240)+17M+10\cdot240+2208\,C .
\]
Each role check costs $(4,1,0)$ and each relay or prescribed owner finishes with $(1,0,1)$. For $m$ nonzero masks without
overflow, ingress costs $(6+3V+3m,\,1+V,\,m+1)$; for $j$ accepted sites, validation costs
$(10+3V+32j,\,2V+8j+1,\,V+3j+1)$ and assembly $(18+16j,\,5+3j,\,5)$. A missing fit costs $(2,0,5)$ for the empty assembly,
and an overflow costs ingress $(6,1,0)$ and skips the search. A prescribed owner still emits its own cached answer, and no
additional round can erase such an answer on a remote interruption. The independent ledger of the archive checks the
component identity, the vector charges and the maximum over processors.

\subsection{Paired comparison on archived test inputs}

The comparison uses standard ownership. PB denotes the packet schedule with Construction B.
The archived benchmark suite contains $480$ test cases, each with both channels. Of these,
$328$ satisfy the weight-$23$ promise, including $155$ of weight exactly $23$.
The original and the six row, VCS and hybrid variants use a
three-direction raw flood; T prescribes $431$ $X$ and $432$ $Z$ owners with a triangular lift, and B prescribes $240$ in each
channel (the first three B variants use an older tape layout). Row denotes the archived raw-row branching solver with its ordering
hint: at depth $d$ each local cost is truncated at three and summed by side, a sum above $23-d$ excludes the node, and the
search branches on the first allowed site of a violated row, banning earlier siblings and selected sites; with largest row
lengths $18$ for $X$ and $28$ for $Z$, $\sum_{j=0}^{23}b^j$ bounds the visits. VCS denotes vertex-closing search with exact
minima, and Hybrid runs canonical $\SSF_3$ before VCS, accepting a zero-syndrome endpoint only when the accumulated
correction weighs at most $23$ and otherwise paying for the attempt and restarting VCS on the original input. All three
uncapped schedules inherit the correctness of the round theorem \usesdge{47}; the diagnostic interrupts a search before visit
$33$ and discards its partial fit.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
Schedule & Pass & Cut & Total operations & Peak per grid & RAM per grid & Shared bytes\\
\midrule
Original & 328 & 0 & 5,078,482,453,704 & 13,523,199 & 233,856 & 54,848,088\\
Row T & 328 & 0 & 1,083,160,810,044 & 28,661,197 & 233,856 & 55,902,376\\
Row B & 328 & 0 & 664,938,750,491 & 17,506,044 & 233,856 & 47,583,552\\
VCS T & 267 & 61 & 55,541,913,465,434 & 21,774,037,534 & 184,920 & 54,809,320\\
VCS B & 267 & 61 & 60,550,792,610,267 & 21,774,037,534 & 184,920 & 46,490,496\\
Hybrid T & 304 & 24 & 109,618,789,565,228 & 29,862,643,575 & 243,912 & 54,809,320\\
Hybrid B & 304 & 24 & 119,611,945,765,211 & 29,851,488,422 & 243,912 & 46,490,496\\
Packet B & 328 & 0 & 715,776,755,321 & 18,988,148 & 233,856 & 46,400,264\\
Cached PB & 328 & 0 & 579,373,020,914 & 9,922,974 & 233,896 & 46,910,216\\
\bottomrule
\end{tabular}
\caption{Measured results for both channels on the $328$ archived test inputs of union weight
at most $23$. Recovery means equality modulo stabilizers. The processor peak is the total work
on the busiest grid during a run. Different inputs can attain the peaks in different columns.
Historical totals are sums over the archived component ledgers.}
\label{tab:cached}
\end{table}

Compared with the earlier raw flood, the two-stage isolation data reduce tape storage from $15{,}236{,}272$ bytes in T and
$6{,}920{,}512$ in the first B layout to $2{,}101{,}440$ bytes. For the new installation the gross packet allocation, including routing and section
data, is $4{,}687{,}008$ bytes. The other tables, including the new tape, occupy $41{,}713{,}256$
bytes. This accounts for the full $46{,}400{,}264$ before caching. Each layout has its own
non-packet tables. The peak terminal workspace of $233{,}856$ bytes before caching dominates the
packet phase's $44{,}696$ bytes per owner and $65{,}080$ per relay; caching adds $32+8=40$ bytes of terminal memory, and the
support lookup adds $509{,}952$ bytes to the $46{,}400{,}264$ bytes of shared advice. The earlier flood sent a $16$-bit header
followed by $13$-bit identifiers and raw masks; it reached $1{,}969$ bits and passed the $256$-bit gate on only $32$ qualifying
trials, whereas both packet schedules passed on all $328$ with a $146$-bit maximum. Hybrid corrected $37$ of the $61$ VCS
interruptions; its larger operation count is why neither exhaustive canonical patch descent nor full coset-based VCS
precedes the row search in the cached version.

\paragraph{Where the savings occur} The original lift used $4{,}055{,}041{,}143{,}516$ operations; both packet versions spend
$1{,}116{,}976{,}416$ on lifting and transmit $25{,}897{,}691{,}855$ bits across the $328$ trials. The measured search total
falls from $472{,}955{,}973{,}600$ to $336{,}534{,}360{,}192$. The $X$ channel has $103$ clean cases, $163$ matches and $62$ row
calls; the $Z$ channel has $46$ clean cases, $175$ matches, $21$ single-support fits and $86$ row calls, which gives
$148\cdot2208=326{,}784$ billed fallback searches. No qualifying trial needed more than $24$ visits in one row search. Work
drops in $210$ cases and rises in $118$; the largest grid charge falls in $200$, ties in one and rises in $127$. On the
$14$-site parallel-$X$-all case the uncached packet schedule charged owner zero $9{,}515{,}530$ operations for packets,
$9{,}472{,}611$ for a second minimum and seven for role and status; reuse removes the second minimum, and the maximum over
all processors on that case becomes $9{,}922{,}974$. At site $1959$ the original frame weighed $104{,}643$, and both packet
versions return just that one site; joint work there falls from $705{,}907{,}337$ to $655{,}843{,}306$, with a new grid peak
of $97{,}703$.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Test group & Trials & Pass & Missing & Logical failure & Unresolved\\
\midrule
Archived, weight $\le 23$ & 328 & 328 & 0 & 0 & 0\\
Archived, weight $>23$ & 152 & 66 & 78 & 6 & 2\\
Site 1959, trees and stalls & 25 & 25 & 0 & 0 & 0\\
Joint probes & 7 & 7 & 0 & 0 & 0\\
$X$ transcript controls & 512 & 512 & 0 & 0 & 0\\
\bottomrule
\end{tabular}
\caption{Cached decoder with a $32$-visit row limit. The first two rows partition the $480$
archived test cases by union weight. The remaining rows report separate controls and probes.
Repetitions are allowed across groups. Every trial includes both components.}
\label{tab:groups}
\end{table}

\paragraph{Evidence for correctness} Of the $2{,}048$ component records, $1{,}923$ have a replayable deposit; for $125$
above-promise overflows only the archived counters, input digest and local prescribed output survive, so the missing answers
are retained, the overflow path is billed, and no fresh packet replay is claimed for those components. Each completed lift is
expanded into the original binary stabilizer rows to check $F+f$. All $656$ frames for the $328$ qualifying inputs and their row selectors match the archived SHA-256 digests.
The replay expands each completed lift and recomputes the fees. Historical processor and
packet counters and row-space verdicts are inputs. The original physical errors were unavailable
for a fresh membership test on $e+F$. All $1{,}088$
supplemental components recover the physical input at the preliminary stage. Two previously interrupted records, indices
$425$ and $426$, now give the same weight-$24$ fit, which equals the second half of $L_Z$; the two complementary inputs require
opposite verdicts, their individual physical assignments are not in the accessible scores, and both stay unresolved. Neither
is in the promise.

\begin{proof}[Proof of Proposition~\ref{prop:nofeasible}]
On the zero input ($e=0$), the decoder uses three exchanges, $16$-bit packets and $46{,}910{,}216$ shared bytes, but its busiest grid pays
$96{,}158$ operations and the peak reservation is $233{,}896$ mutable bytes, both above $65{,}536$. The zero support has the
least possible weight and belongs to every radius. The clean joint work is $653{,}385{,}792$.
\end{proof}

\section{Logical geometry and a noise floor}\label{app:logical}

Return to the disjoint supports $L_{Hx,b}$ of Appendix~\ref{app:pairs}. For fixed $a$ and $b$ the cosets partition $G$ after
left translation, which gives $8{,}568$ disjoint $48$-sets covering $411{,}264$ sites; no translation symmetry of the whole
code is needed. Each support meets sixteen grids on each measured side in triples of distinct columns summing to zero, so
the three bits of a triple agree in every silent subset. For each fixed $Hx$ the equality equations have rank $47$ on its
$48$ slots, by the spanning tree of the single-support test, and varying $b$ permutes the opposite endpoints while preserving
the triple equations. These are finite incidence checks.

\begin{theorem}[Logical rank]\label{thm:rank}
The supports are individually logical, and their span $V$ satisfies $\dim V/(V\cap S_Z)=2453$. Calling them minimum-weight
logicals additionally uses \usesd.
\end{theorem}

\begin{proof}
Let $V$ be the physical span of the disjoint supports and write $c=(c_{Hx,b})$ for the coefficients of a word $e\in V$.
Membership in $S_Z$ means that there are five-bit potentials $P_a(y)$ and $Q_a(z)$ at the $10$ and $01$ grids with
\[
e(g,a,b)=w_b^{\top}\bigl(P_a(s_ag)+Q_a(gs_b)\bigr),\qquad\sum_au_a\otimes P_a(y)=\sum_au_a\otimes Q_a(z)=0 ;
\]
the tensor conditions put each bit plane across $a$ in $U^\perp$, exactly the local $U^\perp\otimes W$ condition. Substituting
$g=\tau_ax$ on a used slice, one must first solve $w_b^{\top}\bigl(A(x)+B(xs_b)\bigr)=c_{Hx,b}$. This $24{,}480$-column system has
rank $24{,}475$ over $\F$, and adding a common five-bit constant to $A$ and $B$ exhausts its kernel. Hence, for one solution
$A,B$, every used slice has the form $P_a(y)=A((s_a\tau_a)^{-1}y)+k_a$ and $Q_a(z)=B(\tau_a^{-1}z)+k_a$, while unused slices solve
the homogeneous equation with $P_a=Q_a=k_a$.

\emph{A common translation difference.} Left multiplication by $h$ preserves the right-hand side, so
$A(hx)+A(x)=B(hx)+B(x)=v$ for one five-bit vector $v$, independent of $x$ and of the solution. For coset representatives $R_i$
write $R_is_b=h^dR_j$; the relaxed coefficients are exactly $c_{i,b}=w_b^{\top}\bigl(\alpha_i+\beta_j+(d\bmod2)v\bigr)$, obtained by
extending the representative values with $v$ on odd powers of $h$, the two shifts from the source power cancelling. Every
solution arises this way, and adding one common constant to $\alpha$ and $\beta$ leaves the coefficients unchanged.

\emph{Both tensor constraints.} At $10$ the factors $s_a\tau_a=r_a^{-1}$ are constant on the four triples of
Section~\ref{sec:model}, whose $u_a$ sums vanish, so the tensor sum is $K=\sum_au_a\otimes k_a$. At $01$ write $\tau_a=th^{e_a}$
with $t$ the least-index element of $\tau_aH$:
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Index of $t$ & 66 & 105 & 183 & 285\\
Labels & 4, 7, 13 & 1, 2, 8 & 0, 5, 9 & 3, 6, 12\\
Odd exponents & none & 8 & 5 & 6\\
\bottomrule
\end{tabular}
\end{center}
Again each triple sums to zero, and the $01$ tensor sum is $K+(u_8+u_5+u_6)\otimes v=K+3\otimes v$, where $3$ is the four-bit
vector $6\oplus11\oplus14$. Thus $K=0$ and $v=0$, which excludes all $31$ nonzero choices of $v$; conversely $v=0$ and $k_a=0$
suffice.

\emph{Exact elimination.} The coefficient maps with $v$ free and with $v=0$ have ranks $6{,}120$ and $6{,}115$. Appending an
identity during elimination produces consistency equations whose supports together cover every coefficient, even in the
relaxed system, so no unit vector is a stabilizer. Disjointness gives $\dim V=8568$, whence
$\dim V/(V\cap S_Z)=8568-6115=2453$.
\end{proof}

\paragraph{Consequences} Complementary halves of each support have the same syndrome and differ logically. The exact
number of disjoint forced-failure pairs is
\[
\frac{8568}{2}\binom{48}{24}=138{,}148{,}734{,}178{,}400{,}400,
\]
a lower bound on the total number of failures of any deterministic decoder at weight $24$: it counts one mandatory failure
per pair and does not assert equality for any particular decoder. For independent pure $Z$ errors with
$0\le p\le\tfrac12$, choose $2{,}453$ supports that are independent in the quotient, and reveal all other sites together with
each chosen pattern up to complement. The revelations determine the syndrome, and distinct orientation choices have
distinct logical classes. Independence across disjoint supports makes the optimal informed decision factorize: it chooses
the lighter orientation and errs with conditional probability $\tfrac12$ on ties. Averaging gives the decoder-independent
bound
\[
P_{\mathrm{fail}}\ge1-(1-q_p)^{2453},\qquad q_p=\Pr(Y>24)+\tfrac12\Pr(Y=24),\qquad Y\sim\mathrm{Bin}(48,p).
\]
The exponent counts independent logical directions; treating all $8{,}568$ supports as independent would be invalid, since
the rank calculation exhibits $6{,}115$ independent dependencies modulo stabilizers. No decoder, whatever it communicates or
computes, beats this floor.

\section{Known erasures under two schedules}\label{app:erasure}

\begin{theorem}[Erasure recovery \usesd]\label{thm:erasure}
Both schedules below recover every input supported on at most $47$ known erased sites, independently per component. The
first uses at most $443$ local solves or scans per component, the second at most $112$ hops along Tanner incidence edges.
Neither effort ceiling is asserted for the other schedule.
\end{theorem}

\begin{proof}
Keep a pending set and subtract the contributions of resolved bits. In the grid schedule, solve the residual local system
at each dirty grid and resolve every bit that is constant on its affine solution set (stage P), revisiting both incident grids
after each resolution. At a fixed point, search the generator grids for a nonzero stabilizer lying entirely in the pending set
by eliminating its restriction outside the set, resolve one site of such a word to zero and return to P (stage G). Once no such
word exists, solve each pending component, components being joined by shared measured grids, by binary elimination with
free variables set to zero (stage C), resolving choices by increasing identifier. A representative of the error modulo
stabilizers keeps agreeing with every resolution: P forces agreement, and G can add the contained stabilizer without
disturbing earlier decisions. Hence C has a solution, and the final correction differs from the input by a silent word
supported on the erased set \usesd. P uses at most $2|E|$ initial and $2|E|$ repeated solves. Local stabilizer weights are at
least $3\cdot6=18$ or $7\cdot3=21$, by taking a nonzero line and then the crossing nonzero lines of the tensor word, so at
most $\lfloor94/18\rfloor=5$ generator grids qualify per scan round, in at most $48$ rounds. A surviving component has at least
three sites because any two distinct columns are independent. Thus $4\cdot47+5\cdot48+15=443$.

In the distributed schedule, exchange activity flags, then peel singletons at individual raw rows for eight simultaneous
rounds, retiring forced sites and updating the residuals. Seed each active site with its incident row identifiers and
residuals, and for $47$ exchanges through shared rows take unions by site identifier, replacing more than $47$ identifiers by an
absorbing overflow. By induction the radius-$r$ ball is known after $r$ exchanges unless its size exceeds the limit, and a
ball grows by at least one site per exchange until it fills its component, so every site either signals overflow or sees its
whole component. All sites then solve the same ordered equations, pivoting on the largest identifier, setting free bits to
zero and emitting only their own bits. Peeling is forced, and separate components share no row, so each difference is
silent by itself and supported on at most $47$ sites \usesd; in particular every component after peeling has at most $47$
sites, separately in each channel. Counting directed stages gives $1+16+1+94=112$ hops. With at most $57$ site updates and
$56$ row updates per half, the update count is $114n+56(176256+244800)=78{,}277{,}248$, there are at most
$112(4112640+4406400)=954{,}132{,}480$ edge messages, and with maximum column weights $12$ and $15$ the replicated solves
take at most $47^2(12+15)n=59{,}643n$ augmented-row XORs and $94n$ substitution parities. On all $48$ sites of $L_Z$ the empty
word and $L_Z$ are indistinguishable, which proves optimality.
\end{proof}

These schedules use different graph primitives from the three-exchange frame decoder.

\paragraph{Beyond the ball} Select the slot set
\begin{gather*}
\{3,19,27,34,35,40,67,72,78,79,82,86,88,90,91,98,102,107,\\
110,117,131,142,145,148,149,158,160,161,166,170,176,177,186,188,189,193\}
\end{gather*}
in every fibre. Each grid sees the same slots, and singleton row peeling preserves this symmetry; the removed counts per fibre
are $(12,9,6,2,4,3)$ on $H_X$ and $(9,8,8,8,3)$ on $H_Z$, verified also on the full support. Removing erasures cannot delay a
forced singleton that remains present, so every subset of these $36M=88{,}128$ sites is recovered physically, with no
distance assumption, and grid peeling forces at least those coordinates. If G never acts and all C systems are unique,
every recovered bit is forced at any size. In a seeded $20{,}000$-site trial\mtag{} stage P alone resolved all bits; for that
set the independent checker uses only grids with linearly independent pending columns, and two simultaneous sweeps recover
$(19998,2)$ sites for $X$ and $(19980,20)$ for $Z$, which certifies every assignment on that set. Plain peeling already fails on complete $18$- and $21$-site
stabilizers; the raw tests include unions of rows $(0,1,9)$ of $H_X$ and $(0,6,22)$ of $H_Z$, whose opposite restricted
systems each have $47$ columns, rank $44$ and nullity three, with no singleton at the outset.

\section{Spectral diagnostics}\label{app:spectral}

\begin{proposition}\label{prop:spectral}
The largest absolute non-constant adjacency eigenvalue $\Lambda$ of either unnormalized degree-$14$ Cayley graph lies in
$[709/100,\,71/10)$.
\end{proposition}

\begin{proof}
Inversion identifies the two graphs. Refine the partition into the identity and its complement by recording each cell's
previous colour and sorted neighbour colours until it is stable, and check every row of the resulting $113$-cell quotient
$B$. With cell sizes $v$ and $D_v=\operatorname{diag}(v)$ the matrix $D_vB$ is symmetric, and every eigenvalue occurs on the
cell-constant subspace: some translate of an eigenvector is nonzero at the identity, whose indicator lies in that invariant
subspace, so the spectral projection is nonzero there. Fraction-free elimination on $71MD_v\pm(10MD_vB-140vv^{\top})$ gives
two lists of $113$ positive leading minors, which proves the upper bound after removing the constant direction. For the lower
bound take the integer vector $f=(14I-B)^{600}(Me_0-\mathbf1)$ and check $v^{\top}f=0$, $f^{\top}D_vf>0$ and
$100f^{\top}D_vBf\le-709f^{\top}D_vf$. Finally $71^2<5200$, so $\Lambda<2\sqrt{13}$.
\end{proof}

Let $m$ vertices have at least $b$ neighbours in a set of size $s\le120$. Distinct non-returning two-step walks from a vertex
have $182$ distinct endpoints, so counting ordered pairs gives $mb(b-1)\le s(s-1)$. Applying the squared adjacency norm to
the centred indicator of the set and balancing the remaining degrees gives
\[
mb^2+\beta(14s-mb,\,M-m)\le\Lambda^2s+(196-\Lambda^2)s^2/M,\qquad\beta(qk+r,k)=kq^2+(2q+1)r,\ 0\le r<k,
\]
since two degrees differing by at least two reduce their squared sum when balanced, and since $14s<bM$ the least sum under
the $m$ lower constraints uses degree $b$ at those vertices. Maximizing the feasible integer $m$ at both spectral endpoints
gives:
\begin{center}\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Local threshold $b$ & 2 & 3 & 4\\
\midrule
Largest $s$ with girth bound below $s$ & 2 & 6 & 12\\
Sizes with balanced spectral bound below $s$ & none & none & none\\
First strict advantage of spectral over girth bound & 16 & 30 & 40\\
\bottomrule
\end{tabular}
\end{center}
All sizes $1\le s\le120$ are covered. The line thresholds $\lceil d_{\mathrm{line}}/2\rceil$ are $2$ for either dual, $3$ for
$W$ and $4$ for $U$. With the local product-expansion constant $\kappa=1/13$~\cite[Appendix~F]{ExactDistance} and $\delta=3/14$, formal substitution into the
large-degree expressions of Leverrier and Z\'emor~\cite[Theorems~1 and~13]{LZdec} gives
\[
\frac{\delta^2\kappa^2n}{256\Delta}=\frac{1377}{37856},\qquad
\max_{0<\epsilon<1}\frac{\min(\epsilon^3/16,\kappa)(1-\epsilon)\delta^2\kappa^2n}{2^{11}\Delta}=\frac{37179}{1240465408};
\]
the first term of the minimum always wins and the maximum is at $\epsilon=3/4$. Even this formal substitution gives less
than one correctable error in each case, and we do not invoke the large-degree hypotheses at degree fourteen.

\section{Reproducing the finite certificates}\label{app:audit}

From the root of the extracted Hexagon source archive, run \texttt{python3 -IB anc/run\_checks.py}.
The command verifies the ancillary file hashes and runs all eighteen checks, including the comparison
of archived test records in Appendix~\ref{app:cached}. The frame and packet tables are stored in
JSON Lines files grouped by test index. Each program runs in a separate process, and the driver
compares its output byte for byte with the corresponding reference log in \fn{anc/expected_logs.json}.
Use Python 3.10 or later with assertions enabled. The checks require only the standard library
and the files in the archive. Integer comparisons, binary elimination and rational intervals suffice throughout.

\paragraph{Incidence, geometry and converse} Starting from the quaternions and the two code
generators, the verifier enumerates the group, labels and all four incidence maps. It recomputes
the dependency ranks $19{,}580$ and $24{,}475$, the support coefficient ranks $6{,}120$ and
$6{,}115$, and every support in Appendix~\ref{app:logical}. It rebuilds both views at each split
in Table~\ref{tab:pairs}. For the two $21$-site $Z$ differences it uses $9\cdot1324=11{,}916$ variables
and obtains homogeneous ranks $11{,}438$ and $11{,}423$ before testing odd parity; for the pure-$X$ trees
(\texttt{check\_x\_converse.py}) it verifies the bipartite tree structure, uses $10\cdot986=9{,}860$ variables at
$b_0=3$ to obtain homogeneous rank $8{,}752$ (nullity $1{,}108$) and common hidden probes in both orientations, and
checks the single-sheet lift at $L=26$.
The full run includes both five-deletion censuses. One arbitrary-precision integer stores the Boolean test
results for all $\binom{16}{5}$ choices on a support, one bit per choice.

\paragraph{Communication and computation} The tests reconstruct the routing templates and their
expansions, check the two-stage isolation ranks and regenerate the cut witnesses. Separate
programs sum the word reservations, run the relay and owner logic, examine all balanced
splits of a minimum rectangle and test the readout interface on both channels. A whole-network
test is a regression on a specified input. The universal guarantee comes from the proofs in
Sections~\ref{sec:agree}--\ref{sec:ten}. The $822{,}528$ candidate paths in Appendix~\ref{app:search}
and the local multiplicities through weight four are enumerated exhaustively.
The erasure tests and both fraction-free spectral inequalities are also recomputed.

\paragraph{Scope of the evidence} A tariff fixes a price for an abstract event. Checking a sum
or a maximizing profile does not validate a microarchitecture. Appendix~\ref{app:cached} explicitly
separates measurements on archived test inputs from worst-case bounds. Its historical comparisons use
preserved counters and recorded verdicts where the original physical inputs are unavailable.
The distance bounds follow from the exact-distance proof in~\cite{ExactDistance}.
The present verification suite does not repeat that proof. Arguments quantified over
covers or all input weights rely on the stated reductions.

\end{document}